\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{txfonts}
\usepackage{booktabs,enumitem,needspace,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,centering,headheight=14pt]{geometry}
\usepackage{hyperref}
\hypersetup{
colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
linktoc=all,bookmarksnumbered=true,
pdfauthor={Ziming Wang},
pdftitle={Endpoint local smoothing for half-waves on closed four-dimensional Riemannian manifolds},
pdfsubject={Harmonic analysis and partial differential equations},
pdfkeywords={local smoothing, half-wave propagator, wave packet density, radial projections}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.5em}
\setlist[enumerate,2]{label=\textup{(\alph*)},leftmargin=2em}
\setlist[itemize]{itemsep=2pt,topsep=4pt}
\newcommand{\R}{\mathbb R}
\newcommand{\cT}{\mathcal T}
\newcommand{\cL}{\mathcal L}
\newcommand{\rd}{\operatorname{RapDec}}
\newcommand{\eps}{\varepsilon}
\newcommand{\W}{\mathrm W}
\newcommand{\dd}{\,d}
\newcommand{\wh}{\widehat}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\begin{document}
\title{\bfseries\Large Endpoint local smoothing for half-waves on closed
four-dimensional Riemannian manifolds}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begingroup
\begin{NoHyper}
\renewcommand{\thefootnote}{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 35L05.
Secondary 35S30, 42B37.\par
\textit{Key words and phrases.} Local smoothing, half-wave propagator, wave packet density,
radial projections, cone decoupling.}
\end{NoHyper}
\endgroup
\begin{center}
\begin{minipage}{13cm}
\small
\textbf{Abstract}\quad
We prove the local smoothing estimate for the half-wave propagator on every smooth closed
four-dimensional Riemannian manifold in the range $14/5\le p<\infty$, with Sobolev order
$3/2-4/p+\eps$ for every $\eps>0$. This gives the four-dimensional case of the compact
manifold conjecture of Beltran, Hickman and Sogge \cite[Conjecture~2.7]{BHS}.
For rays satisfying a parabolic density condition, we assign a polylogarithmic
number of time intervals per ray to induction. We then bound the sum over space-time
cubes of the squared total mass of the remaining rays meeting each cube, including
all directions. The proof combines random hyperplane
slices with a sampling estimate whose angular weights decrease with frequency.
\end{minipage}
\end{center}

\begingroup
\small
\setlength{\baselineskip}{10.7pt}
\tableofcontents
\endgroup

\section{Introduction}\label{sec:1}

\subsection{Background and motivation}
Let $(M,g)$ be a smooth closed Riemannian manifold of dimension four. We take the
Laplace--Beltrami operator $\Delta_g$ to be nonpositive and define
$P_g=\sqrt{-\Delta_g}$ and $J_g=(1-\Delta_g)^{1/2}$ by spectral calculus.
For $2\le p<\infty$, the fixed-time theorem of Seeger, Sogge and Stein \cite{SSS}
bounds $e^{itP_g}$ from $W^{\bar s_p,p}(M)$ to $L^p(M)$, uniformly for $t$ in compact
intervals, where $\bar s_p=3(1/2-1/p)$. The local smoothing problem, introduced by
Sogge \cite{Sogge91}, asks how much of this loss can be recovered by integrating in time.

On a general manifold a family of geodesics can remain concentrated near a submanifold
throughout a time interval. The examples of Minicozzi and Sogge \cite{MS} imply that,
in even dimension $n$, a gain of every $\sigma<1/p$ on all closed manifolds requires
$$
p\ge \frac{2(3n+2)}{3n-2}.
$$
See the discussion preceding \cite[Conjecture~2.7]{BHS}.
Beltran, Hickman and Sogge conjectured that this condition is sufficient in even
dimensions. Their formulation places the Sobolev norm on the solution. Since $J_g$
commutes with the half-wave group, applying $J_g^{\bar s_p-\sigma}$ to the initial
data gives the equivalent formulation used here. In dimension four the critical
exponent is $14/5$.

Gan, He, Li and Wu \cite[Theorem~1.3]{GHLW} proved the conjectured range in odd
dimensions $n\ge3$. In dimension four their theorem gives $p\ge522/179$.
X.~Wang \cite{XW} used a transverse covering argument to obtain the four-dimensional
range $p>66/23$. We use the wave packet density of \cite{GHLW} and the transverse
$L^2$ estimate underlying \cite{XW}. We follow the notation for rescaled phases
in \cite{W}. The ball estimate in \cite[Theorem~2.6]{W}
is stated for even $n\ge6$. We prove the four-dimensional ball estimate here.

The role of the square sum can be seen from the final interpolation.
On a set where the transverse covering weight is comparable to $\mu$,
weighted decoupling gives a factor $\mu^{2/3}$ in the integral of $|F|^{10/3}$.
To reach $14/5$ by H\"older's inequality, we need a factor $\mu^{-1}$ in the
integral of $|F|^2$ for the same wave $F$. In each cube the input energy and the weight
of the covering packets are both controlled, up to normalization, by the mass
of rays meeting that cube. Summing their product leads to Proposition~\ref{core}.

\subsection{Main results}
Let $I\subset\R$ be a compact interval. We use $dV_g$ on $M$ and $dV_g\,dt$ on
$M\times I$. The Bessel potential space $W^{s,p}(M)=J_g^{-s}L^p(M)$ has norm
$\|J_g^sf\|_{L^p(M)}$.

\begin{theorem}\label{main}
For every $14/5\le p<\infty$, every $\eps>0$ and every
$f\in W^{3/2-4/p+\eps,p}(M)$, we have
\begin{equation}
\|e^{itP_g}f\|_{L^p(M\times I)}
\lesssim_{M,g,I,p,\eps}\|f\|_{W^{3/2-4/p+\eps,p}(M)}.
\tag{1}\label{eq:1}
\end{equation}
\end{theorem}

At the endpoint $p=14/5$ the order on the right is $1/14+\eps$.
The positive loss in the Sobolev order is retained throughout.

To state the geometric estimate, divide space and time by the physical radius $R$,
and write $\delta_0=R^{-1/2}$ and $D_0=\delta_0^{-1}$. A ray $T$ has a slope
$\omega_T\in\R^3$, a position parameter $b_T\in\R^4$ and a nonnegative weight $a_T$.
A test of aperture $s$ restricts the slope to a ball of radius $s$ and the position
to a box with three sides of length $2s$ and one short side of order $s^2$.
The position box may be translated arbitrarily. We give the precise tests,
the phase charts and the incidence relation $T\sim Q$ in Section~\ref{sec:2}.
For $J$ time intervals per unit length let $I_i=[i/J,(i+1)/J)$.
The set $\mathcal D_T$ consists of the indices assigned to short-time induction
for the ray $T$.

\begin{proposition}[Square sum over all directions]\label{core}
Fix the family of reachable charts, $\eps_0>0$ and the density constant
$C_{\rm den}$ in \eqref{eq:4}. For every $\eps>0$ there are $0<\lambda_*<1$ and
$0<\eta_*<\lambda_*/2$ with the following property. Fix $0<\eta<\eta_*$ and let
$J=\lceil D_0^\eta\rceil$. For every sufficiently large $D_0$ and every finite
weighted family satisfying \eqref{eq:4}, there are sets $\mathcal D_T$ with
$\#\mathcal D_T\le C(1+\log D_0)^C$ such that
\begin{equation}
M_{Q,i}=\sum_{\substack{T\sim Q\\ i\notin\mathcal D_T}}a_T,
\quad
\sum_{Q,i}M_{Q,i}^2\lesssim_\eps \delta_0^{2-\eps}\sum_Ta_T .
\tag{2}\label{eq:2}
\end{equation}
Here $Q$ ranges over any fixed translate of the five-dimensional grid of side
$\delta_0$ in a fixed enlargement of the observation region. We count a pair $(Q,i)$
once if $\dist(t_Q,I_i)\le C D_0^{-\lambda_*/2}$, where $t_Q$ is the time coordinate
of the center. The same sets $\mathcal D_T$ work for all these pairs.

One may declare some pairs $(T,i)$ unavailable in advance. In that case $M_{Q,i}$
only counts initially available rays, and $\mathcal D_T$ records the additional
assignments. The sum on the right counts each input label once. The constants and
the threshold for $D_0$ may depend on the fixed charts, their margins, the density
constant and the fixed exponents, uniformly in the input and in $D_0$.
\end{proposition}

\subsection{Organization}
Section~\ref{sec:2} describes the phase charts and the grid. In Section~\ref{sec:3}
we use Ren's radial projection theorem \cite{Ren} to select normals to four-dimensional
slices. We apply the discrete Loomis--Whitney inequality on each slice
and average over the normals to obtain \eqref{eq:A}.
The relevant threshold for the number of marked descendants of a cube is the
cube of the ratio of side lengths.

For sparser sets we need cancellation. In Section~\ref{sec:5}, a count of five
neighbors and a wave packet decomposition give the sampling estimate \eqref{eq:7}.
The weights decrease with frequency, so Abel summation applies to the angular
stationary phase expansion. We apply the kernel bound \eqref{eq:13} to pairs of
separated strips and use \eqref{eq:4} to obtain \eqref{eq:15} for the total
remaining incidences across all strips.

Section~\ref{sec:10} treats the dense cubes, selects a single family of exclusions
and restores the excluded directions by angular rescaling and velocity averaging.
This proves Proposition~\ref{core}. Section~\ref{sec:14} uses the proposition
in a separate induction on the physical radius and proves Theorem~\ref{main}.

\Needspace{10\baselineskip}
\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\caption{Estimates used in the two inductions}\label{sec:15}
\begin{tabular}{@{}p{0.23\linewidth}p{0.725\linewidth}@{}}
\toprule
Estimate & Inputs and range of application\\
\midrule
Lemma~\ref{lem:normals} &
Ren's projection theorem with one-dimensional plates.
The exceptional pairs in heavy tubes are estimated for the original measure.\\
Slicing \eqref{eq:A} &
Lemma~\ref{lem:normals} and the four-linear Loomis--Whitney inequality.
The labels are fixed, and freezing is valid down to the final cube size.\\
Sampling \eqref{eq:7} &
Slicing, five neighbors, convex combinations for fixed data and packet analysis.
Long descents use Lemma~\ref{locate}.\\
Kernel \eqref{eq:13} &
Monotone angular weights, positive radial partial sums and angular stationary phase.\\
Sparse cubes \eqref{eq:15} &
Equations \eqref{eq:7}, \eqref{eq:13} and the parabolic density condition \eqref{eq:4},
with strip assignments and directional exclusions.\\
Dense cubes &
Slicing and the square sum at coarser scales, with a separate count of exceptional cubes.\\
Square sum \eqref{eq:2} &
The sparse and dense bounds, a simultaneous selection, angular rescaling and velocity averaging.\\
Local smoothing \eqref{eq:1} &
The square sum, cone decoupling in five dimensions, the ball estimate, the half-wave
parametrix and the calculus of elliptic complex powers.\\
\bottomrule
\end{tabular}
\end{table}

In the geometric induction $D_0$ always refers to the root, whereas $D$ is local.
We fix the allowed loss before choosing the grid exponents and the thresholds
for the directional exclusions. Only then do we take the root scale sufficiently
large. The power of the logarithm in the number of assignments depends only on
these fixed choices. The estimate in \eqref{eq:2} retains the positive loss.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item For nonnegative quantities, $A\lesssim B$ means $A\le CB$ and $A\sim B$ means
both $A\lesssim B$ and $B\lesssim A$. When the first argument is a ray,
$T\sim Q$ denotes incidence. We write $\ell(Q)$ for the side length of $Q$ and
$z_Q=(x_Q,t_Q)$ for its center.
\item Constants may depend on the fixed exponents, chart margins and finitely many
smooth bounds. They are uniform in the large scale, grid translations, cubes, strips
and label families. After the exponents are fixed, $o(1)$ tends to zero uniformly
as the relevant scale tends to infinity.
\item We use $\cL$ for a factor bounded by $(1+\log D_0)^{O(1)}$, with $D$ in
place of $D_0$ in a local argument. A term denoted by $\rd(S)$ is bounded by
$C_m S^{-m}$ for every prescribed $m$. The orders of differentiation may depend on $m$.
\item We write $N_r E=\{x:\dist(x,E)<r\}$ and use $|E|$ for volume, surface measure
or cardinality, according to the underlying space.
\item Our Fourier transform is $\widehat f(\xi)=\int e^{-ix\cdot\xi}f(x)\,dx$.
We absorb fixed inversion constants into amplitudes. Frequency space carries Lebesgue
measure. A subscript $t$ on a space-time point denotes its time coordinate.
A prime on a spatial or frequency vector selects its first three components.
\end{itemize}

\section{Coordinates for the half-wave and weighted rays}\label{sec:2}

\subsection{Phase functions and changes of coordinates}\label{charts}
We recall the construction in \cite[Section~2]{W}, keeping track of the estimates
that hold in dimension four. Write $H(x,\xi)=|\xi|_{g_x}$ off the zero section.
The half-wave parametrix and the composition theorem for Fourier integral
operators associated with canonical graphs \cite{Hormander,Sogge} give a finite sum
of local representations with amplitudes of order zero, modulo a smooth kernel.
Indeed, one can subdivide any compact time interval into finitely many intervals
of existence of the short-time parametrix. In the composition of the flow graphs
the intermediate phase points are unique and the intersection is transverse,
so the excess is zero. We localize on the product of the initial cosphere bundle
and the compact time interval.

For the choice of phase, consider first the flow of $e^{-itP_g}$. Let $(A,B)$
be the top block row of its differential in the initial position and covector.
Symplecticity gives $AB^\top=BA^\top$. Since $(A,B)$ has full row rank,
$$
(A+iB)(A+iB)^*=AA^\top+BB^\top>0.
$$
The polynomial $\det(A+sB)$ has degree at most four and is nonzero at $i$.
Thus $A+sB$ is invertible for some $s\in\{0,1,2,3,4\}$.
Center the initial coordinates at the given point, let $\alpha_0$ be its covector
and change the initial position coordinates by
$$
Y(y)=y+\frac{s|y|^2\alpha_0}{2|\alpha_0|^2}.
$$
At fixed new covector $\eta$ the old covector is $DY(y)^\top\eta$.
At $(0,\alpha_0)$ the derivative of the final position with respect to $Y$,
holding $\eta$ fixed, is exactly $A+sB$. The inverse function theorem gives
coordinates $(x,t,\eta)$ on the graph. Set $\Phi(x,t,\eta)=Y(x,t,\eta)\cdot\eta$.
A homogeneous canonical transformation preserves the Liouville form at fixed time.
The time component follows from $\xi\cdot H_\xi=H$, giving
$\xi\cdot dx=\eta\cdot dY+H\,dt$. Consequently
$$
\Phi_\eta=Y,\quad \Phi_x=\xi,\quad \Phi_t=-H(x,\Phi_x),\quad
\det\Phi_{x\eta}\ne0 .
$$
Reversing time, we use the positive sign in the eikonal equation below.

In each chart the kernel has phase $\Phi(x,t,\eta)-Y_{\rm in}\cdot\eta$.
Taylor expansion in $Y_{\rm in}$ about $\Phi_\eta$ introduces factors
$Y_{\rm in}-\Phi_\eta$. Integration by parts in $\eta$ removes each such factor
and lowers the order by one. Asymptotic summation gives an amplitude depending only
on the output point and frequency, modulo a smoothing operator. This change of
coordinates acts on the initial data at time zero, even for a chart centered
at a later time.

Write $Z=(X,t)$ in the original output coordinates and let $\lambda_0$ be the
original frequency. We work in a fixed positive radial band and a convex slope
patch inside a larger patch. For $\omega\in\R^3$ write
$\widehat\omega=(\omega,1)$. From now on $Y$ denotes the rescaled output
coordinates. Fix a base point $Z_b$, an angular magnification $D_a\ge D_{\min}$
and a central slope $\omega$. Define
$$
M\xi=(D_a^{-1}\xi'+\omega\xi_4,\xi_4),\quad
F^0_\omega=\partial_\eta\Phi(\,\cdot\,,\widehat\omega).
$$
In physical units the new coordinates and phase are
$$
\begin{aligned}
\lambda&=\lambda_0/D_a^2,\quad Y_t=\lambda(t-t_b),\\
Y_x&=\lambda_0 M^\top(F^0_\omega(Z)-F^0_\omega(Z_b)),\\
\varphi_\lambda(Y,\xi)&=\lambda_0\{\Phi(Z,M\xi)-\Phi(Z_b,M\xi)\}.
\end{aligned}
$$
A further change of angular scale with center $\theta$ and factor $B_a$
gives the product matrix with slope $\omega+\theta/D_a$ and magnification $D_aB_a$.
Subtracting the phase at the new base point gives the same formula for the
new phase. We call a chart \emph{reachable} if it is obtained from an initial
chart by recentering, reducing the radius and applying these angular changes.

\subsection{Curvature and localization by two balls}
Let $z=(x,t)$, $\phi(z,\xi)=R^{-1}\varphi_\lambda(Rz,\xi)$ and
$\lambda\ge R^{1+\eps_0}$. Write
$$
F_z(\omega)=\partial_\xi\phi(z,\widehat\omega),\quad
\Sigma_z(\xi)=\partial_z\phi(z,\xi),\quad
G_z(\omega)=(v_z(\omega),1),\quad g_z=G_z/|G_z|,
$$
where $G_z$ is normal to the surface parametrized by $\Sigma_z$.
By \cite[Proposition~2.2]{W}, for any fixed orders of differentiation,
$$
|\partial_z^\alpha\partial_\xi^\gamma\phi|\lesssim_{\alpha,\gamma}
(R/\lambda)^{|\alpha|-1}\quad (|\alpha|\ge1),\quad
\partial_x\partial_\xi\phi=I+O(D_a^{-1}).
$$
To see the curvature in these coordinates, write $u=Y/\lambda$, $Z=Z(u)$ and
$B(Z,\alpha)=\partial_\alpha^2\Phi(Z,\widehat\alpha)$.
Taylor expansion in slope with integral remainder gives, with
$\omega_r=\omega+r\xi'/(D_a\xi_4)$,
$$
\lambda^{-1}\varphi_\lambda(\lambda u,\xi)
=u_x\cdot\xi+\frac1{\xi_4}\int_0^1(1-r)
(\xi')^\top\left[B(Z(u),\omega_r)-B(Z_b,\omega_r)\right]\xi'\,dr .
$$
The inverse spatial derivative $Z_{u_x}$ is $O(D_a^{-1})$.
Differentiating at fixed $F^0_\omega$ gives $Z_{u_t}=(-H_\xi,1)$.
Set $p_0=\Phi_X(Z,\widehat\omega)$ and evaluate the derivatives of $H$ at $(X,p_0)$.
Two angular derivatives of $\Phi_t=H(X,\Phi_X)$ give
$$
(\partial_t-H_\xi\cdot\partial_X)B_{ij}
=(\partial_i p_0)^\top H_{\xi\xi}(\partial_j p_0)=:\mathcal C_{ij}.
$$
The terms containing $\partial_{ij}p_0$ cancel. The kernel of $H_{\xi\xi}$
is the radial line, and the mixed rank condition and homogeneity make
$\partial_1p_0,\partial_2p_0,\partial_3p_0,p_0$ a uniformly conditioned basis.
Thus $cI\le\mathcal C\le CI$ and
$$
\Sigma_z(\xi)=(\xi,(\xi')^\top\mathcal C\xi'/(2\xi_4))+O(D_a^{-1}).
$$
The error has the same bound after any fixed number of frequency derivatives.

In the spatial frequency coordinate $p=\phi_x$, the time frequency is
$p_4 f_z(p'/p_4)$ with $cI\le f_z''\le CI$.
By \cite[Proposition~2.2(ii) and (2.6)]{W}, there is a real symmetric matrix
$A_z$ of signature $(4,1)$ with uniformly bounded norm and inverse norm such that
$$
\Sigma_z^\top A_z\Sigma_z=0,\quad
G_z\parallel A_z\Sigma_z,\quad G_z^\top A_z^{-1}G_z=0 .
$$
The matrix is the same for all slopes at $z$. On the fixed annulus the
proportionality factor is bounded in modulus above and away from zero.
For $\sigma=p'/p_4$ we have
$v_z=(-\nabla f_z,-f_z+\sigma\cdot\nabla f_z)$, so $v_z$ and $g_z$ are uniformly
bi-Lipschitz in the slope. The first-order Taylor remainder of $f_z$ gives
$$
|\Sigma_z(\widehat\alpha)\cdot G_z(\omega)|\sim|\alpha-\omega|^2.
$$

A ray $T=(b_T,\omega_T)$ has core $z_T(t)=(x_T(t),t)$ given by
$F_{z_T(t)}(\omega_T)=b_T$. Since the spatial mixed matrix is close to the
identity, the contraction mapping theorem gives a unique solution on the chart
with a fixed margin. Spatial distance to the core is comparable to the error
in this equation. Differentiating in time gives $\dot x_T=v_{z_T}(\omega_T)$,
and one more derivative gives $|\ddot x_T|\lesssim R/\lambda$,
as in \cite[Lemma~2.3]{W}. Fix $0<c_0<\min(2\eps_0,1/10)$.
The first derivatives of the velocity field in the base variables and the ray
curvatures are $O(D_0^{-c_0})$. This bound persists in the geometric induction
because angular rescaling multiplies $R$ and $\lambda$ by the same factor.

\begin{lemma}[Localization by two balls]\label{locate}
Fix $C$ sufficiently large in terms of the speed and mixed rank bounds,
and then take $D_{\min}$ sufficiently large. If $0<|x-y|\le C|x_t-y_t|$, then
on the enlarged convex slope patch
\begin{equation}
cI\le\frac{\partial_\omega^2\{\phi(x,\widehat\omega)-\phi(y,\widehat\omega)\}}
{x_t-y_t}\le C'I. \tag{3}\label{eq:3}
\end{equation}
Let $l$ be the distance between two centers. The slopes of all rays passing
within spatial distance $r\ll l$ of each center at its center time lie in
one cap of radius $O(r/l)$.
\end{lemma}
\begin{proof}
Integrating the expansion of the output gradient along the segment gives the
average of $\mathcal C$ plus $O((1+C)/D_{\min})$ for the middle expression
in \eqref{eq:3}. If a ray meets both balls, the speed bound implies
$|x_t-y_t|\gtrsim l$. The angular gradient $(F_x-F_y)'$ has length at most $Cr$
at every admissible slope. Subtract the gradients at two such slopes and apply
the lower bound in \eqref{eq:3} along the slope segment, retaining the sign of
the time difference.
\end{proof}

\subsection{Mass, time strips and chart margins}\label{mass}
Let $D\le D_0$ denote the current inverse mesh size and set $\delta=D^{-1}$.
The position parameters and slopes lie in fixed bounded sets. For nonnegative
weights $a_T$ we require, for all centers $\omega,b$ and $\delta\le s\le1$,
\begin{equation}
\sum_{\substack{|\omega_T-\omega|\le s,\ |(b_T-b)'|\le s\\
|\widehat\omega\cdot(b_T-b)|\le s^2}}a_T\le C_{\rm den}s^5,
\quad W_*=\sum_T a_T\le C_{\rm den}.\tag{4}\label{eq:4}
\end{equation}
Finitely many tests at unit aperture imply the second bound after a fixed
increase in the constant. For a fixed enlargement, subdivide the cap first
and then the position box. Changing the slope center by $O(s)$ changes
the short coordinate of a position difference by $O(s^2)$.
For $C_{\rm den}>0$ divide all weights by $C_{\rm den}$. Undoing this
normalization costs one factor of $C_{\rm den}$ on the right of \eqref{eq:2}.
The zero mass case is immediate. We use arbitrary weights here and specialize to
$a_T=e_T/R^4$ in Section~\ref{sec:14}.

Keep the $O(J)$ strips $I_i$ meeting a fixed bounded time interval. We take
half-open cubes and count pairs $(Q,i)$, writing $Q$ when the strip index is
understood. We say that $T$ meets $Q$, written $T\sim Q$, if
$|x_T(t_Q)-x_Q|\le C_{\rm hit}\ell(Q)$. Choose $C_{\rm hit}$ large enough
that a ray meeting a child meets every ancestor, using the speed bound and
the displacement of the centers. The strip index of a finest cube is carried
to its ancestors. Each pair is counted once. If some ray-strip pairs are
unavailable at the outset, we count only available labels and charge only
new assignments. Assigning at most $\cL$ strips to each label costs at most
$\sum_T a_T\#\mathcal D_T\le\cL W_*$. Taking unions of assignments can only
decrease the remaining mass.

At generation $r$ of the geometric induction, starting at $r=0$, a nonterminal
call uses the margin $\dist(t_Q,I_i)\le C(r+1)D_0^{-\lambda_*/2}$ for its target
cubes. Section~\ref{sec:13} specifies $\lambda_*$. Ancestor centers within a tree
can lie outside the strip. At a terminal call we allow the entire time interval
for every strip. Angular rescaling preserves normalized time.

In the original coordinates each change of center moves the base point by
$O(R/\lambda)$, and reducing the radius cannot increase this ratio.
The induction for the linear estimate has $O(\log R_{\rm init})$ generations,
where $R_{\rm init}$ is the initial radius. The depth of the geometric induction
depends only on the fixed exponents. Hence the total displacement is
$O((1+\log R_{\rm init})R_{\rm init}^{-\eps_0})=o(1)$.
The changes of slope in the original chart sum to $O(D_{\min}^{-1})$ by
the product formula, since each nontrivial angular magnification is at least two.
At constant scales we use a fixed finite subdivision. Choose the initial charts
with these margins so that all segments, cutoffs and balls used below lie
in the enlarged domains.

\section{Random normals and the slicing estimate}\label{sec:3}
Four directions in $\R^5$ in general position determine a pair of unit normals.
We first show that, under two quantitative nonconcentration hypotheses, a positive
proportion of these pairs avoid a prescribed exceptional set. We then average a
four-linear incidence bound over the resulting slices.

\subsection{Random normals to sampled directions}\label{start:3}

On $S^j$ and its great subspheres, $|\cdot|$ denotes normalized Hausdorff measure in the
appropriate dimension. We write $N_r$ for the open $r$-neighborhood. The choice between chordal
and spherical distance affects only the constants below. By a bounded affine chart we mean a
patch of the sphere parametrized, up to an orthogonal transformation, by
$x\mapsto(x,1)/|(x,1)|$ for $x$ in a fixed bounded ball. This map is bi-Lipschitz.

\begin{lemma}[Random normals]\label{lem:normals}
Let $1\le j\le4$ and fix $0<a\le1$, $\eta_1>0$ and $C\ge1$. There exist
$b_{\max},k_{\max}>0$ such that the following holds for every fixed $0<b<b_{\max}$,
$0<k<k_{\max}$ and $g>0$ and all sufficiently large $D$. Let $D^{-1}\le\kappa\le D^{-a}$
and let $\mu$ be a Borel probability measure on a bounded affine chart of $S^j$ satisfying
\begin{equation}
\mu(B(v,r))\le C D^b r\quad(\kappa\le r\le1),\quad
\sup_{\dim V=j}\mu(N_{D^{-k}} V)\le C D^{-g}.
\tag{5}\label{eq:5}
\end{equation}
Here $V$ ranges over the hyperplanes through the origin in $\R^{j+1}$.
If $E\subset S^j$ and $|N_{C\kappa}E|\le D^{-\eta_1}$, then there is a Borel set of tuples
$(v_1,\ldots,v_j)$ of $\mu^{\otimes j}$-measure bounded below by a positive constant on which
$$
|v_1\wedge\cdots\wedge v_j|\gtrsim D^{-(j-1)k},
\quad\text{and both common unit normals lie outside } E.
$$
The upper bounds $b_{\max}$ and $k_{\max}$ can be chosen independently of $g$. The lower
bound on $D$ may depend on $g$.
\end{lemma}

We first replace $E$ by $E_0=\overline E\cup(-\overline E)$. Indeed,
$N_r\overline E=N_rE$ for open neighborhoods, and adjoining the antipodal set at most doubles
the measure. For any nonempty $F\subset S^j$ and $R\ge r>0$, choose a maximal $r$-separated
subset of $F$. Comparing the disjoint balls of radius $r/3$ about its points with the balls
of radius $2R$ that cover $N_RF$, we obtain
$$
|N_RF|\lesssim (R/r)^j |N_rF|\quad(0<r\le1).
$$
Thus we may enlarge the neighborhood of the exceptional set by any fixed factor. We can
also enlarge the width of the hyperplane bands in \eqref{eq:5} by a fixed factor. In fact,
if the band with unit normal $(\zeta,\zeta_0)$ meets the bounded affine chart, then
$|\zeta|\gtrsim1$ and the band in these coordinates satisfies
$|\zeta\cdot x+\zeta_0|\lesssim D^{-k}$. Translating the central hyperplane along its
affine normal covers this set by a bounded number of bands of the original width.

\subsubsection{Tubes of large mass}

We first work with a probability measure satisfying the ball bound $CD^b r^t$ at all scales
$0<r\le1$, where $1/2<t\le1$. We retain the second bound in \eqref{eq:5}.
In affine coordinates the pushforward $\nu$ satisfies the same bounds, up to constants,
for balls and for neighborhoods of affine hyperplanes. At the end of the proof we pass
from \eqref{eq:5} to a ball bound at all scales.

Suppose that $j\ge2$. Choose $p\gg b+k$ and set $A=D^{-p}$ and $w=D^{-100p}$.
We truncate all tubes about lines to a fixed large ball containing the coordinate patch.
Call a tube of width $w$ heavy if its $\nu$-mass is at least $A$. We show that all pairs
of points lying together in some heavy tube belong to a single Borel set of
$(\nu\otimes\nu)$-measure $o(1)$. We may multiply $w$ by any fixed constant.

Choose a maximal family of heavy tubes such that any two have intersection of mass at most
$A^2/2$. For any $m$ members of this family, let $q$ be their multiplicity function and set
$B=\int q\dd\nu$. By Cauchy--Schwarz,
$$
(mA)^2\le B^2\le\int q^2\dd\nu\le B+m^2A^2/2\le B+B^2/2.
$$
Hence $B\le2$ and $m\le2/A$, so the successive selection of tubes terminates after finitely
many steps. Every omitted heavy tube intersects a selected tube in a set of mass greater
than $A^2/2$. The ball bound gives two points in the intersection at distance
$\gtrsim(A^2/D^b)^{1/t}$ from one another. Each axis makes an angle
$O(w(D^b/A^2)^{1/t})$ with the line through these points, where we take the smaller angle
between two lines. Thus, inside the fixed large ball, the omitted tube lies in the selected
tube enlarged to width $w'=Cw(D^b/A^2)^{1/t}$.

In the first coordinate of the product space, discard all intersections of two enlarged
tubes whose axes make an angle of at least $cD^{-k}$. Each intersection has diameter
$O(w'D^k)$, since the difference of two points in it has a component of length $O(w')$
perpendicular to each axis. The discarded mass is at most
$$
C A^{-2}D^b(w'D^k)^t
\lesssim D^{4p+2b-100pt+kt}=o(1).
$$
For each remaining $x$ in the union of the enlarged tubes, fix the axis of any such tube
containing $x$. Within the large ball all the enlarged tubes containing $x$ lie at distance
$O(w'+D^{-k})=O(D^{-k})$ from this axis. The axis lies in an affine hyperplane, so by the
second bound in \eqref{eq:5} the possible second points have total mass $O(D^{-g})$.
The finite union of the Cartesian squares of the enlarged tubes therefore gives the desired
Borel set. This estimate requires only $g>0$ and imposes no upper bound on $p$ in terms
of $g$.

\subsubsection{Radial projections and induction on the dimension}

\head{Projection of separated sets}
We apply Ren's radial projection theorem \cite[Theorem~1.13 and Definition~2.2]{Ren} with
plane dimension $1$, $s=t$, $\sigma=t'$ and $\epsilon=1$, where $0<t'<t\le1$.
In the form we need, the two measures have supports in the unit ball at distance comparable
to one from each other. Each measure has total mass and $t$-dimensional Frostman constant
at most one. Given $K\ge K_0$ and $0<r_0\le1$, we may discard the pairs lying together in
some heavy tube of width $r_0$ and a further exceptional set of product measure $O(K^{-1})$.
Here we may take a tube to be heavy whenever the sum of the two measures on it is at least
$K^{-1}$. For every first point and every tube of width $r$ through it,
the remaining second points in the tube have mass at most $C K^N r_0^{-t'-N}r^{t'}$.
Here $N$ depends only on the fixed exponents and the dimension. We may take a Borel superset
of the further exceptional set with the same product measure.

Choose $b_1\gg b+k$ and first discard pairs at distance at most $D^{-b_1}$, of total
measure $O(D^{b-b_1t})$. Divide the remaining distances into dyadic intervals $[\ell,2\ell)$.
For each interval group the points into half-open cubes of side $c_j\ell$, with $c_j$
chosen so that the diameter is less than $\ell/10$. For each pair of cubes that occurs,
take their entire product. The two supports are then separated by a distance comparable to
$\ell$, and the total number of product sets is $D^{O(b_1)}$. On each product, apply the
same translation and dilation by $c/\ell$ to the two cubes so that they lie in the unit ball
with separation comparable to one. A ball of radius $r$ has mass at most $C D^b(\ell r)^t$
after rescaling. Multiplying each restricted measure by $D^{-C_3b_1}$ thus gives the
normalization required above.

Take $p\gg C_3b_1$, $K=D^p$ and $r_0=D^{-100p}$. Every heavy tube pulls back to a tube of
width at most $Cw$ and $\nu$-mass at least $A$, since the two cubes are disjoint and the
normalization only decreases mass. The same Borel set constructed above covers the pairs
in heavy tubes from all the products, so its contribution is $o(1)$ in total. If there
are at most $D^{C_{\rm blk}b_1}$ products, then undoing both normalizations and summing over
the products bounds the total measure of the further exceptional sets by
$C D^{(C_{\rm blk}+2C_3)b_1-p}$. This is $o(1)$ for $p>(C_{\rm blk}+2C_3+1)b_1$.

For a fixed first point, only the normalization of the second measure has to be undone,
at a cost of $D^{C_3b_1}$. A ball of radius $r$ in the space of radial directions from $x$
corresponds in the rescaled coordinates to a tube of width $O(r)$ through the image of $x$.
Undoing the normalization and summing over all relevant products, we find that the image of
the restricted second measure under $y\mapsto(y-x)/|y-x|$ satisfies the ball bound
$$
C D^{O(b_1)}K^N r_0^{-t'-N}r^{t'}\le D^{C_4p}r^{t'}.
$$
By Fubini's theorem and Markov's inequality, after discarding a set of first points of mass
$o(1)$, each remaining first point retains a set of second points of mass $1-o(1)$.

For $v=(x,1)/|(x,1)|$ we have
$\pi_{v^\perp}(y,1)=\pi_{v^\perp}(y-x,0)$. The smallest singular value of the linear map
$u\mapsto\pi_{v^\perp}(u,0)$ is at least $|v_{j+1}|$, which is bounded below on the chart.
After normalization on the respective unit spheres, the induced map and its inverse have
uniform Lipschitz constants. Thus the pushforward under
$$
\Pi_v(v')=\pi_{v^\perp}v'/|\pi_{v^\perp}v'|
$$
satisfies the same ball bound, with a possible increase in $C_4$. For $n\in v^\perp$,
$|n\cdot v'|=|\pi_{v^\perp}v'|\,|n\cdot\Pi_v(v')|\le |n\cdot\Pi_v(v')|$.
Consequently the preimage of a hyperplane band under $\Pi_v$ lies in the original band of
the same width. Cover $S_v=S^j\cap v^\perp$ by a fixed finite number of bounded charts.
Restrict the projected measure to one chart containing a fixed positive proportion of its
mass and normalize it to a probability measure. The resulting measure still satisfies the
second bound in \eqref{eq:5} and the ball bound $CD^{C_4p}r^{t'}$ at all scales.

\head{Averages over sections}
Let $F\subset S^j$ be the current closed exceptional set, with $j\ge2$. For any fixed
$C_5\ge1$, write
$$
h_F(v)=|N^{S_v}_{C_5\kappa}(F\cap S_v)|.
$$
This is a Borel function. Indeed, on the compact incidence set $\{(v,n):v\cdot n=0\}$,
the condition that there exist $m\in F\cap S_v$ with $|m-n|<C_5\kappa$ describes a countable
union of projections of compact sets, obtained by imposing $|m-n|\le C_5\kappa-1/q$
for $q=1,2,\ldots$. Using finitely many local orthonormal frames to identify $S_v$
isometrically with $S^{j-1}$, we obtain measurability by integrating against a fixed
spherical measure. We take the neighborhood of an empty section to be empty.

For $n\in N^{S_v}_{C_5\kappa}(F\cap S_v)$ and $|s|\le\kappa$, the point
$m=\sqrt{1-s^2}\,n+sv$ lies in $N_{(C_5+2)\kappa}F$ and satisfies $|m\cdot v|\le\kappa$.
The surface Jacobian $(1-s^2)^{(j-2)/2}$ is uniformly comparable to one in this range.
Writing $H(m)=\mu\{v:|m\cdot v|\le\kappa\}$, we obtain by Tonelli's theorem and Cauchy--Schwarz
$$
\int h_F(v)\dd\mu(v)
\lesssim \kappa^{-1}\int_{N_{(C_5+2)\kappa}F} H(m)\dd m
\le \kappa^{-1}|N_{(C_5+2)\kappa}F|^{1/2}\|H\|_2.
$$
Two bands with normals $v,v'$ have intersection of measure at most
$C\kappa^2/\max(\kappa,|v\wedge v'|)$. For $|v\wedge v'|\le10\kappa$ we use the area of a
single band. Otherwise, in orthonormal coordinates on the plane spanned by the normals,
the two bands constrain the two corresponding components to a parallelogram near the origin
of area $O(\kappa^2/|v\wedge v'|)$. The projection of surface measure has bounded density
there, including when $j=2$. Decomposing $\min(|v-v'|,|v+v'|)$ into dyadic ranges starting
at $\kappa$ and using the ball bound with $t\le1$, we obtain
$$
\|H\|_2^2\lesssim
\iint\frac{\kappa^2}{\max(\kappa,|v\wedge v'|)}\dd\mu(v)\dd\mu(v')
\lesssim D^b\kappa^{1+t}\log(2/\kappa).
$$
Suppose that $|N_{C\kappa}F|\le D^{-\eta}$ and $b+1-t<\eta/4$.
The neighborhood comparison and $\kappa\ge D^{-1}$ give
$$
\int h_F(v)\dd\mu(v)
\lesssim D^{b/2}\kappa^{-(1-t)/2}\sqrt{\log(2/\kappa)}\,D^{-\eta/2}
\lesssim D^{-3\eta/8}\sqrt{\log(2D)}.
$$
It follows that $h_F(v)\le D^{-\eta/4}$ outside a set of first points of mass $o(1)$.

\head{Reduction of the dimension}
For each first point $v$ satisfying both the projection and the section estimates, use the
normalized measure constructed above on $S_v$ and the closed exceptional set $F\cap S_v$.
The common normals in $v^\perp$ to the projections of the remaining $j-1$ directions are
precisely the common normals to all $j$ original directions. At the last step, $j=1$,
a rotation through a right angle gives a unit normal. Since $F=-F$, either sign gives the
same exceptional event. A maximal $\kappa$-separated subset of $F$ gives a cover by
$O(\kappa^{-1}|N_{C\kappa}F|)$ arcs of radius $\kappa$, so the exceptional directions have
mass at most $CD^b\kappa^{t-1}|N_{C\kappa}F|=o(1)$.

At each step the restriction of the second measure has mass bounded below by a fixed
positive constant before normalization, uniformly in the admissible $v$. For $j-1$
independent samples, passing back to the original measure thus costs only a fixed factor.
No measurable choice of the projected chart is needed. For each $v$ we obtain the lower bound
for the corresponding section of the event in the original product space, and then apply
Fubini's theorem to that event. It is Borel since the Hodge dual of the normalized wedge
product is continuous wherever the wedge product is nonzero, and we require both signs to
avoid a closed set.

There are at most three reductions in dimension. Start with the exponent $\eta_1/2$ in the
area bound and divide it by four at each reduction. First choose
$1=t_0>t_1>\cdots>t_{j-1}>1/2$ so that $1-t_i$ is less than one eighth of the area exponent
at the corresponding step. This fixes $N$ in each application of Ren's theorem.
At each step we may take $b_1$ and then $p$ to be sufficiently large fixed multiples of
$b+k$, and the loss exponent in the next ball bound is $C_4p$. Working backwards from the
last step, we can therefore choose upper bounds for the successive loss exponents and a
common upper bound for $k$ so that $b+1-t<\eta/4$ throughout. All these choices are
independent of $g$.

Having obtained a positive proportion of tuples whose normals avoid the closed exceptional
set, return to the original sampling space. For $i=2,\ldots,j$ successively discard the
tuples for which $v_i$ lies at distance less than $D^{-k}$ from
$\operatorname{span}(v_1,\ldots,v_{i-1})$. For each fixed choice of the preceding vectors
their span lies in some hyperplane, so \eqref{eq:5} bounds the loss at each step by
$O(D^{-g})$. The Gram--Schmidt formula gives the required lower bound for the wedge product.

\head{Removal of the smoothing}
For the original measure, whose ball bound in \eqref{eq:5} holds only for $r\ge\kappa$,
perturb each sample independently according to normalized surface measure on the ball of
radius $c\kappa$ about it. For $r<\kappa$ the new ball mass is at most
$CD^b\kappa(r/\kappa)^j\le CD^b r$, and for $r\ge\kappa$ we use the original ball bound.
Taking $k<a/4$, we retain the band bound by enlarging the width by a fixed factor.
Apply the argument for all scales with initial closed exceptional set
$$
F=\{n:\dist(n,E_0)\le C_6 D^{3k}\kappa\}.
$$
Choose $3jk<\eta_1/4$. The neighborhood comparison gives
$|N_{C\kappa}F|\le D^{-\eta_1/2}$ for all sufficiently large $D$. The perturbation changes
the wedge product by $O(\kappa)$, whereas the wedge product of each selected perturbed
tuple has norm at least $c'D^{-(j-1)k}$. The original wedge product therefore has norm at
least half this lower bound, and the unit normals change by $O(D^{(j-1)k}\kappa)$.
Since $j\le4$, taking $C_6$ sufficiently large ensures that every selected perturbed tuple
comes from a tuple satisfying the wedge product bound with both normals outside $E_0$.
By this coupling the original product measure of the latter Borel set is bounded below
by a positive constant. This proves Lemma~\ref{lem:normals}.

\subsection{Directional exclusions and a slicing estimate on a tree of cubes}\label{sec:4}

We use the following procedure in both the geometric and the analytic estimates. On a tree
of dyadic cubes in space-time, fix a strip index and a family of labels with nonnegative
weights. If the same cube occurs with a different strip index, we treat that occurrence in
a separate tree. We write $T\sim P$ if, at the time of the center of $P$, the spatial
distance from the ray to the center is at most $C_{\rm hit}\ell(P)$. Let $C_v$ bound the
speed. The space-time displacement from the center of a child to the center of its parent
$P$ is at most $C\ell(P)$. Taking $C_{\rm hit}/2\ge C(1+C_v)$ ensures that a ray meeting
a child meets every ancestor. We first test which rays meet the root. If the procedure
has not stopped at the parent of $P$, the labels entering $P$ are precisely
$$
\mathcal T_P^{\rm in}
=\mathcal T_{\rm parent}^{\rm out}\cap\{T:T\sim P\}.
$$
Throughout this tree the labels and their weights remain fixed. We allow only the two
types of directional exclusions below. Write $\mathcal T_P^{\rm out}$ for the set retained
after the exclusions and $M_P$ for its mass.

\begin{enumerate}
\item Fix small angular boxes $j$ of diameter $O(D^{-C_1k})$ and a representative of each
box, where $C_1$ is a sufficiently large fixed constant. There are $O(D^{3C_1k})$ boxes.
Assign each label to a unique box, allowing the frequency supports to overlap a bounded
number of times. If the mass in some hyperplane band of width $CD^{-k}$, as determined
by the representative directions, exceeds $D^{-g}$ times the current mass, delete all
boxes in the band. Along any path this operation either keeps a box intact or deletes it
in its entirety.
\item If the mass in a cap of dyadic width $u\ge\kappa$ in the slope variables exceeds
$D^{b_i}u$ times the current mass, delete the cap. At each width use a grid of bounded
overlap with a fixed enlargement so that each cap of that width lies in a test cap.
Here $i$ indexes the block of depths containing the current cube, and $b_i$ will be chosen
below. Delete all labels whose centers lie in the cap. In the analytic application the
corresponding multiplier vanishes on the entire frequency window of each deleted packet.
In the transition region we may still count the squared moduli of the original coefficients.
\end{enumerate}

After each deletion, test both conditions again with the remaining mass. Stop if the mass
is zero. If it falls below $D^{-B_0}$ times the initial mass of the tree, declare the cube
negligible and stop. In the combinatorial estimates we assign mass zero to this cube and
its descendants and estimate the resulting error separately. If each operation of a given
type removes at least a fraction $q\in(0,1)$ of the current mass, the number $m$ of such
operations before the last deletion is at most $B_0\log D/q$, since
$(1-q)^m\le e^{-mq}$. When $q\ge1$ the condition for deletion cannot hold. Thus each cube
requires at most $O(D^g\log D)$ hyperplane bands and, for each width $u$, at most
$O(D^{-b_i}u^{-1}\log D)$ caps. Summing along a path costs one more logarithmic factor.

Take $C_1k<c_0$. Both the variation $O(D^{-c_0})$ of the direction field across the chart
and the error in using a representative are then much smaller than $D^{-k}$. Increasing
the test constant, we may therefore test the hyperplane bands at the center of the chart.
For caps we use the slopes directly. The parameters $D,\kappa$ and the angular grid are
fixed for the whole tree, whose depth is bounded in advance by $C_*\log(2D)$. In the
analytic application each new packet decomposition starts a new tree.

For $T\sim U$, the spatial part of the line obtained by freezing the velocity at $z_U$ is
$x_T^{U,\mathrm{lin}}(t)=x_T(t_U)+(t-t_U)v_{z_U}(\omega_T)$.
When $|t-t_U|\le C\ell(U)$, the distance from the trajectory to $z_U$ is at most
$C'(1+C_{\rm hit})\ell(U)$. Integrating the variation of the velocity field with the base
point gives
$$
\sup_{|t-t_U|\le C\ell(U)}|x_T(t)-x_T^{U,\mathrm{lin}}(t)|
\lesssim (1+C_{\rm hit})D^{-c_0}\ell(U)^2.
$$
First fix $C_{\rm hit}$ in the incidence test with a fixed margin for the displacement
of the centers and the speed bound. In the decomposition into shells below we then choose
the enlargement factor $C_3$ for the ancestors so that the freezing error and the
perpendicular distance fit within this margin.

\begin{proposition}[Local slicing estimate]\label{prop:slice}
For any fixed $a,\xi>0$ one can choose the parameters of the directional exclusions in
advance so that the following estimate holds simultaneously for every ancestor $U$ in the
tree. Let $V$ run over a collection of distinct descendants at the same level, and set
$H=\ell(U)/\ell(V)$ and $\tau=H^{-1}$, where $D^{-1}\le\kappa\le\tau\le D^{-a}$.
After rescaling $U$ to unit side length, suppose that throughout the time interval of $U$
the rays meeting $U$ stay within $O(\tau)$ of their respective lines with velocity frozen
at the center of $U$. Suppose that both exclusion tests have been completed at every
target cube $V$ with $M_V>0$ and that along each such path
$$
M_P\le L\,M_U\,\ell(P)/\ell(U)
\quad(U\supseteq P\supseteq V),\quad L\ge1.
$$
At intermediate levels one may perform only the incidence test, provided the actual retained
mass also satisfies this bound. Then
\begin{equation}
\boxed{\displaystyle\sum_V M_V^{4/3}
\lesssim D^\xi H^{-1/3} L^{1/3} M_U^{4/3}.}
\tag{A}\label{eq:A}
\end{equation}
\end{proposition}

In the analytic application, if a new packet decomposition starts at $U$, we may bound
$M_U$ by the total energy before the exclusions, using this value both in the hypothesis
on the paths and in the conclusion. Only root labels meeting $U$ enter the
average over normals. If another decomposition is made along a path, the present application
of the slicing estimate must end there.

\subsubsection{Mass in a fixed angular box at an ancestor}

We now prove Proposition~\ref{prop:slice}, considering only cubes with $M_V>0$.
We use $a_T$ for either the squared modulus of a coefficient in a single packet decomposition
or the weight of a geometric label. The probability measure on directions to which we apply
Lemma~\ref{lem:normals} is
$$
\mu_V=M_V^{-1}\sum_{T\in\mathcal T_V^{\rm out}}a_T\delta_{g_{z_U}(\omega_T)}.
$$
Since the map from slopes to frozen directions is bi-Lipschitz, the cap test gives the
ball bound in \eqref{eq:5} with $b=b_i$. The exclusion of whole boxes gives the hyperplane
band bound in \eqref{eq:5}. Here it suffices that the direction field vary by less than
$D^{-k}$ across the chart, even if the variation exceeds $\kappa$. We always test near
tangency using the same map $g_{z_U}$.

Divide the depths into blocks of length $\lfloor b_0\log_2D\rfloor$, with $b_0\ll\xi$.
The depth bound $C_*\log(2D)$ allows us to fix an upper bound for the number of blocks
in advance. First choose $\eta_1\ll\xi$, then $b_1$ sufficiently small as in
Lemma~\ref{lem:normals}. For successive blocks choose $\eta_i\ll\min_{m<i}b_m$ and then
an admissible $b_i$. Finally take $k$ below all the resulting upper bounds and small enough
that $3k<a$. We may then take $g$ to be any sufficiently small positive number. Here $b_0$
refers only to the block length. We make these choices once for the whole tree, independently
of $U$ and $V$.

Translate and dilate $U$ to a unit cube. Write $v_T=g_{z_U}(\omega_T)$ and let $q_T$ be
the point on the frozen line at time $t_U$. For $n\in S^4$ call a label nearly tangent to
$n^\perp$ if $|n\cdot v_T|\le C\kappa$. Assign $V$ to the unique layer
$m=\lfloor n\cdot z_V/\tau\rfloor$ and each nearly tangent label to all layers satisfying
$|n\cdot q_T-m\tau|\le C_2\tau$. Since $|q_T-z_V|=O(1)$, the freezing error is $O(\tau)$
and $\kappa\le\tau$, a sufficiently large choice of $C_2$ ensures that every nearly tangent
label meeting $V$ is assigned to its layer. Each label belongs to a bounded number of layers.

Let $B_V(n)$ be the retained mass of nearly tangent labels in $V$, and let $\mathcal I_V$
be the set of boxes of positive retained mass in $V$. For $j\in\mathcal I_V$ let
$A_{V,j}(n)$ be the mass of nearly tangent labels retained at $U$ in box $j$ for which
$|n\cdot(q_T-z_V)|\le(C_2+2)\tau$. These labels need not meet $V$.
Integrating the contribution of each label gives
$$
\int B_V(n)\dd n\lesssim\kappa M_V.
$$

\head{Caps deleted in earlier blocks}
Suppose that $V$ is in block $i$. For each cap deleted along the path from $U$ to $V$
in a block strictly preceding block $i$, exclude the normals $n$ for which the image of
the cap under $g_{z_U}$ meets the band of width $C\kappa$ about $n^\perp$. Take the caps
to be closed for this purpose and denote the union of the excluded sets by $E_{\rm old}$.
A cap of width $u$ has image of diameter $O(u)$ and hence excludes a set of normals of
measure $O(u+\kappa)=O(u)$. Summing the bounds on the numbers of caps along the path,
we obtain, even with any fixed enlargement of the width in the test for near tangency,
$$
|E_{\rm old}|\lesssim\cL\sum_{m<i}D^{-b_m}.
$$
For each $j\in\mathcal I_V$ no hyperplane exclusion on the path has removed box $j$.

\head{Integration over shells}
Set $d_T=(I-v_Tv_T^\top)(q_T-z_V)$ and $l_T=|d_T|$. The two conditions on the normal in
the definition of $A_{V,j}$ imply $|n\cdot d_T|\lesssim\tau$. Since $v_T\perp d_T$, for a
label in a shell $l_T\sim l$ with $l\ge\tau$ these conditions restrict $n$ to a set of
measure at most $C\kappa\min(1,\tau/l)$. In the innermost shell $l_T\le\tau$ we use only
the area of a single band.

Let $P_0$ be the last ancestor on the path before the current block, taking $P_0=U$ if
there is no such ancestor or if it strictly contains $U$. Thus $\ell(P_0)\lesssim D^{b_0}\tau$.
For each shell, take the smallest ancestor $P$ on the path with side length at least
$\max(\ell(P_0),C_3 l)$, taking $P=U$ if this threshold exceeds the side length of $U$.
For the innermost shell take $l=\tau$. Then
$$
\ell(P)\lesssim \max(D^{b_0}\tau,l).
$$
If $P\ne U$, the perpendicular distance to the frozen line and the speed bound first give
a bound $C(l+\tau)$ for the spatial distance from the actual ray at time $t_V$ to $x_V$.
Indeed, the point on the line nearest to $z_V$ differs from it in time by at most $l_T$,
and the error in replacing the line by the ray at $t_V$ is $O(\tau)$. Passing to time
$t_P$ gives a spatial distance to $x_P$ of at most $C(l+\tau)+C(1+C_v)\ell(P)$. Choosing
$C_3$ sufficiently large after $C_{\rm hit}$ as above ensures that $T$ meets $P$.
If $P=U$, the label is already on the list at $U$.

For $n\notin E_{\rm old}$ every label in this shell counted by
$\sum_{j\in\mathcal I_V} A_{V,j}(n)$ thus belongs to the fixed set
$\mathcal T_P^{\rm out}$. Indeed, it meets every ancestor of $P$, its box has survived
every hyperplane exclusion, and no cap deleted between $U$ and $P$ can contain its nearly
tangent direction. We may therefore restrict to the fixed list at $P$ before integrating
the contribution of each label. By the bound along the path, the integral for this shell
is at most $C\kappa\min(1,\tau/l)\,L M_U\ell(P)$. Summing over the dyadic shells gives
$$
\int_{S^4\setminus E_{\rm old}}\sum_{j\in\mathcal I_V} A_{V,j}(n)\dd n
\lesssim \log(2D)D^{b_0}\kappa\tau L M_U.
$$
The same argument applies when both the tangency and layer tests are enlarged by fixed
factors, provided we enlarge the tangency test defining $E_{\rm old}$ accordingly.

\subsubsection{Averaging over normals and the four-linear estimate}

Write $A_V=\sum_{j\in\mathcal I_V} A_{V,j}$ and set
$$
B_{\rm cut}=D^{2\eta_i}\kappa M_V,\quad
A_{\rm cut}=\log(2D)D^{2\eta_i+b_0}\kappa\tau L M_U.
$$
Let $E_V$ be the union of $E_{\rm old}$, $\{B_V>B_{\rm cut}\}$ and $\{A_V>A_{\rm cut}\}$.
For any prescribed $C_4$, use a superscript $+$ to indicate sufficiently large fixed
enlargements of the tangency and layer tests and of the exclusions for earlier caps.
Since $|q_T-z_V|=O(1)$ and $\kappa\le\tau$, these enlargements allow the normal to vary
by less than $C_4\kappa$, so
$$
N_{C_4\kappa} E_V\subset E_{\rm old}^+
\cup\{B_V^+>B_{\rm cut}\}
\cup\left(\{A_V^+>A_{\rm cut}\}\setminus E_{\rm old}^+\right).
$$
Apply Markov's inequality on the complement of $E_{\rm old}^+$ for the last set and on the
whole sphere for the second. The two integral bounds give measure $O(D^{-2\eta_i})$ for
each. By the choice of the block parameters the whole union has measure at most $D^{-\eta_i}$.

Let $b_{V,j}(n)$ be the retained mass of nearly tangent labels in box $j$ at $V$. Apply
Lemma~\ref{lem:normals} to $\mu_V$ and the exceptional set $N_{2\kappa}E_V$, taking $C_4$
sufficiently large in the last inclusion. A fixed positive proportion of the ordered
quadruples have wedge product of norm $\gtrsim D^{-3k}$ and both their common unit normals
at distance at least $2\kappa$ from $E_V$. For each such quadruple all four directions
are nearly tangent to $n^\perp$ for every $n$ in a ball of radius $c\kappa$ about either
normal. Each ball has measure $\gtrsim\kappa^4$. Let $\mathcal J$ consist of the ordered
quadruples of boxes for which every choice of a direction from each box gives a wedge
product of norm $\gtrsim D^{-3k}$, with half the preceding lower bound. Since the boxes
have diameter $O(D^{-C_1k})$ and $C_1>3$, the boxes of each selected quadruple belong to
$\mathcal J$. Expanding the products of masses and integrating term by term gives
$$
\int_{S^4\setminus E_V}
\sum_{(j_1,\ldots,j_4)\in\mathcal J}
\prod_{h=1}^4 b_{V,j_h}(n)\dd n \gtrsim \kappa^4 M_V^4.
$$
On the domain of integration $0\le b_{V,j_h}(n)\le B_{\rm cut}$. Replacing each of the
four factors by its cube root therefore multiplies the lower bound by $B_{\rm cut}^{-8/3}$,
giving
$$
\int_{S^4\setminus E_V}
\sum_{(j_1,\ldots,j_4)\in\mathcal J}
\prod_{h=1}^4 b_{V,j_h}(n)^{1/3}\dd n
\gtrsim D^{-16\eta_i/3}\kappa^{4/3} M_V^{4/3}.
$$

\head{The four-linear upper bound}
Fix a normal $n$, a layer $m$ and a quadruple of boxes in $\mathcal J$. Write $A_{n,m,j}$
for the total mass at $U$ of nearly tangent labels in box $j$ assigned to this layer.
Project the frozen lines in the layer onto $n^\perp$. From each box choose the projection
of an actual nearly tangent direction as a column of a basis matrix. If a box is empty,
the corresponding product vanishes. Since $\kappa\le D^{-a}\ll D^{-3k}$, projection changes
each chosen direction by $O(\kappa)$, so the determinant of the four columns has absolute
value $\gtrsim D^{-3k}$. The matrix has bounded norm and its inverse has norm $O(D^{3k})$.
After applying this inverse, the directions of each family make angles
$O(D^{-(C_1-3)k})$ with the corresponding coordinate axis. Fix a large integer $A_0$ and
take $D$ sufficiently large that these angles are at most $1/A_0$.

In the new coordinates use a grid with finest side length $r=D^{3k}\tau$ and tubes of
radius $Cr$. If a nearly tangent label in one of the four boxes meets $V$, its tube meets
the fine cube containing the transformed projection of $z_V$. The map back to $n^\perp$
has bounded norm and the layer has width $\tau$ in the normal coordinate. Thus each fine
cube accounts for at most $C(r/\tau)^4=CD^{12k}$ original centers in the layer.

Choose a top cube containing all transformed centers, of side length $r$ times an integer
power of $A_0$. Since the transformed set has diameter $O(D^{3k})$, we need at most
$1+\log_{A_0}(CH)$ subdivisions from the top to the finest scale. For a parent cube $P$
of side length $A_0 l$, $l\ge r$, let $m_h(P)$ be the mass of tubes of the $h$th family
meeting $P$. Subdivide $P$ into cubes of side length $l$. The portion of each tube of
family $h$ in $P$ projects onto the three coordinates other than $h$ with diameter at most
$Cl$, uniformly in $A_0$, by the angle bound $1/A_0$. Write $i$ for the four-dimensional
index of a child and $\widehat i_h$ for its three-dimensional index with coordinate $h$
omitted.

Let $f_h(\widehat i_h)$ be the mass of tubes whose projections meet the corresponding
three-dimensional child, intersecting each tube with $P$ before projecting. Thus
$\sum f_h\lesssim m_h(P)$ and $m_h(P_i)\le f_h(\widehat i_h)$ for each child $P_i$.
The discrete Loomis--Whitney inequality \cite{LW} gives
$$
\sum_i\prod_{h=1}^4 m_h(P_i)^{1/3}
\le\sum_i\prod_{h=1}^4 f_h(\widehat i_h)^{1/3}
\le\prod_{h=1}^4\left(\sum_{\widehat i_h} f_h(\widehat i_h)\right)^{1/3}
\lesssim\prod_{h=1}^4 m_h(P)^{1/3}.
$$
For completeness, the functional form follows by induction on the dimension. In dimension
two the sums separate and give equality. In dimension $d$ first sum over the last coordinate,
applying H\"older's inequality with $d-1$ equal exponents to the first $d-1$ factors.
Set $g_h=\sum_{i_d} f_h$ for $h<d$. Separating the last factor by H\"older's inequality
with exponents $d-1$ and $(d-1)/(d-2)$ gives the upper bound
$$
\left(\sum f_d\right)^{1/(d-1)}
\left(\sum_{i_1,\ldots,i_{d-1}}\prod_{h<d}g_h^{1/(d-2)}\right)^{(d-2)/(d-1)}.
$$
Applying the inequality in dimension $d-1$ to the second sum gives the desired form.

We use the same coordinates at every level and pass up the tree only the tubes that
actually meet the cube in question. Given $\xi'>0$, choose $A_0$ sufficiently large that
the product of the constants over all levels satisfies
$C^{1+\log_{A_0}(CH)}\lesssim D^{\xi'}$, using $H\le D$. Including the multiplicity at
the finest scale, we obtain the upper bound $CD^{12k+\xi'}\prod_h A_{n,m,j_h}^{1/3}$
for the fixed layer and quadruple of boxes.

We use this bound only for layers and quadruples for which some $V$ in the layer
satisfies $n\notin E_V$ and $b_{V,j_h}(n)>0$ for all four indices. Then $j_h\in\mathcal I_V$ and
the definition of the layer gives $A_{n,m,j_h}\le A_{V,j_h}(n)$. Writing
$A_h=A_{n,m,j_h}$, we have $A_1\le A_{\rm cut}$, so the arithmetic--geometric mean
inequality gives
$$
\prod_{h=1}^4 A_h^{1/3}
\le A_{\rm cut}^{1/3}(A_2+A_3+A_4)/3.
$$
Each label is assigned to a bounded number of layers and is nearly tangent for a set
of normals of measure $O(\kappa)$. Hence
$\int\sum_{m,j} A_{n,m,j}\dd n\lesssim\kappa M_U$.
Summing over ordered quadruples of boxes costs at most a further factor $D^{Ck}$.
Comparing this upper bound with the sum of the lower bounds over $V$ and canceling
$\kappa^{4/3}$ on both sides gives
$$
\sum_V M_V^{4/3}
\lesssim (\log(2D))^{1/3} D^{6\eta_i+b_0/3+Ck+\xi'}
\tau^{1/3}L^{1/3}M_U^{4/3}.
$$
All $V$ at this level lie in the same block. Choosing the parameters in the order specified
above so that $6\max_i\eta_i+b_0/3+Ck+\xi'<\xi$, we absorb the logarithm and obtain
\eqref{eq:A}.

\section{Sampling on sparse sets and a lower bound for the cone kernel}\label{sec:5}
We first work with a set of marked points in a single time strip.
We construct weights for all frequencies in increasing order.
A second selection, made jointly over the strips, will allow us to count
rays meeting two separated sets of points.

\subsection{A sampling estimate for sparse sets of marked points}\label{start:5}

Here and through Section~\ref{sec:9}, $D$ denotes the reciprocal of the mesh size for the
marked points. We assume that the rays in the chart have curvature $O(D^{-c_0})$. In the
application in Section~\ref{sec:10}, this parameter will be $D'$ in the notation of that
section. We write $x$ for a point in five-dimensional space-time and $x_t$ for its time
coordinate. Let $X$ consist of $N_X$ distinct points of a grid of mesh $D^{-1}$ with the
same strip index, allowing the time margin of Section~\ref{sec:2}. Suppose that for every
center $x$,
\begin{equation}
\#(X\cap B(x,H/D))\le C D^{\alpha'}H^3,\quad 1\le H\le D .\tag{6}\label{eq:6}
\end{equation}
We allow a fixed factor in the mesh size. Fix $\alpha'>0$ and $0<b<1$, both arbitrarily
small, and set $\mathcal F=\{2^n:n\in\mathbb Z,\ D^b\le 2^n\le D\}$. The exponent $b$ is
independent of the loss in the angular mass bound in Section~\ref{sec:3}.

Write $\xi=r\wh\omega$, where $r$ ranges over a fixed compact subinterval of $(0,\infty)$
and $\omega$ over a convex patch of slopes with room for a fixed enlargement. Let
$0\le\varpi\le1$ be a smooth, compactly supported angular cutoff equal to one on a fixed
neighborhood of the slopes of the geometric labels. We use the flat cutoffs described in
Section~\ref{sec:8}. For $f\in L^2(\R^4)$ supported in this frequency patch, define
$$
E_\Lambda f(x)=\int_{\R^4}e^{i\Lambda\phi(x,\xi)} f(\xi)\dd\xi .
$$
The integral converges absolutely at every $x$ by compact support and Cauchy--Schwarz.
We may enlarge the frequency patch at the outset to accommodate the entire radial annulus
constructed in Section~\ref{sec:8} and $\supp\varpi$, keeping all enlargements within the
domain of the phase.

\begin{lemma}[Decreasing angular weights]\label{angular}
Given $\eps'>0$, one can choose $b_*>0$ and then take $k,g>0$ sufficiently small so that the
following holds. For every family $(f_\Lambda)_{\Lambda\in\mathcal F}$ there are smooth
angular weights $0\le m_{\Lambda,x}\le1$ such that $m_{\Lambda,x}(\omega)$ is nonincreasing
in $\Lambda$ for every $x\in X$ and every $\omega$ and, simultaneously for all
$\Lambda\in\mathcal F$,
\begin{equation}
\left(\Re\sum_{x\in X}E_\Lambda(m_{\Lambda,x}f_\Lambda)(x)\right)_+
\lesssim D^{\eps'+C\alpha'}\sqrt{N_X}\,D^{3/2}\Lambda^{-5/4}\|f_\Lambda\|_2 .
\tag{7}\label{eq:7}
\end{equation}
Here $s_+=\max\{s,0\}$. The implicit constant may depend on the chart, the frequency patch,
the constant in \eqref{eq:6} and the fixed small parameters. It is uniform in the point
set, the data and the frequency.

For each point, the exclusions over all frequencies consist of at most $\cL D^g$ hyperplane
bands of width $CD^{-k}$ and, for each dyadic $u$, at most $\cL D^{-b_*}u^{-1}$ caps of
width $Cu$. Outside these sets $m_{\Lambda,x}=\varpi$. A hyperplane band consists of the
slopes for which $|n\cdot g_x(\omega)|\le CD^{-k}$ for some fixed unit vector $n$.
At the frequency $\Lambda$ at which a cap first occurs, its width satisfies
$u\gtrsim\Lambda^{-1/2+a_*}$, where $a_*=1/20$. The weights also satisfy the relative
derivative bound \eqref{eq:11} of Section~\ref{sec:8}.
\end{lemma}

The proof of the estimate in Lemma~\ref{angular} concludes in Section~\ref{sec:sampling-loss}.
We prove the derivative bound at the beginning of Section~\ref{sec:8}. For now we estimate the
positive part of the real pairing for prescribed data. In Section~\ref{sec:9} we take
a convex combination over all frequencies at once.

\subsubsection{Point counts at successive scales}

If $X$ is empty, take $m_{\Lambda,x}=\varpi$. Otherwise fix a step $\Delta$ with
$1/\Delta$ a large integer. Use nested grids of side lengths $D^{v-1}$ rounded to the
nearest dyadic scale, $v=0,\Delta,\ldots,1$. We may first divide the bounded region at the
root into a fixed number of cubes. At each level color the cubes by their integer
coordinates modulo three. Group the points first by the entire sequence of colors. Within
each group distinct occupied cubes at a given level are then separated by at least a
constant times their side length. Next, starting at the bottom, group the parents by the
dyadic size of the number of selected points they contain, keeping the entire selected
subtree below each parent. We use half-open cubes so that boundary points belong to a
unique cube at every level.

There are at most $3^5$ colors at each level and at most $O(D^5)$ points in any parent.
Thus we obtain $O((C\log(2D))^{1+1/\Delta})$ subsets. Within each subset, every occupied
cube at level $v$ contains a number of points comparable to $D^{d(v)}$.
We may define $d(v)$ using the
maximum count at level $v$, setting $d(0)=0$ since the bottom count is bounded. Then
$$
d(v)\le3v+\alpha',\quad
0\le d(v')-d(v)\le5(v'-v)+o(1)\quad(v'\ge v).
$$
For the first bound apply \eqref{eq:6} to a ball containing the cube, using a bounded
number of unit balls when the radius is close to one. The second follows from nesting,
since each larger cube contains at most $O(D^{5(v'-v)})$ smaller cubes. We absorb fixed
constants by increasing $\alpha'$ by at most a factor of two and continue to denote it by
$\alpha'$. All $o(1)$ terms tend to zero uniformly as $D\to\infty$ with the grid parameters
fixed.

We henceforth denote one nonempty subset by $X$. We use only the counts recorded by $d$,
without assuming a three-dimensional bound on its local increments. The partition and the
nested grids are the same at all frequencies. To return to the original set we use at each
point the weights for its own group. The positive part is subadditive, and Cauchy--Schwarz
applied to the square roots of the group sizes costs only a power of $\log(2D)$.

\subsubsection{An inductive bound at each node}

We treat the frequencies $\Lambda$ in increasing order. Round $1-\log_D\Lambda$ up to the
next point of the $\Delta$-grid and denote the result by $z$. Here $z$ is a scalar, while
$z_U$ below denotes the center of a cube. A node $U$ at level $z+t$, $0\le t\le 1-z$, has
physical side length $\ell(U)\sim D^{z+t-1}$. Its side length in wavelengths is
$S_U=\Lambda\ell(U)$, so $D^t\lesssim S_U\lesssim D^{t+\Delta}$. All maxima over levels in
what follows are taken on the $\Delta$-grid. Write
$$
d_z(t)=d(z+t)-d(z),\quad m_z=3z+\alpha'-d(z),\quad
P_z(t)=\max_{0\le w\le t}(d_z(w)-w).
$$
For the squared estimate we use the nondecreasing exponent
$$
F_z(t)=d(z)+\frac35 m_z+\frac14 P_z(t).
$$
Since $d_z(w)\le3w+m_z$, we have $P_z(t)\le2t+m_z$ and hence
$F_z(t)\le 3z+\alpha'+t/2-3m_z/20$. At the root, $m_z\ge0$ gives
$$
F_z(1-z)\le 3z+\alpha'+(1-z)/2
\le 3-\tfrac52\log_D\Lambda+\alpha'+O(\Delta).
$$
This accounts for the powers of $D$ and $\Lambda$ in the square of \eqref{eq:7}.

Let $C_1$ be the large constant required in Section~\ref{sec:4}. Choose angular boxes of
bounded overlap and a smooth nonnegative partition $\sum_j\psi_j=\varpi$ with each $\psi_j$
supported in a box of diameter $O(D^{-C_1 k})$. Fix a smooth cutoff $0\le\chi_0\le1$
equal to one on $\supp\varpi$ with slightly larger support. Use the same partition at all
frequencies. The inputs at the root are $\psi_j\chi_0 f_\Lambda$, whose squared norms sum
to at most $\|f_\Lambda\|_2^2$ since $\sum_j\psi_j^2\le\varpi^2\le1$. A hyperplane exclusion
sets the indicator of an entire box to zero. For each cap multiplier we record the cube in
which it was introduced. We apply the same factor to all boxes for each such exclusion in
a cube, so the cap is counted only once. If $h_{\ell,x,j}$ is the product of all factors
introduced at frequency $\ell$ for $x$ and $j$, the final weight is
$$
m_{\Lambda,x}=\sum_j\psi_j\prod_{\ell\in\mathcal F,\ \ell\le\Lambda}h_{\ell,x,j}.
$$
Every factor takes values in $[0,1]$. We fix all choices at the current frequency before
passing to the next, so the weights are nonincreasing in frequency.

\head{Admissible choices}
Fix the group of points and all choices made at previous frequencies. At the current
frequency the following choices are available at each node where the construction has
not yet stopped. At a node with a low point count we exclude entire boxes pointwise as in
Section~\ref{sec:6} and descend one level. At a node with a high point count we choose
branches and stopping cubes as in Section~\ref{sec:7}. Along each path to a stopping cube
we record the cubes in which the exclusions are made, the caps on the angular grid and
the patterns of excluded boxes. Each path must satisfy \eqref{eq:9}, the bounds on the
number of exclusions per cube in Section~\ref{sec:4} and the bounds on the size and number
of descents in Section~\ref{sec:7}.

Once a choice is made for a cube it applies to all its descendants. Each cap is indexed by
the frequency, the group of points, the cube in which it was introduced and the cap on the
grid. It acts on all points of that group in that cube. Along a path its multiplier is
absorbed once, on first entering a node contained in that cube. In combining choices from
different children we may select new factors only. All factors fixed at ancestors remain
unchanged. At any node we may also stop adding factors, keeping all previous ones. This
option applies in particular to zero inputs and branches of negligible mass.

The lists of packets meeting cubes, the coefficients, the peaks and the thresholds in
the greedy selection serve only to prove the existence of choices giving the desired
estimate. They impose no further conditions on admissibility. In particular, the set of
admissible choices is independent of the current test input. The caps lie on fixed grids,
and hyperplanes enter only through finitely many patterns of indicators of whole boxes.
Thus the family of possible multipliers is finite. Once the choices at the parent are
fixed, those in distinct stopping cubes can be combined independently, since all the
constraints apply along individual paths.

On entering a node we absorb into the input all as yet unabsorbed factors introduced
uniformly on that cube or on an ancestor. We absorb each factor only once. If we descend
directly to a stopping cube, we absorb the common factors introduced along the way upon
arrival there. Pointwise indicators of whole boxes may be included in complex coefficients
$c_{x,j}$. Let $\mathcal E_U=\sum_j\|f_{U,j}\|_2^2$ be the energy at entry after absorption
of the common factors, which is a contraction. For any fixed earlier choices, any inputs
at entry satisfying the support conditions and any $|c_{x,j}|\le1$, we will make
admissible subsequent choices so that the remaining multipliers $m_{x,j}^{\rm rem}$ satisfy
\begin{equation}
\begin{aligned}
\left(\Re\sum_{x\in U\cap X}\sum_j c_{x,j}
E_\Lambda(m_{x,j}^{\rm rem} f_{U,j})(x)\right)_+^2
&\le C D^{F_z(t)+\mathrm{loss}} n_U \mathcal E_U,\\
n_U&=\#(X\cap U).
\end{aligned}
\tag{8}\label{eq:8}
\end{equation}
Here $\mathrm{loss}$ bounds the total loss in the exponent along any path below the node.
We sum these losses in Section~\ref{sec:sampling-loss}. For each box we allow
$O(1/\Delta)$ nested enlargements of the support, with total angular margin
$O(D^{-C_1k})$ and a fixed small total radial margin. At the root we take $c_{x,j}=1$ and
begin the absorption procedure with all the previous choices and the current input.

If $t\le t_0$, we add no factors. Compact support and Cauchy--Schwarz in $j$ bound the
left side by $C D^{O(k)}n_U^2 \mathcal E_U$. Since
$n_U\lesssim D^{d(z)+5t_0+o(1)}$ and $F_z(t)\ge d(z)$, a loss of $5t_0+O(k)+o(1)$
suffices. For $t>t_0$ we call $U$ a high-count node if $d_z(t)>\tfrac94t+m_z$ and a
low-count node otherwise. In the former case we use wave packets to pass to a smaller
scale chosen from the point counts. In the latter we descend a single grid step. This
classification is fixed by the preliminary grouping of the points and applies to all
admissible choices, as does the restriction \eqref{eq:9} below.

\subsubsection{Spatial dependence and derivatives of the angular weights}
\label{derivative-caps}

Choose $b_0$ to be a positive integer multiple of the grid step, with
$0<\Delta\ll b_0\ll t_0$. This parameter is independent of the block length in
Section~\ref{sec:4}. At a high-count node choose
$$
s\in\mathop{\rm argmax}_{0\le w\le t-b_0}\ (d_z(w)-w).
$$
The upper bound on the growth of the point counts gives
$$
d_z(s)-s\ge d_z(t)-t-4 b_0-o(1)
\ge 1.24t+m_z ,
$$
where $4b_0+o(1)<0.01t_0$. Since $d_z(s)-s\le 2s+m_z$, we have $s\ge0.62t$.
Only at high-count nodes may we introduce cap exclusions in addition to the hyperplane
exclusions. Each multiplier is constant across the cube in which it is introduced, and
we record this cube. For a new cap of width $D^{-e}$ introduced in a cube at level $v$,
we require
\begin{equation}
e\le t-s+o(1),\quad v\ge z+s,\quad
d(z+s)\ge3z+\alpha'+s+1.24t . \tag{9}\label{eq:9}
\end{equation}
Between consecutive levels at which the counts are recorded, we interpolate linearly in
the actual dyadic depth to give the intermediate dyadic cubes level indices $v$ preserving
their order. Caps can also be assigned to these cubes, always on the same nested grids.
The hyperplane exclusions use only the indicators of the fixed angular boxes and are
exempt from \eqref{eq:9}.

\head{High-count nodes}
Consider an earlier cap whose associated cube meets $U$. Write
$z',t',s'$ for the parameters of the node at which it was chosen. We have $z'\ge z$.
By nesting, its cube either contains $U$ or is strictly contained in $U$.
In the first case the multiplier has been absorbed by the time we enter $U$.
Only in the second case does it remain to be applied. Then $z'+s'\le v\le z+t$, so
$$
e\le(1/0.62-1)s'+o(1)\le0.615t .
$$
This also holds for caps introduced at the current frequency at this node or any descendant.
Thus we may allow a factor $D^{0.616t}$ per derivative of the angular multipliers still to
be applied at the output, while the terminal cubes have side length at least a constant
times $D^{0.62t}$ in wavelengths.

\head{Low-count nodes}
Here $d(z+t)\le 3z+\alpha'+2.25t$. For every remaining cap, including those that may be
introduced later in a descendant, \eqref{eq:9} and monotonicity give
$$
2.25t\ge s'+1.24t'
\ge (2.24\cdot0.62/0.38+1.24)e-o(1).
$$
Indeed, $d(z+t)\ge d(z'+s')$, $z'\ge z$, $t'\ge s'+e-o(1)$ and
$s'\ge(0.62/0.38)e-o(1)$. Hence $e\le (57/124)t+o(1)<0.47t$, and a factor of
$D^{0.48t}$ per derivative suffices. This allows us to apply angular stationary phase at
the separation scale of distinct children. It is essential to absorb the common earlier
factors at entry so that they no longer occur in the Gram kernel.

\head{Choice of multipliers}
To exclude a cap we use a smooth factor with values in $[0,1]$, zero on a fixed dilation
of its core and one outside a larger fixed dilation. We use fixed grids and exclude a
repeated cap of the same size on the same level only once. At each point the transition
regions at a given scale have overlap bounded by a fixed power of $\log(2D)$.
Section~\ref{sec:8} gives the relative derivative bounds. With $C_1k,\Delta\ll t_0$, the
strict inequalities between the exponents above allow for fixed constants in the
derivative estimates, logarithmic losses and the number of angular labels.

\subsection{The Gram estimate at low-count nodes}\label{sec:6}

Let $U$ be a low-count node. We first choose one additional hyperplane exclusion at each
marked point $x$. Consider only points $x,y$ in distinct children at level $z+t-\Delta$.
By the coloring and the rounding of scales, $\Lambda|x-y|$ lies between $cD^{t-\Delta}$
and $C D^{t+\Delta}$. Write
$$
\ell_U=\ell(U)\sim D^{z+t-1},\quad r_z=D^{z-1},\quad
f_{xy}(\omega)=\phi(x,\widehat\omega)-\phi(y,\widehat\omega).
$$
We call $y$ a candidate neighbor of $x$ if $|x_t-y_t|$ is comparable to $|x-y|$, the
angular phase has a critical point $\omega_{xy}$ in the enlarged convex patch and
$|f_{xy}(\omega_{xy})|\le r_z D^{10\Delta}$. We take a large fixed comparison constant,
using nonstationary phase in all frequency variables when the spatial separation exceeds
this constant times the time separation. By homogeneity the full frequency gradient of
the phase difference at a candidate critical point has length $\lesssim r_z D^{10\Delta}$.

\head{Counting five neighbors}
Let $\mathcal Y_x$ be the set of candidate neighbors of $x$. Among the four-dimensional
linear subspaces of $\R^5$ choose one realizing
$$
a_x=\min_{\dim\Pi=4}
\#\{y\in\mathcal Y_x:\dist(g_x(\omega_{xy}),\Pi)>D^{-k}\}.
$$
We count neighbors with multiplicity in direction, since distinct neighbors on the same
ray each contribute a cross term. The minimum is attained because the count takes only
finitely many integer values. We implement the exclusion using the representatives of the
boxes $j$, enlarging the band by a fixed factor to remove the entire $cD^{-k}$-neighborhood
of every critical point in the band. Choose five neighbors successively, at each step
extending the span of the previous directions to a hyperplane through the origin and
avoiding its band. There are at least $a_x^5$ ordered choices. At each step after the
first, the new direction has distance at least $D^{-k}$ from the preceding span. The last
four factors in Gram--Schmidt therefore give a lower bound $\gtrsim D^{-4k}$ for the
volume spanned by the five directions. Points with $a_x=0$ need no further consideration.

Conversely, fix the five neighbors $y_i$. Suppose that $x,x'$ lie in the same small box of
side length $c\ell_U D^{-C(k+\Delta)}$ and that this choice is possible at both points.
Then $|x_t-y_{i,t}|\gtrsim D^{-\Delta}\ell_U$, and the angular gradients for the two
centers differ by $O(|x-x'|)$ at each slope. Comparing the zeros of these gradients and
using the strong monotonicity in \eqref{eq:3} with the appropriate sign, we obtain
$$
|\omega_{xy_i}-\omega_{x'y_i}|
\lesssim D^{O(\Delta)}|x-x'|/\ell_U .
$$
At $\omega_{xy_i}$ expand the phase in $x$ with error $O(|x-x'|^2)$. In comparing
$f_{x'y_i}(\omega_{xy_i})$ with $f_{x'y_i}(\omega_{x'y_i})$, the linear angular term
vanishes by criticality and the remainder is at most
$C\ell_U|\omega_{xy_i}-\omega_{x'y_i}|^2$. Both critical values satisfy the threshold
for candidate neighbors, so
$$
|\Sigma_x(\widehat\omega_{xy_i})\cdot(x'-x)|
\lesssim r_zD^{10\Delta}+D^{O(\Delta)}|x'-x|^2/\ell_U .
$$
By \cite[Proposition~2.2(ii)]{W}, at the fixed point $x$ these five rows $\Sigma_x$ are
the images of the five directions under a single uniformly invertible matrix, up to
individual scalar factors of modulus comparable to one. The determinant
therefore has modulus at least $cD^{-4k}$. Since the adjugate is bounded, inversion gives
$$
|x-x'|\lesssim D^{4k}
\left(r_zD^{10\Delta}+D^{O(\Delta)}|x'-x|^2/\ell_U\right).
$$
Taking $C$ sufficiently large and $c$ sufficiently small in the side length of the small
boxes, we absorb the quadratic term to get $|x-x'|\lesssim r_zD^{O(k+\Delta)}$.
Within each small box the possible centers thus lie in at most $D^{O(k+\Delta)}$ cubes at
level $z$. There are also at most $D^{O(k+\Delta)}$ small boxes. Each level-$z$ cube
contains at most $CD^{d(z)}$ points, giving at most $D^{d(z)+O(k+\Delta)}$ choices of $x$.
Summing over the five neighbors and applying
$\sum_xa_x\le n_U^{4/5}(\sum_xa_x^5)^{1/5}$, we obtain
\begin{equation}
\sum_x a_x^5\lesssim D^{d(z)+O(k+\Delta)}n_U^5,\quad
\sum_x a_x\lesssim D^{d(z)/5+O(k+\Delta)}n_U^{9/5}. \tag{10}\label{eq:10}
\end{equation}
The count distinguishes all the marked cube centers, even those separated by less than a
wavelength. This is why the factor $D^{d(z)}$ must be retained.

\subsubsection{Local convex combinations and selection of multipliers}

Equip the finite direct sum $\bigoplus_j L^2(\R^4)$ with the real inner product
$(h,A)_{\R}=\Re\sum_j\int h_j\overline{A_j}\dd\xi$. Fix the hyperplane exclusions just
chosen. For each child $V$ let $\mathcal K_V$ consist of the vectors arising from all
admissible subsequent choices in $V$, with components
$$
A_{V,j}(\xi)=\chi_{U,j}(\xi)\sum_{x\in V\cap X}
\overline{c_{x,j}} e^{-i\Lambda\phi(x,\xi)} m^{\rm rem}_{x,U,j}(\omega).
$$
Here $\chi_{U,j}$ is a smooth real cutoff of modulus at most one, equal to one on the
support of the parent input and zero outside a slight enlargement. Its radial derivatives
are bounded and each angular derivative costs $D^{O(k)}$. The factor
$m^{\rm rem}_{x,U,j}$ includes the current pointwise hyperplane exclusion and the factors
to be absorbed only upon entry into the child. Factors already absorbed at entry into
the parent are absent. Thus $((f_{U,j})_j,A_V)_{\R}$ is the contribution of $V$ to the
real part in \eqref{eq:8}.

For any unit vector $h$, apply the induction hypothesis in $V$ to the inputs
$\chi_{U,j}h_j$, absorbing the common factors at entry into $V$ and including the current
hyperplane indicators in $c_{x,j}$. The energy at entry is at most one. Hence there is
an $A_V\in\mathcal K_V$ such that
$$
(h,A_V)_{\R}\le C D^{(F_z(t-\Delta)+\mathrm{loss}_{\rm child})/2}\sqrt{n_V}.
$$
Let $\overline A_V$ be the point closest to zero in the convex hull of the finite set
$\mathcal K_V$. If $\overline A_V\ne0$, the right derivative of the squared norm along the
segment from $\overline A_V$ to any $A_V\in\mathcal K_V$ is nonnegative at the starting
point. Thus
$$
\left(\overline A_V/\|\overline A_V\|,A_V\right)_{\R}\ge\|\overline A_V\|.
$$
Taking $h=\overline A_V/\|\overline A_V\|$ in the preceding bound gives the same bound for
$\|\overline A_V\|$, which also holds if $\overline A_V=0$.

The set $\mathcal K_V$ was fixed before $h$ was chosen. We can take the nearest points
separately for the different children. To estimate a cross term it suffices to bound
the kernel for every pair of individual choices and sum with the nonnegative convex
coefficients. Earlier factors that can be absorbed at entry into a child still occur in
the cross terms of the parent and satisfy the bounds of Section~\ref{derivative-caps}.

\head{Diagonal terms}
In the expansion of $\|\sum_V\overline A_V\|^2$ the diagonal terms satisfy
$$
\sum_V\|\overline A_V\|^2
\le C^2 D^{F_z(t-\Delta)+\mathrm{loss}_{\rm child}} n_U .
$$
This suffices by monotonicity of $F_z$. The multipliers may depend on the input,
since the argument only uses the supporting direction of each convex hull.

\head{Cross terms}
For two individual choices in distinct children the kernel in box $j$, up to a constant
of modulus at most one, is
$$
\int e^{-i\Lambda r f_{xy}(\omega)}
|\chi_{U,j}(r\wh\omega)|^2m^{\rm rem}_{x,U,j}(\omega)m^{\rm rem}_{y,U,j}(\omega)
r^3\dd r\dd\omega .
$$
After any fixed number of radial derivatives of the amplitude, the cost per angular
derivative is still $D^{0.48t}$. If the spatial separation is much larger than the time
separation, the spatial mixed derivative matrix is close to the identity and the time
derivative of the frequency gradient is bounded. The full frequency gradient of the
phase difference then has length at least $c|x-y|$. All derivatives of the phase
difference divided by $|x-y|$ are bounded.

If the time separation is comparable to $|x-y|$ but the enlarged convex patch contains no
angular critical point, then $|\nabla_\omega f_{xy}|\gtrsim|x-y|$ on the inner support.
Indeed, by \eqref{eq:3} and the margin of the chart, a sufficiently small normalized
gradient there would make the phase, with the appropriate sign, larger on the boundary
of a ball of fixed small radius than at its center. It would then have an interior
critical point. In both cases we integrate by parts along the corresponding normalized
gradient. Each integration costs at most $CD^{0.48t}/(\Lambda |x-y|)$, and compact
support eliminates the boundary terms.

In the remaining case $|x_t-y_t|\sim |x-y|$ and there is an angular critical point.
Set $P=\Lambda|x_t-y_t|\gtrsim D^{t-\Delta}$
and normalize the angular phase by dividing by $|x_t-y_t|$. We use \eqref{eq:3} and the
uniform bounds on derivatives of fixed order. Localize near the critical point and set
$A=D^{0.48t}$. After removing the radial exponential, the term of order $j'$ in
three-dimensional angular stationary phase and any fixed number of its radial derivatives
are bounded by $C_{j'}P^{-3/2}(A^2/P)^{j'}$. The remainder after terms of orders $0$
through $m-1$ is $O_m(P^{-3/2}(A^2/P)^m A^4)$.

We give the details of this expansion for use also in Section~\ref{sec:8}. After a choice
of sign, the integral remainder in Taylor's formula at the critical point of the normalized
phase is a positive definite quadratic form in the angular displacement. Applying the
square root of its matrix to that displacement gives Morse coordinates, with the map and
its inverse uniformly bounded in each fixed derivative order on a fixed small ball.
Away from this ball we integrate by parts using the gradient lower bound. Write $a(r,y)$
for the transformed amplitude. The Gaussian Fourier formula for $e^{\pm iPr|y|^2/2}$ leaves,
after extracting the leading factor, the exponential $e^{\mp i|\zeta|^2/(2Pr)}$ to be
expanded. Fourier inversion and integration by parts give
$$
\int |\zeta|^{2m}|\widehat a(r,\zeta)|\dd\zeta
\lesssim_m A^{2m+4},
$$
since $(1+|\zeta|)^{-4}$ is integrable in three dimensions. More precisely, multiply the
Gaussian first by $e^{-\epsilon|y|^2}$, $\epsilon>0$, and use Fourier inversion and Fubini.
As $\epsilon\downarrow0$, the integrands in the original and transformed variables are
dominated by $|a|$ and $C(Pr)^{-3/2}|\widehat a|$, respectively, so we may pass to the limit.
Taylor's remainder now gives the asserted bound. Each coefficient involves at most $2j'$
angular derivatives, and the radial variable stays a fixed distance from zero. We may
restrict the critical point to an intermediate patch containing the inner support and
still having a fixed margin. For a critical point outside this patch the preceding
gradient lower bound applies on the support.

Since $A^2/P\lesssim D^{-0.04t+\Delta}$, we first take $\Delta\ll t_0$ and then $m$ large
enough to make the error $O_M(D^{-M})$ for any prescribed $M$. If such a pair
fails the critical-value test, then
$\Lambda|f_{xy}(\omega_{xy})|>\Lambda r_zD^{10\Delta}\ge D^{10\Delta}$.
Repeated integration by parts in $r$ in each term gives the same rapid decay. If the
candidate direction lies in the excluded band, the amplitude vanishes near the critical
point, so every stationary phase coefficient vanishes. Each remaining candidate pair
costs at most $CD^{-3t/2+O(\Delta)}$ per box. Summing by \eqref{eq:10} over at most
$D^{O(k)}$ boxes and taking the rapidly decaying errors smaller than any fixed negative
power of $D$, we bound the sum of the cross terms in absolute value by
$$
C n_U D^{d(z)+\frac45d_z(t)-\frac32t+O(k+\Delta)} .
$$
By $P_z(t)\ge d_z(t)-t$, the difference between this exponent and $F_z(t)$ in
\eqref{eq:8} is at most
$$
\frac{11}{20}d_z(t)-\frac54t-\frac35m_z+O(k+\Delta)
\le -0.0125t-0.05m_z+O(k+\Delta).
$$
We choose $\Delta,k\ll t_0$ so that this is negative.

Adding the diagonal terms gives the required bound for $\|\sum_V\overline A_V\|^2$.
Pairing with the parent input by Cauchy--Schwarz and squaring introduces exactly the
factor $\mathcal E_U$. For this fixed parent input we may now select in each child a
single admissible choice whose real pairing is at most the convex average. Combining
these choices can only decrease the total real part and its positive part. This proves
\eqref{eq:8}. We pass only the selected choices to the next frequency. They need not give
the same norm bound for a different parent input.

\subsection{Wave packets at high-count nodes}\label{sec:7}

Take $s$ as in Section~\ref{derivative-caps} and set $r=\Lambda D^{z+s-1}$ and
$H\sim S_U/r\sim D^{t-s}$. Unless otherwise indicated we measure distances in
wavelengths in this subsection. Let $M_U^0 f=e^{i\Lambda\phi(z_U,\cdot)}f$, and let
$A,S^{\rm syn}$ be the isotropic analysis and synthesis operators at scale $S_U$ in
\cite[Lemma~2.4]{W}. On the frequency patch at entry we have
$$
\mathcal A_U=A M_U^0,\quad
\mathcal S_U=(M_U^0)^{-1}S^{\rm syn},\quad
\mathcal S_U\mathcal A_U=I .
$$
Indeed, take smooth frequency windows of side lengths comparable to $S_U^{-1/2}$ whose
squares form a partition of unity. Each window is supported in the interior of a slightly
larger frequency box. Expand the product of the window and the input in an $L^2$ Fourier
series on that box. By Parseval and the square partition, the analysis operator has norm
at most one. Synthesis is its adjoint, and the composition multiplies the input by the sum
of the squares of the windows, which equals one on the input support. Reconstruction in
$L^2$ on each window suffices, since for every multiplier $h$ of modulus at most one and
every $f$ supported in a fixed frequency patch $\Omega$,
$|E_\Lambda(hf)(x)|\le|\Omega|^{1/2}\|f\|_2$. We perform the expansion separately in
each angular box $j$ and retain the box index. The sum of the squared moduli of all
coefficients is at most $\mathcal E_U$. We use only this one expansion throughout the
descent from $U$ to the stopping cubes.

\head{Ray parameters}
Let $v_T$ be the Fourier modulation parameter in a window, $\xi_T$ its frequency center
and $\omega_T$ the slope of that center. First discard the distant positions
$|v_T|>C_0 S_U$. The estimates on distant annuli below control the error, so there is no
need to define rays outside the chart for these positions. For the remaining finitely
many positions, \cite[Lemma~2.3]{W} gives the packet centers in the enlarged chart by
$$
F_z(\omega_T)=b_T,\quad
b_T=F_{z_U}(\omega_T)+v_T/\Lambda .
$$
Here $z$ is a space-time point. This equation says that the frequency gradient of
$\Lambda(\phi(z,\xi)-\phi(z_U,\xi))-v_T\cdot\xi$ vanishes at $\xi_T$. By homogeneity the
gradient is independent of the radial scale. In a comparison of two balls the term
$F_{z_U}$ cancels. In wavelength coordinates the large parameter of the phase is
$\lambda\Lambda/R$, which satisfies $\lambda\Lambda/R\ge\Lambda^{1+\eps_0}$ since
$\Lambda\le D\le\sqrt R$. Equivalently, the invertibility of the spatial mixed derivative
matrix in the original chart gives the rays within distance $O(\ell(U))$ of the center
of $U$ in the original coordinates.

\head{Localization and multipliers}
We test whether a packet meets a cube at the time of its center as in
Section~\ref{sec:4}. Let $x$ be a final output point. If a packet fails to meet an ancestor
cube of $x$, bounded speed and the mixed rank condition in the spatial variables imply
that the length $w_T$ of the phase gradient at $\xi_T$ is at least a constant times the
side length of that ancestor in wavelengths. In particular $w_T\gtrsim D^{0.62t}$.
For distant positions we have $w_T\gtrsim |v_T|$ directly from
$|\Lambda(F_x-F_{z_U})(\omega_T)|\lesssim S_U$. Across the window the gradient varies by
at most $O(\sqrt{S_U})=o(D^{0.62t})$, and all phase derivatives of order at least two are
$O(S_U)$. Thus the directional derivative along the unit gradient at the center of the
window stays bounded below in modulus by a constant times $w_T$. Each new analysis
enlarges the support by at most $O(S_U^{-1/2})$. Since $C_1 k\ll t_0$, the finitely many
nested margins reserved above suffice to preserve the angular box index.

Set $S=S_U$ and $A=D^{0.616t}+\sqrt S$. Including all subsequent multipliers and the
smooth window, each amplitude derivative costs at most an additional factor $CA$.
Integrating by parts $N$ times bounds the absolute value of the normalized packet by
$$
C_N S^{-1}\left(A/w_T+S/w_T^2\right)^N.
$$
The square root of the window volume is $O(S^{-1})$. A derivative of order $j\ge1$ of the
reciprocal of the directional derivative has relative cost at most
$C_j\sum_{i=1}^j(S/w_T)^i$. In the product rule each such relative derivative is
accompanied by $j$ factors of $w_T^{-1}$, and
$w_T^{-j}(S/w_T)^i=(S/w_T^2)^i w_T^{-(j-i)}$. This gives the displayed estimate.
The two ratios there are bounded respectively by
$C(D^{-0.004t}+D^{-0.12t+\Delta/2})$ and $C D^{-0.24t+\Delta}$.

There are $O(S^2)$ windows, and each has $O(2^{4q}S^2)$ positions within radius $C2^q S$.
On the distant annuli we have in addition $w_T\gtrsim2^q S$. We may therefore sum the
squares of the bounds and apply Cauchy--Schwarz against the packet coefficients.
In the near region both ratios are $O(D^{-\tau_0})$ for some fixed $\tau_0>0$.
Choose $N$ so large that $D^{-\tau_0 N}$ times the polynomial counts of cubes, windows,
boxes and modulation positions decays to any prescribed order.
On the distant annuli the extra factor $2^{-qN}$ ensures summability. These bounds hold
uniformly over all admissible subsequent choices.

We use the actual directions of the packet centers in the selection and exclude whole
angular boxes in the hyperplane tests. When a cap of width $u$ excludes a center, the
smooth factor vanishes on the whole frequency window since
$u\gtrsim H^{-1}\gg S_U^{-1/2}$. We keep packets in the transition region. Previously
chosen multipliers still to be absorbed do not yet affect the label masses used in this
descent. We remove only packets that fail to meet a cube and those whose centers are
excluded by the current tests. For a stopping cube $P$, let $B_P$ be the sum of squared
moduli of the packet coefficients retained down to $P$ in this descent. This is precisely
the label mass in \eqref{eq:A}, with $\mathcal E_U$ as an upper bound for the initial
total mass. To obtain the inputs at entry into $P$ we first synthesize the retained
coefficients and then multiply by the angular factors common to the path down to $P$.
Consequently $\mathcal E_P\le B_P$, with possible strict inequality.

Fix the final choices and $x\in P$. Write $I_{P,j}$ for the indices of the coefficients
whose packets met every cube on the path and escaped all the exclusions of centers.
Factor the remaining multiplier after entry into $U$ as
$h_{U,x,j}=a_{U\to P,j}h_{P,x,j}$, where the first factor is the part absorbed uniformly
by the time we enter $P$. Then
$$
\begin{aligned}
E_\Lambda(h_{U,x,j}f_{U,j})(x)
&=E_\Lambda(h_{P,x,j}\,a_{U\to P,j}\mathcal S_U{\bf1}_{I_{P,j}}\mathcal A_U f_{U,j})(x)\\
&\quad+O_M(D^{-M})\|f_{U,j}\|_2 .
\end{aligned}
$$
For an excluded center the multiplier vanishes on the whole window. For packets removed
when they first fail to meet a cube, we use the uniform tail bound above with the full
multiplier $h_{U,x,j}$.

If $B_P\le D^{-B_0}\mathcal E_U$, we apply only the factors already chosen and stop.
By compact support and Cauchy--Schwarz, the cost per point apart from the rapidly
decaying error is at most $C D^{O(k)}D^{-B_0/2}\sqrt{\mathcal E_U}$. There are at most
$O(D^5)$ marked points in all such branches together, so by taking $B_0$ sufficiently
large we make the square of the total error less than $D^{-10}n_U\mathcal E_U$. If
$\mathcal E_U=0$, we stop immediately. We omit cubes of negligible mass from the sums
below.

\subsubsection{Short descents and the first energy peak}

Suppose $t-s\le c_0/2$. In $U$ the error in freezing a ray, divided by the side length of
$U$, is $O(D^{-c_0})\ll H^{-1}$. Take the smallest angular width $\kappa$ in this descent
to be a small fixed multiple of the ratio of the terminal side length to that of $U$.
Thus $\kappa\sim H^{-1}$. At every intermediate dyadic level we test which packets meet
the cubes and apply the selection of Section~\ref{sec:4}. We check the stopping condition
only at levels where the point counts are recorded. Along each path we stop at the first
such level where
$$
B_P\ge D^c \ell(P) \mathcal E_U/\ell(U)
$$
with $0<\Delta\ll c\ll b_0$. All remaining paths stop at level $z+s$. The new multipliers
satisfy \eqref{eq:9}. Since $B_P\le \mathcal E_U$, the level must decrease by at least
$c/2$ before a peak occurs. We use $a=c/3$ throughout in \eqref{eq:A}. Each stopping cube
has relative side length at least $\kappa$, and on a path without a peak the level
decreases by at least $b_0$. Thus $D^{-1}\le\kappa\le\ell(P)/\ell(U)\le D^{-a}$ in
every application.

Consider the cubes $P$ at which a first peak occurs at a given level and set
$H_P=\ell(U)/\ell(P)$. The ratio of side lengths at consecutive levels of recorded counts
is at most $CD^\Delta$. By inheritance of the retained mass, the bound before a peak at
the preceding recorded level controls all the intermediate dyadic cubes as well as the
peak cube. Thus $L\lesssim D^{c+\Delta}$ in \eqref{eq:A}. Using
$B_P^{1/3}\ge (D^c \mathcal E_U/H_P)^{1/3}$, we get
$$
\sum_{P\ {\rm peak}} B_P
\le (D^c \mathcal E_U/H_P)^{-1/3}\sum_{P\ {\rm peak}}B_P^{4/3}
\lesssim D^{\xi+O(\Delta)}\mathcal E_U .
$$
In applying the induction hypothesis at these cubes, $\mathcal E_P\le B_P$, so to sum
the bounds for the pairings we need only
$\sum_P\sqrt{n_PB_P}\le\sqrt{n_U\sum_PB_P}$. By monotonicity of $F_z$ the resulting
loss in the squared estimate is $\xi+O(\Delta)$ in the exponent. Each peak cube occurs
once, and summing over levels costs a constant depending only on $\Delta$. Here we apply
\eqref{eq:A} only down to the level where the first peak actually occurs.

The number of terminal cubes $V$ reached without a peak is at most
$C D^{d_z(t)-d_z(s)}$, since every occupied terminal cube contains at least
$c D^{d(z+s)}$ points. By H\"older's inequality we multiply the fourth root of this
count bound by $\left(\sum_V B_V^{4/3}\right)^{3/4}$. Applying \eqref{eq:A} yields
$$
\sum_V B_V
\lesssim D^{O(\xi+\Delta)+c/4}
D^{[d_z(t)-d_z(s)-(t-s)]/4} \mathcal E_U.
$$
Since $P_z(s)=d_z(s)-s$ and $P_z(t)\ge d_z(t)-t$, the exponent in the last power of $D$
is at most $F_z(t)-F_z(s)$. Thus $\sum_V\sqrt{n_V B_V}\le\sqrt{n_U\sum_VB_V}$ gives the
desired estimate upon summing the induction bounds.

\subsubsection{Curved rays in long descents}

Suppose $t-s>c_0/2$. We keep the curved rays throughout $U$ and apply the cap selection
to the packets meeting each occupied terminal cube $V$ at level $z+s$ only. Either
the cube has negligible mass or each cap of width $u\ge C/H$ contains mass at most
$C D^{b_1}u B_V$. The packets for all cubes still come from the same expansion.
Let $M(V,V')$ be the mass retained in both cubes. If their centers are separated by
$l\ge C r$, the localization of directions following \eqref{eq:3} gives
$$
M(V,V')\lesssim D^{b_1}(r/l) B_V .
$$
Indeed, localization for two balls gives a cap of radius $O(r/l)$. Since $l\lesssim S_U$,
a fixed enlargement suffices to apply the cap bound at the terminal cube.

For $l\ge r$, the number of occupied $V'$ within distance $l$ of $V$ is at most
$CD^{4b_0+O(\Delta)}l/r$. To see this, choose $s\le w\le t$ so that a bounded number of
cubes at level $z+w$ cover the relevant part of the ball and
$D^{w-s}\lesssim D^\Delta l/r$. Comparability of the point counts bounds the number of
terminal cubes by $CD^{d_z(w)-d_z(s)}$. If $w\le t-b_0$, the maximizing property of $s$
gives $d_z(w)-d_z(s)\le w-s$. Otherwise truncate at $t-b_0$ and use the five-dimensional
increment bound to obtain $d_z(w)-d_z(s)\le w-s+4b_0+o(1)$. The terms with separation
less than $Cr$ cost only a constant.

Weighted Cauchy--Schwarz on the original packet labels followed by a dyadic summation in
distance gives
$$
\left(\sum_V B_V\right)^2\le \mathcal E_U\sum_{V,V'}M(V,V')
\lesssim \cL D^{b_1+4b_0+O(\Delta)} \mathcal E_U\sum_V B_V .
$$
Indeed, if $q_T$ is the number of cubes retaining $T$ and $a_T$ is the squared modulus of
its coefficient, then $\sum_{V,V'}M(V,V')=\sum_T a_T q_T^2$. This identity requires us
to keep the same packet expansion throughout the descent. If the total mass is zero we
may stop. Otherwise we divide by $\sum_V B_V$. Applying the induction hypothesis to the
occupied terminal cubes at this common level, we use $\mathcal E_V\le B_V$,
$\sum_V\sqrt{n_VB_V}\le\sqrt{n_U\sum_V B_V}$ and $F_z(s)\le F_z(t)$. Each path has at
most $2/c_0$ long descents, so we can take $b_0$ correspondingly small.

\subsubsection{Total loss in the sampling estimate}\label{sec:sampling-loss}

On each path there are at most $1/\Delta$ low-count steps, $2/c_0$ long descents,
$1/b_0$ short descents without a peak and $2/c$ descents stopped at a peak. At a low-count
step the cross terms have a fixed negative margin in the exponent and thus contribute
only a bounded constant to the squared estimate. There is no accumulation of factors
$D^{O(\Delta)}$ at these steps. For the diagonal terms we use the bound for the children
directly. We may group the stopping cubes by the size and type of descent before applying
Cauchy--Schwarz a fixed number of times. The total loss in the exponent of the squared
estimate is at most
$$
5t_0 + O(k+\Delta)
+ O((b_1+b_0+\Delta)/c_0)
+ O((\xi+\Delta+c)/b_0)
+ O((\xi+\Delta)/c)
$$
up to an arbitrarily small loss for logarithms. First take $t_0\ll\min(b,\eps')$
sufficiently small, then $b_0\ll\min(t_0,c_0\eps')$, $c\ll b_0\eps'$ and
$\Delta,\xi\ll c\eps'$. We can take $\Delta=1/m$ satisfying all the upper bounds and
round $b_0$ to a multiple of $\Delta$ within a fixed factor. Next choose the block
parameters and cap exponents in Section~\ref{sec:4}, with $b_1\ll c_0\eps'$, and finally
take $k,g$ sufficiently small. For large $D$ we can absorb the fixed constants from
rounding the grids. These choices determine the bounds on the number of nodes and the
orders of decay required for the errors.

Throughout the induction in \eqref{eq:8}, we choose $s$ from the entire sequence of
point counts. The function $d$ stays fixed as the inputs change from one child to another.
If the first peaks occur at different levels within a single descent, we combine the
bounds separately at each peak level. The number of such levels depends only on $\Delta$.
We make a new packet expansion only at the start of a descent. Once earlier weights
are absorbed at entry we no longer differentiate them in frequency.

Counting the selections along a path gives at most $\cL D^{-b_*}u^{-1}$ cap exclusions
per point at each width $u$, where $b_*$ may be any fixed positive number smaller than
all the exponents in the cap thresholds. The hyperplanes are chosen jointly for all
angular boxes, with at most $\cL D^g$ per point. At every frequency we have selected
a single admissible choice after each local convex combination. Thus the cube associated
with each earlier factor is still known, and we can continue the construction at the
next frequency. We may take the sum of the path losses above and the rounding loss at
the root smaller than $\eps'$ and absorb the remaining logarithms into $D^{\eps'/2}$.
Taking square roots in \eqref{eq:8} and applying Cauchy--Schwarz across the groups now
gives \eqref{eq:7}. The constant in $C\alpha'$ can be absolute since $\alpha'$ enters the
final loss only through the root bound and the enlargement used to absorb constants in
the point counts.

\subsection{A quantitative lower bound for the cone kernel}\label{sec:8}

\head{Relative derivative bounds}
We form a flat step function from $\rho(t)=e^{-1/t}$ for $t>0$ and $\rho(t)=0$ for
$t\le0$ by taking the ratio $\rho(t)/(\rho(t)+\rho(1-t))$. Products give cutoffs for
caps with cubical cores and the partition into angular boxes. The denominator in the
partition is bounded below by a uniform positive constant. Fix $B>10$ and take $C_B>B+1$.
We have $\rho^{(m)}(t)=\rho(t)P_m(1/t)$ for $t>0$, where $P_m$ is a polynomial of degree
at most $2m$. For $t\ge1/(C_B\log D)$, differentiation relative to $\rho$ costs only
powers of $\log D$. For smaller positive $t$, each derivative of fixed order is bounded
by $D^{-B}$ times a power of $\log D$.

By \eqref{eq:9} and $s\ge0.62t$, the cost per angular derivative for a new cap is at most
$\Lambda^{0.38+o(1)}$. Take $C_1k\ll b$. At each point the transition regions over all
scales have overlap at most a power of $\log(2D)$. In a term of the product rule, if all the
differentiated factors admit relative bounds, we retain the whole product. If at least
one factor requires the error bound with $D^{-B}$, we use absolute bounds for the other
factors. For any fixed derivative order only a power of $\log(2D)$ terms arise at a given
direction. Hence
\begin{equation}
|\partial^\gamma_\omega m_{\Lambda,x}|
\le C_\gamma\cL_\gamma\,\Lambda^{(1/2-a_*)|\gamma|}
(m_{\Lambda,x}+D^{-B}). \tag{11}\label{eq:11}
\end{equation}
Here $a_*=1/20$. The sum over the angular boxes has bounded overlap, and we also use a
flat cutoff for the initial outer window. A common convex combination preserves both
\eqref{eq:11} and pointwise monotonicity in frequency.

For a factor $1-\prod_i h_i$ retaining the complement of a cap, the $h_i$ are the
coordinate cutoffs of its core and $0\le h_i\le1$. If a derivative falls on the $i$th
factor, apply the flat step bound to $1-h_i$ and use $1-h_i\le1-\prod_i h_i$. Absolute
bounds suffice for the other derivatives. For earlier caps introduced at a frequency
$\Lambda'\le\Lambda$, the positive powers of $\Lambda'$ in the derivative bounds are
controlled by those of $\Lambda$.

\subsubsection{The radial cutoff and Abel summation}

Use the convention $\widehat f(t)=\int f(s)e^{-its}\dd s$. Fix $0<\nu<1$, arbitrarily
small. We construct a nonnegative even function $\psi\in C_c^\infty(\R)$, nonincreasing
on the positive half-line and equal to one near zero, such that
$$
\widehat{|u|^{-\nu}\psi(u)}(\tau)\ge c_\nu(1+|\tau|)^{\nu-1}.
$$
Take a nonzero nonnegative even function in $C_c^\infty(\R)$ that is nonincreasing on the
positive half-line. Let $\eta$ be its convolution with itself, normalized by $\eta(0)=1$.
By the layer cake representation, this convolution is a nonnegative superposition of
lengths of intersections of two symmetric intervals as one is translated. Hence it is
nonincreasing on the positive half-line. Its transform $\wh\eta$ is a positive multiple
of the square of the Fourier transform of the original real even function and is strictly
positive near zero. For $0<\nu<1$ we have in $\mathcal S'(\R)$
$$
\widehat{|u|^{-\nu}}(\tau)
=2\Gamma(1-\nu)\sin(\pi\nu/2)|\tau|^{\nu-1}.
$$
Indeed, inserting $e^{-\epsilon|u|}$ first and using the Gamma integral gives
$2\Gamma(1-\nu)\Re(\epsilon+i\tau)^{\nu-1}$. In the pairing with a Schwartz test function
as $\epsilon\downarrow0$, we have the integrable majorants $|u|^{-\nu}$ and
$C|\tau|^{\nu-1}$ times the absolute values of the respective test functions.
Consequently $\widehat{|u|^{-\nu}\eta}$ is a positive multiple of the convolution of
$|\tau|^{\nu-1}$ with $\wh\eta$. This convolution is continuous. Integrating only over an
interval about zero where $\wh\eta$ is bounded below by a positive constant gives the
lower bound $c_\nu(1+|\tau|)^{\nu-1}$.

Choose a smooth even cutoff $\chi$, equal to one near zero and nonincreasing on the positive
half-line, and set $\psi=\eta+(1-\eta)\chi(\cdot/\varepsilon_1)$. Since $1-\eta=O(u^2)$,
$\eta'=O(|u|)$ and $\eta''=O(1)$, the correction term multiplied by $|u|^{-\nu}$ has
$L^1$ norm $O(\varepsilon_1^{3-\nu})$. Its first derivative is continuous at zero and its
second weak derivative has $L^1$ norm $O(\varepsilon_1^{1-\nu})$. Its Fourier transform
therefore has modulus at most
$C\min(\varepsilon_1^{3-\nu},\varepsilon_1^{1-\nu}|\tau|^{-2})$. Splitting at
$|\tau|=\varepsilon_1^{-1}$ shows that the ratio of this bound to $(1+|\tau|)^{\nu-1}$
is at most $C\varepsilon_1^2$. For sufficiently small $\varepsilon_1$ the positive
lower bound persists. Monotonicity follows from
$1-\psi=(1-\eta)(1-\chi(\cdot/\varepsilon_1))$.

For $s>0$, set $w(s)=s^{-\nu}(\psi(s)-\psi(2s))$. This is a fixed nonnegative smooth
weight supported in an annulus. By homogeneity of the phase the estimates allow any such
fixed radial annulus. We incorporate the square root of the radial weight into the
initial data only as a bounded multiplier. In the Gram expansion within the induction we
use just the separate smooth outer cutoff. Write
$$
c_\Lambda(f)=\Lambda^{1-\nu}\int_0^\infty w(s)\cos(\Lambda s f)\dd s.
$$
Sum over all positive dyadic $\ell\le\Lambda$. With $r=\ell s$ in the $\ell$th term,
the integrand becomes $r^{-\nu}[\psi(r/\ell)-\psi(2r/\ell)]\cos(rf)$. The integrals of
the absolute values sum to at most $C\sum_{\ell\le\Lambda}\ell^{1-\nu}<\infty$.
Interchanging the sum and integral and telescoping gives
$$
\begin{aligned}
\sum_{\ell\le\Lambda} c_\ell(f)
&=\tfrac12\Lambda^{1-\nu}\widehat{|u|^{-\nu}\psi}(\Lambda f)\\
&\gtrsim_\nu\Lambda^{1-\nu}(1+\Lambda |f|)^{\nu-1}
\gtrsim_\nu\sum_{\ell\le\Lambda}\ell^{1-\nu}(1+\ell|f|)^{-3}.
\end{aligned}
$$
The last inequality follows by splitting the sum at $\ell|f|=1$. For any nonincreasing
sequence $0\le m_\Lambda\le1$, extend it below $D^b$ by its value at the lowest available
frequency. Abel summation gives
\begin{equation}
\sum_{D^b\le\Lambda\le D}m_\Lambda c_\Lambda(f)
\ge c_\nu'\sum_{D^b\le\Lambda\le D}
m_\Lambda\Lambda^{1-\nu}(1+\Lambda|f|)^{-3}
-C_\nu D^{b(1-\nu)} .\tag{12}\label{eq:12}
\end{equation}
We need the quantitative positive term here to absorb the higher order terms in angular
stationary phase. We may replace $D$ by a neighboring dyadic number, since all grids and
inequalities allow fixed factors.

In detail, let $S_\ell$ be the sum of the $c_{\ell'}(f)$ over all dyadic $\ell'\le\ell$,
and $P_\ell$ the corresponding sum of the positive comparison terms. With $\Lambda_+$
the highest frequency, the full weighted sum equals
$m_{\Lambda_+}S_{\Lambda_+}+\sum_{\ell<\Lambda_+}(m_\ell-m_{2\ell})S_\ell$.
All coefficients are nonnegative, so we may replace $S_\ell$ by $c'_\nu P_\ell$ for a
lower bound. Removing the frequencies $\ell<D^b$ costs at most
$C\sum_{\ell<D^b}\ell^{1-\nu}\lesssim_\nu D^{b(1-\nu)}$ in absolute value.
This argument requires no sign condition at an individual frequency.

\subsubsection{Comparison at two separated points}\label{sec:sampling-pair}

Let $1\le J\le D^{a_*b/8}$ and take marked points from two strips such that
$x_t-y_t=L\gtrsim1/J$. Consider two families of smooth angular weights taking values in
$[0,1]$, supported in the same enlarged convex patch with a fixed margin. Suppose each
family satisfies \eqref{eq:11} and is nonincreasing in frequency. For
$\xi=s\widehat\omega$, define
$$
\begin{aligned}
U_{x,\Lambda}(\xi)&=m_{\Lambda,x}(\omega)s^{-3/4}w(s)^{1/2}
e^{i\Lambda\phi(x,\xi)},\\
K_\Lambda(x,y)&=\int U_{x,\Lambda}\overline{U_{y,\Lambda}}\dd\xi .
\end{aligned}
$$
Write $T\sim x,y$ if the ray meets the $D^{-1}$-cubes of both points. Then
\begin{equation}
\begin{aligned}
\sup_{T\sim x,y}m_{D,x}(\omega_T)m_{D,y}(\omega_T)
&\le C_\nu\Re\left(e^{-3\pi i/4}
\sum_{D^b\le\Lambda\le D}D^{\nu-1}\Lambda^{5/2-\nu}K_\Lambda(x,y)\right)\\
&\quad+C_{\nu,a_*,b}J^C D^{-1+\nu+b} .
\end{aligned}
\tag{13}\label{eq:13}
\end{equation}
For nondyadic $D$, $m_D$ denotes the weight at the highest frequency. We take the supremum
over an empty set to be zero. The inequality holds also for pairs with no common ray.
For the opposite order of the strips we use the conjugate formula.

Set $F(\omega)=\phi(x,\widehat\omega)-\phi(y,\widehat\omega)$. When the distance is
comparable to $L$ and the enlarged patch contains a critical point $\omega_c$, write
$f=F(\omega_c)$ and $m_\Lambda=m_{\Lambda,x}(\omega_c)m_{\Lambda,y}(\omega_c)$.
Lebesgue measure in these coordinates is $s^3\dd s\dd\omega$. Apply three-dimensional
angular stationary phase to $F/L$. By \eqref{eq:3}, after multiplication by the
coefficient in \eqref{eq:13} and taking the real part, the leading term is
$$
(2\pi)^{3/2}(\det F''(\omega_c))^{-1/2}D^{\nu-1}m_\Lambda c_\Lambda(f).
$$
The radial factor $s^{3/2}$ cancels the factor $s^{-3/2}$ from angular stationary phase.
The term of order $j$ uses at most $2j$ angular derivatives and involves the radial
Fourier transform of $s^{-j}w(s)$. Since $w$ is compactly supported in $(0,\infty)$,
three integrations by parts give the bound $C_j(1+\Lambda|f|)^{-3}$. By \eqref{eq:11}
and the product rule, products of derivatives of the two weights at the same critical
point are bounded by $C(m_\Lambda+D^{-B})$ times the corresponding derivative factors.
Thus the absolute values of the terms of orders $1$ through $M-1$ sum to at most
$$
C_M L^{-3/2}D^{\nu-1}\Lambda^{1-\nu}
(m_\Lambda+D^{-B})(1+\Lambda|f|)^{-3}
\sum_{j=1}^{M-1}\cL_j (J\Lambda^{-2a_*})^j .
$$
Since $J\Lambda^{-2a_*}\le\Lambda^{-15a_*/8}$, the finite sum tends uniformly to zero
as $D\to\infty$ for each fixed $M$. Also $\det F''(\omega_c)\sim L^3$. After summing
in frequency, the positive comparison term in \eqref{eq:12} can therefore absorb the
errors containing $m_\Lambda$.

The low-frequency loss from \eqref{eq:12} is
$O_\nu(J^{3/2}D^{-1+\nu+b(1-\nu)})$. By the Morse change of variables and the Fourier
moment bound in Section~\ref{sec:6}, the remainder before multiplication by the
coefficient is at most
$$
C_M(\Lambda L)^{-3/2-M}\Lambda^{(2M+4)(1/2-a_*)}\cL_M .
$$
Take $M>10/a_*$. If there is no critical point and the distance is comparable to $L$,
the angular gradient is bounded below by a fixed multiple of $L$ on the inner support.
When the spatial distance is much larger than $L$, we use the full frequency gradient
lower bound. In both nonstationary cases the amplitude is supported strictly inside the
enlarged angular patch and each derivative costs at most $\Lambda^{1/2-a_*}$ times a
power of $\log(2D)$. Each integration by parts therefore costs
$O(\cL J\Lambda^{-1/2-a_*})$, giving decay to any prescribed order in $\Lambda^{-1}$.
After multiplication by the coefficient in \eqref{eq:13}, the stationary phase remainder
is bounded by $C_M\cL_M D^{-1+\nu}\Lambda^{3-\nu-4a_*-2Ma_*} J^{M+3/2}$.
This is summable by $J\le\Lambda^{a_*/8}$. Taking $B$ sufficiently large makes the
additive error in \eqref{eq:11} negligible.

For a common label, $|F(\omega_T)|+|\nabla F(\omega_T)|\lesssim D^{-1}$. Strong convexity
and the margin of the inner patch give an interior critical point, since $F$ is larger
on the boundary of a ball of radius $C/(DL)$ about $\omega_T$ than at its center.
Thus $|\omega_c-\omega_T|\lesssim J/D$ and $|f|\lesssim D^{-1}+J D^{-2}$.
By \eqref{eq:11}, the variation of $\log(m_{D,x}+D^{-B})$ between these slopes is at
most $\cL J D^{-1/2-a_*}=o(1)$, and the same holds at $y$. Consequently
$m_{D,x}(\omega_T)\le 2m_{D,x}(\omega_c)+O(D^{-B})$, with the corresponding bound at
the other endpoint. Since $|f|\lesssim D^{-1}$, the factor
$D^{\nu-1}\Lambda^{1-\nu}(1+\Lambda|f|)^{-3}$ has a uniform positive lower bound at the
highest frequency. Keeping this term in \eqref{eq:12} and using $L\lesssim1$ proves
\eqref{eq:13}. For pairs without a common label we use the same expansion, keeping only
nonnegativity of the comparison term in \eqref{eq:12} and the error bounds. This proves
\eqref{eq:13} for all separated pairs.

\subsection{Counting incidences in separated strips for sparse cubes}\label{sec:9}

Let $D$ be the reciprocal of the current scale of the marked points. Suppose the ray
masses satisfy \eqref{eq:4} down to $D^{-1}$, that $J$ satisfies the restriction in
Section~\ref{sec:sampling-pair} and that points whose strip indices differ by at least
two are separated in time by $\gtrsim1/J$. The point set $X_i$ for each strip satisfies
\eqref{eq:6}. We count a geometric point with different strip indices as distinct records
and define $m_{\Lambda,x}$ separately for each record. We apply \eqref{eq:7} separately
in each strip and then take a single convex combination and make a single assignment
for all the strips together.

Write $N_i=\#X_i$ and $N=\sum_i N_i\lesssim JD^{3+\alpha'}$. If $N=0$ no exclusions are
needed. For $N>0$ set
$$
B_\Lambda=\sqrt{N}\,D^{3/2}\Lambda^{-5/4}.
$$
There is a single family of fractional angular weights such that for every strip index
$i$ and every $\Lambda$,
\begin{equation}
\left\|\sum_{x\in X_i} U_{x,\Lambda}\right\|_2
\lesssim \cL J^C D^{\eps'+C\alpha'} B_\Lambda .\tag{14}\label{eq:14}
\end{equation}
Indeed, work in the real Hilbert space $\bigoplus_{i,\Lambda}L^2(\R^4)$. For each
complete set of admissible choices over all strips and frequencies, form the vector $V$
with components $V_{i,\Lambda}=B_\Lambda^{-1}\sum_{x\in X_i}U_{x,\Lambda}$.
Given a unit vector $H=(H_{i,\Lambda})$, apply \eqref{eq:7} in each strip to the whole
family of inputs
$f_{i,\Lambda}=\chi_0 s^{-3/4}w(s)^{1/2}\overline{H_{i,\Lambda}}$.
Since $\chi_0=1$ on the support of the angular weights, there is a set of choices giving
$$
(V,H)_{\R}\lesssim D^{\eps'+C\alpha'}
\sum_{i,\Lambda}\left(\frac{N_i}{N}\right)^{1/2}\|H_{i,\Lambda}\|_2
\le D^{\eps'+C\alpha'}(\#\mathcal F)^{1/2},
$$
where the last inequality is Cauchy--Schwarz. By the nearest point argument of
Section~\ref{sec:6}, the convex hull of this finite set of vectors contains a point
satisfying the same norm bound. Each component satisfies this bound, proving
\eqref{eq:14}. We use the same convex coefficients at every frequency and in every
strip. The resulting weights remain nonincreasing in frequency and satisfy \eqref{eq:11}.
We average the weights at each point separately and apply \eqref{eq:13} directly to the
product of the two averaged weights.

Write $c_{iT}=\sum_{x\in X_i:T\sim x} m_{D,x}(\omega_T)$, taking $c_{iT}=0$ for
unavailable pairs $(T,i)$. For each label remove a strip with largest count and its two
neighbors. In case of a tie choose any maximizing strip. The remaining total $c'_T$
satisfies
$$
(c'_T)^2\le4\sum_{|i-j|\ge2} c_{iT}c_{jT}.
$$
Indeed, let $A$ denote the sum on the right without the factor four and $m$ a maximizing
index. Multiply the remaining total by the original total. The terms with $|i-j|\le1$
contribute at most $3c_{mT}c'_T$, and the maximizing strip is separated from each
remaining strip. Thus $(c'_T)^2\le A+3c_{mT}c'_T\le4A$.

By \eqref{eq:3}, the slopes and position parameters of labels common to two separated
points each have diameter $\lesssim J/D$. For the slopes this follows from localization
for two balls. For the positions we then use the bound on the slope derivatives of $F_x$.
Taking $s=CJ/D$ and dividing the short direction into $O(D/J)$ layers of thickness $s^2$,
we obtain from \eqref{eq:4} a bound $\lesssim (D/J)s^5\lesssim J^4 D^{-4}$ for the
common mass.

Fix an ordered pair of separated strips. For a pair of points the left side of
\eqref{eq:13} times this upper bound for the common mass controls the weighted common
mass. We sum over all pairs of points, including those with no incident ray in common,
since the right side of \eqref{eq:13} is nonnegative. Writing the sum of the kernels as
the inner product of the two sums of vectors in \eqref{eq:14}, we get
$$
\begin{aligned}
\sum_T a_T(c_T')^2
&\lesssim \cL J^C D^{-4+2\eps'+C\alpha'}
\left(\sum_{D^b\le\Lambda\le D}D^{\nu-1}\Lambda^{5/2-\nu}B_\Lambda^2
+D^{-1+\nu+b}N^2\right)\\
&\lesssim \cL J^C D^{-2+2\eps'+C\alpha'+\nu+b} N .
\end{aligned}
$$
Apart from the small losses outside the parentheses, the first term equals
$D^{-2+\nu}N\sum_{D^b\le\Lambda\le D}\Lambda^{-\nu}$. For the second term we used
$N\lesssim JD^{3+\alpha'}$.

First apply Cauchy--Schwarz to obtain
$(\sum_T a_T c'_T)^2\le W_*\sum_T a_T(c'_T)^2$. With the time assignment fixed,
the unsquared sum $\sum_T a_T c'_T$ is linear in the angular weights. Hence we may
select one of the original families of multipliers for which this sum does not increase.
We need no second moment bound for the selected family. For each cap with retention
factor $h$, exclude $\supp(1-h)$. For every deleted angular box $j$, exclude
$\supp\psi_j$. Every remaining geometric label has weight one, since $\varpi=1$
on its slope. Denoting the remaining incidences $(i,T,x)$ by $\mathcal R$, we obtain
\begin{equation}
\left(\sum_{(i,T,x)\in\mathcal R}a_T\right)^2
\lesssim \cL J^C D^{-2+\eps_s}NW_* .\tag{15}\label{eq:15}
\end{equation}
Throughout this selection we keep the maximizing strips and their neighbors determined
by the fractional weights. To obtain \eqref{eq:15}, prescribe $\eps_s>0$ first and then
take $\alpha',\eps',\nu,b>0$ sufficiently small that
$2\eps'+C\alpha'+\nu+b<\eps_s$, with $C$ accounting also for the extra $\alpha'$ from
the point count bound.

\section{The geometric induction}\label{sec:10}
We prove Proposition~\ref{core}. The estimates of Section~\ref{sec:5} apply to
sets satisfying a cubic bound on the number of marked points in each ball.
To treat arbitrary sets we remove the cubes where this bound fails and estimate
the incidences in those cubes by slicing.

\subsection{Geometric estimates for dense cubes}\label{start:10}

We return to the scales $D,\delta$ of Section~\ref{sec:2}. Fix $0<\sigma\ll\eps$, set
$\beta=2-\sigma$, and write
$$
h=D^{-k},\quad \rho=\delta/h,\quad D'=1/\rho,\quad \theta=\alpha\sigma/100.
$$
Choose $\gamma\ll\min(c_0,\sigma)$, then $\alpha\ll\gamma$ and $k\ll\alpha\sigma$.
Throughout Section~\ref{sec:10}, unless otherwise specified, a cube carries a
strip index $i$, and sums over cubes include this index. Starting with half-open cubes of
side $\rho$, we pair adjacent intervals in each coordinate until the top cubes have side
length in $(1/2,1]$. A bounded observation region requires only a bounded number of top
cubes. Each tree has a single strip index, and we count each geometric cube at most once
for that index. We assign each $\delta$-cube to the unique $\rho$-cube containing its center
and keep its strip index. This allows an additional time margin of $O(\rho)$ for the centers
of the $\rho$-cubes. We account for the shifts of the centers over all generations in
Section~\ref{sec:13}. Since the velocities are bounded and $\delta/\rho=h=o(1)$, any ray
meeting a fine cube also meets its parent. We fix $C_{\rm hit}$ large enough for this
implication to hold both here and throughout the dyadic tree.

\head{Induction hypothesis}
Let $B\ge1$. At the current scale we seek an assignment of time strips for which the
retained masses, summed over all directions in each cube, have sum of squares at most
$B\delta^\beta W_*$. At coarser scales we assume the same assertion for any prescribed
set of unavailable pairs $(T,i)$. The total mass on the right counts each input label
once. If $W_*=0$, we take the empty assignment.

Section~\ref{sec:13} specifies all the coarser problems whose assignments we obtain in
advance. We first take the union of these assignments. Any further assignment can only
decrease the nonnegative masses in each of the coarser problems. Here we use all levels of
the tree with side length $l\ge D^\theta\rho$, at each of which the sum of squares over
cubes, with all directions included, is at most $Bl^\beta W_*$. In Section~\ref{sec:12}
we also use the estimate at side length $\rho$ with all directions included, as well as
a family of estimates after angular rescaling. The choice of these problems is independent
of the cubes to be marked at the current scale.

With the labels still available after taking the union, we apply the directional selection
of Section~\ref{sec:4} in each tree. We take the smallest cap width for the geometric
estimate to be $\kappa_0\sim D^{-1/2-\gamma}$, rounding down by a sufficiently large
fixed factor. In \eqref{eq:A} we take $0<a<\min(\alpha,\gamma)/2$. In this subsection $M_P$
denotes the retained mass at $P$ in the tree. It is bounded by the mass from all directions
for the same cube and strip index and is nonincreasing along each path from the top.
The selection is independent of the test set chosen below. When further pairs $(T,i)$
become unavailable, we keep the selection and all the quantities on the tree fixed.

\head{Decomposition of the marked cubes}
Let $X$ consist of $N$ distinct records for $\rho$-cubes. Here $N$ counts records.
For each strip separately, run through the dyadic scales $H\ge D^\alpha$ in increasing
order. At scale $H$, select each cube $U$ of side $H\rho$ containing $n_U>H^3$ remaining
marked points and remove all these points. Let $X_U$ be the corresponding set of leaves.
Each cube at this scale contains at most $H^3$ points of the remainder. At smaller scales
$H<D^\alpha$ we use the bound $CH^5\le CD^{2\alpha}H^3$. A ball can be covered by a
bounded number of cubes of comparable size. Since $D'=D^{1-k}$ and
$2\alpha\le4\alpha(1-k)$, the remainder satisfies \eqref{eq:6} with inverse scale $D'$
and $\alpha'=4\alpha$. For each selected $U$, the number of points of $X_U$ in any strict
descendant $V$ is at most $CD^{2\alpha}(\ell(V)/\rho)^3$. Indeed, we have either treated
the level of $V$ before selecting $U$ or can use the five-dimensional bound at that level.
For radii above the side length of the top cubes, we sum the bounds for the bounded number
of top cubes.

We apply \eqref{eq:15} once to the sparse remainders $X_i$ of all strips together. For
each label we delete only a strip of maximal weighted count and its two neighbors. We may
repeat this step when subdividing a region enlarged by a fixed factor and when iterating
on exceptional sets below. The density bound \eqref{eq:4} still holds for
$\rho\le s\le1$, and $D^{-c_0}\le(D')^{-c_0}$. Thus the density and phase bounds required
in the sparse estimate hold at the new scale.

\subsubsection{Freezing the velocity on the whole parent cube}\label{subsec:freeze-parent}

If $H\le D^{2/5}$, then $H^2\rho D^{-c_0}\le D^{-1/5+k-c_0}=o(1)$, where we take
$k<1/5$. Thus the error from freezing the velocity on $U$, divided by the target side
length $\rho$, is $o(1)$. For the path bound in \eqref{eq:A} we use
$$
L_U M_U=\max_{\substack{V\in X_U\\ V\subseteq P\subseteq U}}
M_P\ell(U)/\ell(P).
$$
The maximum includes $U$ and runs only over paths to marked leaves. Hence every ancestor
used in the maximum has an admissible leaf record from which it inherits its strip index.
If the problem at the scale of this ancestor is nonterminal, the time coordinate of its
center differs from that of the marked leaf by $O(D_0^{-\lambda_*})$, within the additional
time margin of that problem. At a terminal scale we use the full time domain. If $M_U=0$,
the whole subtree contributes zero.

Fix $H$ and let $l_0$ be the smallest side length in the tree with $l_0\ge D^\theta\rho$.
Since $\theta<\alpha$, we have $l_0\le\ell(U)$. At each fixed level $\ell(P)=l\ge l_0$,
descendants of distinct $U$ are distinct, so we can bound the contribution by the sum of
squares of the masses at that level times $(\ell(U)/l)^2$. For $\ell(P)<l_0$, we bound
$M_P$ by the mass of its ancestor of side $l_0$ and $\ell(U)/\ell(P)$ by $H$. We need only
one maximum for each $U$. Summing over dyadic levels and using $2-\beta>0$, we obtain
$$
\begin{aligned}
\sum_U(L_UM_U)^2
&\lesssim BW_*
\left(\sum_{l_0\le l\le H\rho}(H\rho/l)^2l^\beta+H^2l_0^\beta\right)\\
&\lesssim\cL B(H\rho)^\beta W_* H^{2-\beta}D^{\theta\beta}.
\end{aligned}
$$
By H\"older's inequality and \eqref{eq:A},
$$
\sum_U\sum_{V\in X_U} M_V
\lesssim D^{3\xi/4}\sum_U n_U^{1/4}H^{-1/4} L_U^{1/4} M_U.
$$
Since $n_U>H^3$, we have $n_U^{1/4}\le n_U^{1/2}H^{-3/4}$. Cauchy--Schwarz and
H\"older's inequality give
$$
\sum_U n_U^{1/2} L_U^{1/4}M_U
\le N^{1/2}\left(\sum_U (L_U M_U)^2\right)^{1/8}
\left(\sum_U M_U^2\right)^{3/8}.
$$
We apply the induction hypothesis at side length $H\rho$ to the last factor.
Relative to $(BN\rho^\beta W_*)^{1/2}$, the exponent of $H$ is
$-1+\beta/2+(2-\beta)/8=-3\sigma/8$. The resulting factor is at most
$$
\cL D^{3\xi/4+\theta\beta/8}H^{-3\sigma/8}\le \cL D^{-\alpha\sigma/4},
\quad \xi\ll\alpha\sigma.
$$

\subsubsection{Freezing the velocity on successive segments of a path}

Suppose $H>D^{2/5}$. Let $T_0=\log_2 D$ and let $j_0,j_1$ be the depths of $U$ and the
leaves, respectively. We measure depth from the top cube, so the side length at depth $j$
is $2^{-j}$ times a fixed factor in $(1/2,1]$. We omit leaves of zero mass from the ratios
below and account separately for the errors from cubes of negligible mass.

For each selected leaf of positive mass, let $P_i$ be its ancestor at depth $i$, including
the leaf itself. Starting at $j=j_1$, move up this path as follows. If $j-j_0>4\gamma T_0$,
set
$$
u=\max(j_0,\lceil j/2-\gamma T_0\rceil),\quad
v\in\mathop{\rm argmax}_{u\le i\le j} 2^i M_{P_i},
$$
taking the smallest maximizing index. If $v\le j-\gamma T_0$, the maximality at $v$ gives
the path bound in \eqref{eq:A} with $L=1$ on the segment from $P_v$ to $P_j$. Use this
segment and continue with $j=v$. If $v>j-\gamma T_0$, declare the leaf exceptional.
Stop when $j-j_0\le4\gamma T_0$.

Every segment used in the iteration satisfies $2^{-2v}D^{-c_0}\ll2^{-j}$, with scale ratio
between $D^\gamma$ and $D^{1/2+\gamma}$. Indeed, $u\ge j/2-\gamma T_0$ and $2\gamma<c_0$ give
$$
2^{-2u}D^{-c_0}/2^{-j}\le D^{2\gamma-c_0}=o(1),
\quad 2^{j-u}\le D^{1/2+\gamma}.
$$
By the bounds on the velocity and its space and time derivatives, the first expression
controls the distance from a ray in the cube to the line obtained by freezing its velocity
at the cube center, divided by the target side length. This bound holds for both segments
from $P_u$ to $P_v$ and from $P_v$ to $P_j$. The second inequality ensures that $\kappa_0$
is at most the reciprocal of the scale ratio on either segment.

\head{Counting exceptional leaves}
Fix $j,u,v$ and $P_u$ for an exceptional leaf and group the possible $P_v$ dyadically by
the ratio $L=2^vM_{P_v}/(2^uM_{P_u})\ge1$. On the segment from $P_u$ to $P_v$, all
intermediate ratios are bounded by a fixed multiple of the value of $L$ for the group.
The velocity can be frozen on this segment and $H'=2^{v-u}\gtrsim D^\gamma$. In fact,
if $u>j_0$, then $v-u>j/2-1$ and $j>4\gamma T_0$. If $u=j_0$, then $v-u>3\gamma T_0$.
Thus $H'$ satisfies the lower bound in \eqref{eq:A} in both cases. Let $m$ be the number
of distinct $P_v$ in the group. Since $M_{P_v}\sim L M_{P_u}/H'$, \eqref{eq:A} gives
$$
m(LM_{P_u}/H')^{4/3}\lesssim D^\xi(H')^{-1/3}L^{1/3}M_{P_u}^{4/3},
\quad m\lesssim D^\xi H'/L.
$$
Sum over $L$, multiply by the bound $C2^{5(u-j_0)}$ for the number of cubes $P_u$ in $U$
and then by the bound $CD^{2\alpha}2^{3(j_1-v)}$ for the number of marked points in each
$P_v$. Dividing by $n_U\ge 2^{3(j_1-j_0)}$, we bound the exceptional proportion by
$$
\cL D^{\xi+2\alpha}2^{4u-2v-2j_0}
\lesssim\cL D^{\xi+2\alpha-2\gamma}.
$$
For $u>j_0$ we used $4u\le2j-4\gamma T_0+4$ and $2v>2j-2\gamma T_0$.
For $u=j_0$ we used $v-j_0>3\gamma T_0$. Even after summing over all choices of levels,
there are at most $D^{-\gamma}N$ exceptional points.

We repeat the decomposition into dense and sparse sets with the exceptional points as
the new test set, keeping the geometric trees fixed. Since $N\lesssim JD^5$ and $J\le D$
at every nonterminal scale by Section~\ref{sec:13}, the exceptional set is empty after at
most $1+\lceil 7/\gamma\rceil$ rounds. In each round the sets of points removed are
disjoint, so $\sum_U n_U\le N$ even when the parent cubes are nested. We take the union
of the strip assignments and of the hyperplane bands over all rounds.

\head{Nonexceptional leaves}
Group these leaves by the sequence of depths visited, of length $O(1/\gamma)$. For a
fixed sequence we iterate \eqref{eq:A} from the bottom up, with all intermediate masses
taken from the same tree. On the lowest segment we apply \eqref{eq:A} separately for
each parent. On the next segment up, we apply \eqref{eq:A} with these distinct parents
as the target cubes. Each segment contributes $D^\xi 2^{-(j-v)/3}$, and the scale ratios
multiply. There are $O((1+\log D)^{C/\gamma})$ sequences. At the top at most $4\gamma T_0$
levels remain. We count at most $CD^{20\gamma}$ cubes there, use $M_{P_j}\le M_U$, and allow
a factor $D^{4\gamma/3}$ for the missing decay. We obtain
$$
\sum_{\substack{V\in X_U\\ V\ \mathrm{nonexceptional}}}M_V^{4/3}
\lesssim\cL D^{C(\xi/\gamma+\gamma)} H^{-1/3}M_U^{4/3}.
$$
As in Section~\ref{subsec:freeze-parent}, we apply H\"older's inequality and use
$n_U^{1/4}\le n_U^{1/2}H^{-3/4}$. Cauchy--Schwarz in $U$ and the induction hypothesis at
side length $H\rho$ then give the factor $\cL D^{C(\xi/\gamma+\gamma)}H^{-\sigma/2}$
relative to $(BN\rho^\beta W_*)^{1/2}$. Choosing first $\gamma\ll\sigma$ and then
$\xi\ll\alpha\gamma\sigma$, we bound this factor by $\cL D^{-\alpha\sigma/4}$ since
$H>D^{2/5}$.

\subsection{A simultaneous choice for all cubes}\label{sec:11}

Combining the estimates for dense cubes with \eqref{eq:15}, we obtain the following
bound for any set $X$ of $N$ records for $\rho$-cubes. There is an assignment of time
strips and a choice of directional exclusions for each cube such that the retained
masses $b_P$ satisfy
$$
\sum_{P\in X} b_P
\lesssim\cL J^C\sqrt{NW_*}
\left(B^{1/2}\rho^{\beta/2}D^{-\alpha\sigma/4}
+(D')^{-1+\eps_s/2}\right).
$$
Denote the expression in parentheses by $Z$. For each marked leaf removed in a dense
cube, take the union of all directions excluded along its path. The retained mass is
then bounded by the mass on the tree, apart from the error on paths stopped at cubes
of negligible mass. On each such path the actual remaining mass is at
most $D^{-B_0}W_*$. Since $N\lesssim JD^5$, $J\le D$ and $W_*\lesssim1$, taking $B_0>10$
suffices to give $ND^{-B_0}W_*\lesssim\sqrt{NW_*}Z$. For a fixed test set, the groups
of marked points in each round are disjoint. Cauchy--Schwarz thus incurs only a
logarithmic loss in summing the square roots of their sizes over the scales. The number
of rounds is bounded, and we may take the union of all the time and directional exclusions.

At inverse scale $D'$ in the sparse estimate we use the exponent $k/(1-k)$ for the
width of the hyperplane bands and retain the exponent $g$ for their number. For either
estimate the number of excluded caps of width $u$ per cube is at most
$\cL D^{-b_*}u^{-1}$, where $b_*$ is less than half the smallest of the exponents
in the cap thresholds for the geometric and analytic estimates. The cap widths in the
analytic estimate are $\gtrsim(D')^{-1/2+a_*}\gtrsim\kappa_0$. Each cube has at most
$\cL D^g$ hyperplane bands of width at most $Ch$. We can describe all these bands by
the direction map at the cube center, since velocities at any two points used for
freezing differ by at most $CD^{-c_0}=o(h)$. For each label we delete at most a
polylogarithmic number of additional strips. No directional exclusions are needed
for unmarked cubes.

\head{From marked sets to a sum of squares}
Let $s=(s_P)_P$ be a nonnegative unit vector in $\ell^2$. For the records with
$s_P\le D^{-12}$, each label meets at most $O(D)$ cubes over the time domain for
each strip index. Their contribution to $\sum_Ps_P b_P$ is $O(D^{-12}JD W_*)$.
Group the remaining records into the sets $X_m=\{P:2^{-m-1}<s_P\le2^{-m}\}$.
Make a choice of exclusions for each group and take the union. This can only decrease
the retained mass in each group. Since
$$
\sum_m2^{-m}|X_m|^{1/2}
\le C(1+\log D)^{1/2}
\left(\sum_m 2^{-2m}|X_m|\right)^{1/2}
\lesssim (1+\log D)^{1/2},
$$
there is a choice for which $\sum_Ps_P b_P\lesssim\cL J^C Z\sqrt{W_*}$.
We allow one additional logarithmic factor in the bounds on the numbers of exclusions
to accommodate this union, uniformly in $s$.

Since the sets of labels and records are finite, the admissible choices give only
finitely many distinct nonnegative mass vectors. Let $a$ be the point of their convex
hull nearest to the origin. If $a\ne0$, then $s=a/\|a\|_2$ is nonnegative. For each
candidate vector $b$, the right derivative of the squared norm along the segment from
$a$ to $b$ at $a$ is nonnegative, so $\langle s,b\rangle\ge\|a\|_2$. Applying the
preceding estimate to this $s$ bounds $\|a\|_2$. Now choose the exclusions at random
according to a finite convex combination representing $a$. Since $\mathbb E b=a$,
we obtain, also when $a=0$,
$$
\sum_P (\mathbb E b_P)^2
\lesssim\cL J^C
\left(B\rho^\beta D^{-\alpha\sigma/2}+(D')^{-2+\eps_s}\right) W_*.
$$
The square here is taken after the expectation. All assignments at coarser scales and
all geometric trees are fixed throughout this random choice.

\head{A deterministic choice}
First round each set of excluded directions outwards to a union of cells of an angular
grid of mesh $D^{-C_2}$, much finer than both $h$ and $\kappa_0$. This can only decrease
the retained mass, and a fixed enlargement of the caps and bands suffices to cover the
rounded sets when we estimate their contributions. Delete every pair $(T,i)$ whose
probability of deletion is at least $1/4$. For each label this increases the bound on
the number of deleted strips by at most a factor of four.

Draw $m=C\log D$ independent samples, taking the union only of their directional
exclusions. There are $O(JD^{5+3C_2})$ pairs consisting of a cube record and an angular
grid cell. If the probability of exclusion for a given pair is at least $1/4$, the
probability that all samples miss it is at most $(3/4)^m$. By the union bound we can
cover all such pairs simultaneously. For a label still contributing to a cube, each
of the two deletion probabilities in a single draw is less than $1/4$. Thus the
probability of surviving both deletions is at least $1/2$, without any independence
assumption within a draw. The final retained mass at each $P$ is at most
$2\mathbb E b_P$.

For a $\delta$-cube assigned to $P$, the mass still available in time and outside the
directions excluded at $P$ is therefore at most $2\mathbb E b_P$. At most $O(h^{-5})$
fine cubes are assigned to any $P$. Multiply the preceding sum of squares by $Ch^{-5}$
and divide by $B\delta^\beta W_*$. Using $B^{-1}\le1$ and suppressing $\cL J^C$,
we get the two powers
\begin{equation}
D^{(5+\beta)k-\alpha\sigma/2},\quad
D^{7k-\sigma+(1-k)\eps_s}. \tag{16}\label{eq:16}
\end{equation}
We estimate the contributions of the excluded caps and hyperplane bands directly on
the fine cubes, with no further factor of $h^{-5}$.

\subsection{Angular rescaling and the contribution of the excluded directions}\label{sec:12}

\subsubsection{Two covering factors}\label{subsec:two-coverings}

For each angular width $u$ on the grid, let $M_{Q_d,\theta_u}$ be the mass of all
labels meeting the cube $Q_d$ of side $d$ whose slopes lie in $\theta_u$ and whose
strip index remains available after the time assignments. This includes the
directions excluded in the preceding selection.
For $\delta\le d\le u\le1$, suppose the induction estimate at the coarser scale $d/u$
is available. Then
\begin{equation}
\sum_{Q_d,\theta_u} M_{Q_d,\theta_u}^2
\lesssim B u^3(d/u)^\beta W_* . \tag{17}\label{eq:17}
\end{equation}
The cubes $Q_d$ retain their strip indices. We take only the center records needed at
this stage, including those in the time intervals of length $O(\rho)$ used in
Section~\ref{subsec:parameter-boxes}. Each rescaled problem uses the original strip
indices and the enlarged time range of Section~\ref{sec:13}. We shall use \eqref{eq:17}
only when $d/u$ exceeds $\delta$ by a factor of at least a fixed positive power of $D$.

Fix in advance a grid of caps in slope space with spacing comparable to $u$ and bounded
overlap, such that a bounded number of grid caps cover any cap of radius $Cu$.
We can take the grid caps to have radius $cu$ so that the transformed slopes lie in
a fixed interior patch. For a fixed cap center $\omega$, partition the initial parameters
$b_T$ into boxes of transverse width $u$ and width $u^2$ in the coordinate
$\widehat\omega\cdot b_T$. Let $M\xi=(u\xi'+\omega\xi_4,\xi_4)$. For each nonempty box,
choose a label $T_0$ in the box and let $z_b=z_{T_0}(0)$. As in \cite[(2.1)]{W}, use this
base point at time zero to define
$$
Y_x=u^{-2}M^\top(F_z(\omega)-F_{z_b}(\omega)),\quad Y_t=t,\quad
b'_T=u^{-2}M^\top(b_T-F_{z_b}(\omega_T)).
$$
In the current chart $D\le\sqrt R$, and coarsening the grid alone leaves $R,\lambda$
unchanged. In the rescaled chart we take
$$
\begin{aligned}
\phi'(Y,\xi)&=u^{-2}(\phi(z,M\xi)-\phi(z_b,M\xi)),\\
R'&=Ru^2,\quad \lambda'=\lambda u^2,\quad D_{\rm child}=u/d.
\end{aligned}
$$
Then $\lambda'\ge(R')^{1+\eps_0}$, $R'/\lambda'=R/\lambda$ and
$D_{\rm child}\le uD\le\sqrt{R'}$. Taking the frequency gradient along the ray gives
$b'_T$ at the new slope $(\omega_T-\omega)/u$. This is the composition in
\cite[Proposition~2.2(iii)]{W} with angular rescaling factor $1/u$.

Homogeneity gives $\widehat\omega^\top\partial_\omega F_z(\omega)=0$. Thus, whenever
$|\omega_1-\omega|\lesssim u$,
$$
|F_z(\omega_1)-F_z(\omega)|\lesssim u,\quad
|\widehat\omega\cdot(F_z(\omega_1)-F_z(\omega))|\lesssim u^2.
$$
We use these bounds to compare $F_{z_b}(\omega_T)$ with
$F_{z_b}(\omega_{T_0})=b_{T_0}$. Since $b_T$ and $b_{T_0}$ lie in the same box,
$|b'_T|\lesssim1$, so the relevant rays in the rescaled chart remain bounded throughout
the time domain. More precisely, if $|b_T|\le C_b$ in the parent chart, the inverse
bound for the mixed derivative matrix gives $|z_b|\le 2C_b$. Since $F_0=0$, the angular
derivatives at $z_b$ used in the Taylor estimates above are bounded by $C|z_b|$.
Hence $|b'_T|\le C(1+C_b)$, where $C$ depends only on the fixed shape of the boxes and
the derivative bounds on the enlarged charts. We iterate this affine bound up to the
finite depth given in Section~\ref{sec:13} and allow the largest resulting spatial
margin. In the original chart these fixed margins occupy only $O(R/\lambda)$ and do
not grow with the root scale.

\head{Parabolic density in the rescaled chart}
Start with weights $u^{-5}a_T$. Consider a test of width $d/u\le v\le1$ centered at
$(\eta,b'_0)$ in the rescaled parameters. If the central slope lies outside the chart,
we may replace it by an actual slope in the test when the test is nonempty. The
transverse displacement is $O(v)$, so the change of orientation costs $O(v^2)$ in the
short coordinate. Set $\alpha=\omega+u\eta$ and
$b_0=F_{z_b}(\alpha)+u^2 M^{-\top} b'_0$. Then $|\omega_T-\alpha|\lesssim uv$,
$|(b_T-b_0)'|\lesssim uv$, and
$$
\widehat\alpha\cdot(b_T-b_0)=
\widehat\alpha\cdot(F_{z_b}(\omega_T)-F_{z_b}(\alpha))
+u^2\widehat\eta\cdot(b'_T-b'_0).
$$
Both terms are $O((uv)^2)$, by homogeneity for the first and the test condition for the
second. Since $uv\ge d\ge\delta$, a bounded number of original tests of width $uv$
suffice. Indeed, first subdivide the slope cap, then reorient each position box using
the new cap center, increasing its short width by at most $O((uv)^2)$, and finally
subdivide the position boxes. By \eqref{eq:4} the rescaled mass in the test is at most
$Cv^5$. An original test of width $u$ with a fixed enlargement bounds the total mass
in the box. Dividing the new weights by a uniform constant if necessary preserves the
original density constant. We absorb such fixed factors in the implicit constants below.

\head{Forward covering}
Fix an original cube center $z_Q=(x_Q,t_Q)$ and a cap. For each label meeting the cube
we map just the point $z_T(t_Q)$ to the rescaled chart. Since
$b_T=F_{z_T(t_Q)}(\omega_T)$, the second-order estimate above and the derivative bounds
in $z$ give
$$
|b_T-F_{z_Q}(\omega)|\lesssim u+d,\quad
|\widehat\omega\cdot(b_T-F_{z_Q}(\omega))|\lesssim u^2+d.
$$
As $d\le u$, at most $C(1+d/u^2)$ initial boxes can occur. For each such box the
images of the points $z_T(t_Q)$ have diameter $O(d/u)$ in the first three coordinates
and $O(\min(1,d/u^2))$ in the fourth, where we also used boundedness of the rescaled
rays. All the images have time coordinate $t_Q$. Assign each to the cube of side $d/u$
containing it. Bounded velocity controls the displacement to the time of the cube
center, so the rescaled ray meets this cube. Summing over the boxes, we need at most
$$
C(1+d/u^2)\left(1+\min(1,d/u^2)/(d/u)\right)
\lesssim u^{-1}
$$
pairs consisting of an initial box and a rescaled cube. For $d\le u^2$ the first factor
is bounded and the second is at most $1+u^{-1}$. For $d>u^2$ the two factors are
$O(d/u^2)$ and $O(u/d)$, respectively. Thus Cauchy--Schwarz costs at most $Cu^{-1}$
when we square the sum of the associated masses.

\head{Reverse covering}
Fix a rescaled cube for a given box. Its time projection has length $d/u$ and meets at
most $O(u^{-1})$ time intervals of length $d$ in the original grid. In each such interval
we have
$$
F_z(\omega)-F_{\tilde z}(\omega)=u^2M^{-\top}(Y_x-\widetilde Y_x)=O(d).
$$
By the inverse bound for the spatial mixed derivative matrix and the time displacement
$O(d)$, the corresponding spatial positions in the original chart differ by $O(d)$.
Thus only a bounded number of original cubes occur in each time interval. The strip
index is fixed and gives no further multiplicity.

Let $W_{\theta_u,\mathfrak b}$ denote the normalized input mass for a cap and box.
At each width an original label belongs to a bounded number of caps and to one box per
cap. The two covering bounds, the weight normalization and the induction hypothesis give
$$
\begin{aligned}
\sum_{Q_d,\theta_u}M_{Q_d,\theta_u}^2
&\lesssim u^{-1}u^{-1}u^{10} B(d/u)^\beta
\sum_{\theta_u,\mathfrak b} W_{\theta_u,\mathfrak b}\\
&\lesssim u^8 B(d/u)^\beta u^{-5} W_* .
\end{aligned}
$$
This proves \eqref{eq:17}. For each $\delta$-cube we have at most
$\cL D^{-b_*}u^{-1}$ excluded caps at each width $u$. Enlarge them by a fixed factor,
cover them by grid caps and discard repetitions. By Cauchy--Schwarz and \eqref{eq:17}
with $d=\delta$, the sum of squares for the excluded caps is at most
$$
\cL B\delta^\beta W_*D^{-b_*}\sum_u u^{2-\beta}.
$$
Only $u\lesssim\cL D^{-b_*}$ can occur, so every application of the induction
hypothesis here is at a coarser scale.

\subsubsection{Local velocity averaging in a hyperplane band}

Number the hyperplane bands separately in each $\rho$-cube and fix one index.
Let $G=D^e$, with $0<e\ll k$. If the band contains no two directions separated by at
least $cG^{-1}$, the slopes in use lie in a single cap of radius $O(G^{-1})$ by the
inverse Lipschitz bound for the direction map. Applying \eqref{eq:17} at $d=\delta$
and $u\sim G^{-1}$ gives a factor $\cL G^{-(3-\beta)}$ relative to
$B\delta^\beta W_*$.

\head{Nondegeneracy of the section}
Suppose that the band contains two unit directions $g_i$ separated by at least $cG^{-1}$.
Let $n$ be the unit normal to the hyperplane and let $A$ be the matrix of the cotangent
cone frozen at the cube center. Then $|n\cdot g_i|\lesssim h$ and
$g_i^\top A^{-1}g_i=0$. Choose $S$ with $S$ and $S^{-1}$ uniformly bounded such that
$$
S^\top\operatorname{diag}(I_4,-1)S=A^{-1},\quad
\widetilde n=S^{-\top}n,\quad Sg_i=r_i(v_i,1),\quad |v_i|=1.
$$
Here $|r_i|\sim1$. The time components of the original directions are bounded below by a
positive constant, so $|g_1\wedge g_2|\gtrsim |g_1-g_2|$. Since $S^{-1}$ is bounded and
$|(v_1,1)\wedge(v_2,1)|\lesssim|v_1-v_2|$, we have $|v_1-v_2|\gtrsim G^{-1}$.
Consequently $|v_1+v_2|/2\le1-c'G^{-2}$. Averaging the two relations
$|\widetilde n_x\cdot v_i+\widetilde n_t|\lesssim h$ gives
$$
\begin{aligned}
|\widetilde n_t|&\le(1-c'G^{-2})|\widetilde n_x|+O(h),\\
n^\top A n&=|\widetilde n_x|^2-|\widetilde n_t|^2\gtrsim G^{-2},
\end{aligned}
$$
where we used $|\widetilde n|\sim1$ and $h=o(G^{-2})$. In the original coordinates,
bounded velocity and the near tangency of $g_i$ to $n^\perp$ also give
$|n_t|\lesssim |n_x|+h$. Thus the absolute value of at least one spatial component of
$n$ is bounded below by a fixed positive constant.

Fix a $\rho$-cube $P$. Solve for this spatial coordinate on $n^\perp$, and let $L_n$
be the linear embedding that parametrizes $n^\perp$ by the three free spatial coordinates
and time. Both $L_n$ and its inverse on the image are bounded. For a ray meeting $P$
whose direction at the center of $P$ lies in the chosen band,
the line through $z_T(t_P)$ with velocity frozen at the center of $P$ approximates the
ray on $|t-t_P|\le C\rho$ to within $O(\rho^2D^{-c_0})=o(\delta)$. Group the fine cubes
into half-open layers of width $\delta$ according to the normal coordinate $n\cdot z_Q$
of their centers. Write $\Pi_l$ for the middle hyperplane of layer $l$. The normal
coordinate of each frozen line varies by $O(h\rho)=O(\delta)$ over this time interval,
so the line contributes to only a bounded number of layers. In each relevant layer,
move the point on the line at time $t_P$ to $\Pi_l$ along the spatial coordinate just
solved for, at a cost of $O(\delta)$. Changing the same component of the velocity by
$O(h)$ makes the direction parallel to $\Pi_l$.

\head{Correcting the velocity and estimating the curvature}
Let $\mathsf C=L_n^\top A^{-1}L_n$. The complementary minor identity gives
$$
|\det\mathsf C|
=\det(L_n^\top L_n)|\det(A^{-1})|\,|n^\top A n|\gtrsim G^{-2}.
$$
Indeed, orthonormalize the columns of $L_n$, complete the orthonormal basis with $n$,
and compute the last diagonal entry of the inverse matrix in this basis. The vector
$An$ spans the orthogonal complement of $n^\perp$ with respect to $A^{-1}$ and has
positive quadratic form $n^\top A n$. Thus $\mathsf C$ has signature $(3,1)$.

Write the direction just moved into the hyperplane as $L_n V$, where $V=(v,1)$.
Then $V^\top\mathsf C V=O(h)$, and the determinant bound and boundedness of the matrix
give $|\mathsf C V|\gtrsim G^{-2}$. The first three components of $\mathsf C V$ have
norm at least $cG^{-2}$, since $|v|\lesssim1$ and the last component equals $O(h)$
minus the dot product of $v$ with the first three components. Along the unit direction of
the spatial gradient of the quadratic polynomial, its first derivative has magnitude at
least $cG^{-2}$ at $v$ and its second derivative is bounded. Since $hG^4=o(1)$, the
first derivative retains its sign and at least half its initial magnitude over a distance
$CG^2h$. Moving in the appropriate direction, we reach an exact zero by the intermediate
value theorem. Continue to denote the corrected vector by $V$. The corrected line differs
from the original ray by $O(G^C\delta)$ throughout the interval.

At the zero, take two orthonormal spatial tangent vectors $W_1,W_2$ and a unit spatial
normal $E$ to the section, giving each a zero time component. The basis $(W_1,W_2,V,E)$
has determinant of absolute value one. Expanding in this basis gives
$$
|\det\mathsf C|=|V^\top\mathsf C E|^2
\det(W_i^\top\mathsf C W_j)_{1\le i,j\le2}.
$$
The form $\mathsf C$ is positive semidefinite on the Lorentz orthogonal complement of
$V$, with nullspace exactly $\R V$, as one sees by reducing the form to its diagonal
normal form. The tangent vectors have zero time component, so the two-by-two matrix on
the right is positive definite. By the determinant lower bound and the upper bound on
the matrix norm, its smallest eigenvalue is at least $cG^{-C}$. Dividing the tangential
Hessian by the length of the spatial gradient shows that the two principal curvatures
have the same sign and absolute values between $cG^{-C}$ and $CG^C$.

\head{Height estimates}
In the bounded velocity region the implicit function theorem gives graphs
$v=v(\theta)$ for $\theta\in\R^2$ in convex disks. By the gradient lower bound and the bounded
coefficients of the quadratic polynomial we can use disks of radius $cG^{-C}$, with
the graph still defined on twice the disk and derivatives of any required fixed order
bounded by $C_mG^{C_m}$. Indeed, on a neighborhood of radius much smaller than the
gradient lower bound we can keep a single partial derivative bounded away from zero.
Successive implicit differentiations introduce only finite powers of that derivative
in the denominator. In local orthonormal spatial coordinates we may write the graph as
a translate of $(\theta,F(\theta))$ with $\|\nabla F\|\le1$ and, reversing the normal
if necessary, $F''\ge cG^{-C}I_2$. At most $CG^C$ such graphs cover the bounded region
of the section. Assign each line a unique graph in the overlaps.

For every unit vector $\omega=(\omega',\omega_3)$ we have
$$
|\{\theta:|\omega\cdot v(\theta)-c|\le l\}|\lesssim G^C l.
$$
If $|\omega_3|\le1/3$, the derivative in the unit direction of $\omega'$ has a fixed
positive lower bound, and we integrate along lines in that direction. Otherwise either
$\omega\cdot v(\theta)$ or its negative has Hessian bounded below by $cG^{-C}I_2$.
Let $\theta_0$ minimize this function on the closed disk, possibly at the boundary.
On every ray from $\theta_0$ into the disk the initial one-sided derivative is
nonnegative, so the derivative at radius $r$ is at least $cG^{-C}r$. Changing variables
from $r$ to the function value in the polar area element $r\dd r\dd\varphi$ proves
the bound. The argument also applies on the support of a cutoff in the slightly larger
graph.

\head{Local time origin and parameter boxes}
On each $\Pi_l$ choose the base point $z_{P,l}$ at time $t_P$ whose three free spatial
coordinates are those of the center of $P$. Set
$$
\tau=(t-t_P)/\rho,\quad X=(x_{\rm free}-x_{P,\rm free})/\rho.
$$
We have $|\tau|\le C$. Points of the middle hyperplane take the form
$z_{P,l}+\rho L_n(X,\tau)$, and every corrected line has equation
$X=y+\tau v(\theta)$. Here $y$ is the local intercept at $\tau=0$, namely the free
coordinates of the corrected line at the original time $t_P$ after the translation
and dilation above. The global time zero used for the initial boxes in
Section~\ref{subsec:two-coverings} plays no role in this grouping.

Fix a parent cube, a layer and a graph. Use the labels still available for the given
strip index after the strip assignment and contributing to at least one fine cube in
this layer and band, counting each label once in the group. The finite nonnegative
measure
$$
\mu=\sum_T a_T\delta_{(y_T,\theta_T)}
$$
has bounded support in parameter space. Let $T_\tau\mu$ be its pushforward under
$(y,\theta)\mapsto y+\tau v(\theta)$. Let $P_L$ be a smooth dyadic frequency projection
in the free spatial variables $X\in\R^3$, with $P_1$ a low-pass projection and the
symbol of $P_L$ supported in $L/2\le|\xi|\le2L$ for $L>1$. We obtain this decomposition
by taking differences of successive dilates of a smooth cutoff equal to one on the unit
ball and zero outside the ball of radius two. For $1\le L\le1/h$ partition the
five-dimensional parameter space into half-open boxes $I$ of side $1/L$ and set
$m_I=\mu(I)$. We shall prove
\begin{equation}
\|P_L T_\tau\mu\|_{L^2_{X,\tau}(|\tau|\le C)}^2
\lesssim G^C L^4\sum_I m_I^2 .\tag{18}\label{eq:18}
\end{equation}

\subsubsection{Estimating the parameter boxes in the original coordinates}
\label{subsec:parameter-boxes}

\head{Smooth densities}
Choose a smooth cutoff $\chi$ equal to one near the support of $\mu$ and supported in a
slightly larger bounded parameter chart, with derivatives of each required order bounded
by $C_mG^{C_m}$. For a smooth density $f$ we have
$$
\widehat{T_\tau(\chi f)}(\xi)=\int
e^{-i\tau\xi\cdot v(\theta)}\widehat{\chi f}(\xi,\theta)\dd\theta,
$$
where the Fourier transform on the right acts only in $y$. Insert a smooth compactly
supported time cutoff equal to one on $|\tau|\le C$. Expanding the square and integrating
by parts in time gives a kernel bounded in absolute value by
$C_m(1+|\xi\cdot(v(\theta)-v(\theta'))|)^{-m}$. For $|\xi|\sim L$ with $L>1$, fix
$\theta$ and split the absolute value of the phase difference into the ranges below $1$
and in $[2^j,2^{j+1})$. By the height estimate, the integral of the kernel bound in
$\theta'$ is at most
$$
CG^CL^{-1}\left(1+\sum_{j\ge0}2^{j(1-m)}\right)\lesssim G^CL^{-1}
\quad(m>1).
$$
The bound is symmetric in $\theta,\theta'$, so the reverse integral satisfies the same
estimate. At $L=1$ we use the area bound for the chart. Schur's test and Plancherel give
$\|P_L T_\tau(\chi f)\|_2^2\lesssim G^CL^{-1}\|f\|_2^2$.
If we multiply the output by a monomial in $\tau$ of degree at most four, or multiply
$\chi$ by derivatives of the velocity of bounded order, we need only change the time
cutoff or the amplitude, at an additional cost of at most $G^C$.

\head{Approximation of the atomic measure}
Choose a smooth compactly supported cutoff $\zeta$ on the five-dimensional frequency
space, equal to one on the unit ball. Let $\mu_{\le L}$ be the low-frequency part
defined by the multiplier $\zeta(\cdot/L)$. In the sense of tempered distributions,
$$
\mu=\mu_{\le L}+\sum_{M=2^jL,\ j\ge1} M^{-4}\Delta_{y,\theta}^2 f_M.
$$
Here $f_M=K_M*\mu$, where $K_M$ is a Schwartz kernel at scale $1/M$ with multiplier
$(\zeta(\eta/M)-\zeta(2\eta/M))|\eta/M|^{-4}$, taken to be zero near the origin.
The partial sums telescope to the low-frequency part at the largest frequency included.
Since
$$
|K_M*\overline{K_M(-\cdot)}(a-b)|\lesssim_m M^5(1+M|a-b|)^{-m},
$$
expanding the square and writing $c_I$ for the center of $I$ gives
$$
\|f_M\|_2^2
\lesssim_m M^5\sum_{I,I'}(1+L|c_I-c_{I'}|)^{-m}m_I m_{I'}
\lesssim M^5\sum_I m_I^2.
$$
In the first inequality we use a constant for neighboring boxes and $M\ge L$ for distant
ones. For the second we sum on the five-dimensional lattice with $m>5$. The same bound
holds for $\mu_{\le L}$ with $M=L$ and the corresponding low-frequency kernel.

Multiply the distributional identity by $\chi$, using $\chi\mu=\mu$. In the Fourier
representation of the pushforward, transfer the four derivatives to
$\chi(y,\theta)e^{-i\xi\cdot(y+\tau v(\theta))}$. Apart from the exponential, each term
contains at most four factors of components of $\xi$, a monomial in $\tau$ of degree at
most four and a smooth parameter amplitude bounded by $CG^C$. The estimate for smooth
densities bounds the norm of the term at scale $M$ by
$$
C G^C L^{-1/2}(L/M)^4 M^{5/2}\left(\sum_I m_I^2\right)^{1/2}.
$$
Summing over dyadic scales gives $L^{7/2}\sum_{M\ge L}M^{-3/2}\lesssim L^2$, and the
low-frequency part costs only $L^{-1/2}L^{5/2}=L^2$. Multiplication by the cutoff and
pushforward on the bounded time interval preserve distributional convergence. Indeed,
pulling back a test function and multiplying by the parameter cutoff gives a smooth
compactly supported function of the parameters after integration in time. Since the
norms are summable, the strong $L^2$ limit of the projected series agrees with the
distributional limit. Squaring the norm estimate proves \eqref{eq:18}.

\head{Recovering the fine cube masses from the averages}
Let $K=|\widehat{\psi_0}|^2$, where $\psi_0$ is smooth with small support and nonzero
integral. Then $K$ is nonnegative and bounded below by a positive constant near the
origin, and we can arrange that its Fourier support lies in the ball of radius $1/8$.
Take $s=CG^C h$ with constant and exponent large enough to cover the preceding error
in the corrected lines, and set $K_s(X)=s^{-3}K(X/s)$. For each fine cube $Q$ in
this layer let $\Omega_Q$ be the ball of radius $ch$ about the free spatial coordinates
and time of its center in the local coordinates. Let $b_Q$ be the mass of labels in
this layer and graph meeting $Q$. For $(X,\tau)\in\Omega_Q$, bounded velocity and
the error estimate for the corrected lines imply
$$
K_s*T_\tau\mu(X)\ge cG^{-C} h^{-3}b_Q.
$$
Within a layer the sets $\Omega_Q$ have bounded overlap. Indeed, we formed the layers
using the normal coordinates of the original cube centers before correcting the lines.
In the rescaled coordinates their normal coordinates differ by at most $h$ within a
layer. If the free coordinates and times also differ by $O(h)$, then all five coordinates
differ by $O(h)$. Since $|\Omega_Q|\gtrsim h^4$, we obtain
$$
\sum_Q b_Q^2
\lesssim G^C h^2\|K_s*T_\tau\mu\|_2^2
\lesssim G^C h^2\sum_{1\le L\le1/h} L^4\sum_I m_I^2.
$$
The last inequality uses the Fourier support of $K_s$, bounded overlap in the spatial
dyadic decomposition and \eqref{eq:18}. Combining the $O(G^C)$ graphs by
Cauchy--Schwarz costs only another fixed power of $G$.

\head{Return to the original parameters}
Fix a frequency scale and set $u=1/L$, $d=\rho u$. Then $h\le u\le1$ and
$\delta\le d\le u$. Two corrected lines in the same box satisfy, for every $|\tau|\le C$,
$$
\begin{aligned}
|(y_1+\tau v(\theta_1))-(y_2+\tau v(\theta_2))|
&\le |y_1-y_2|+|\tau|\,|v(\theta_1)-v(\theta_2)|\\
&\lesssim G^C u.
\end{aligned}
$$
Returning to the original space and allowing for the correction errors, the original
rays are within $O(G^C\rho(u+h))=O(G^Cd)$ of each other on $|t-t_P|\le C\rho$.
Their corrected velocities differ by $O(G^Cu)$, and each frozen velocity differs from
the corresponding corrected velocity by $O(G^Ch)$. By the inverse Lipschitz bound for
the direction map at the cube center, their original slopes differ by $O(G^C u)$.

In $|t-t_P|\le C\rho$ choose the center times of distinct grid intervals of length
$d$, with their number comparable to $\rho/d=1/u$.
At all these times we keep the strip index of $P$
and its list of available labels, even across a strip boundary. At each chosen time
assign the position of each original ray to the $d$-cube containing it and its slope to
one of the prescribed grid caps of width $u$ containing the slope. Thus the mass of each
box at each time splits among at most $CG^C$ pairs of cubes and caps. Apply
Cauchy--Schwarz at each time, sum over the times and divide by the number of time
intervals to get
$$
\sum_{P,l,{\rm graph},I}m_I^2
\lesssim G^C u\sum_{Q_d,\theta_u}M_{Q_d,\theta_u}^2.
$$
To check the multiplicity, fix a pair on the right and its strip index. Each original
ray assigned to the pair meets a fine cube near its parent $P$. By bounded velocity the
center of $P$ is within $C\rho$ of the $d$-cube, so only a bounded number of parents
are possible. For each parent a label occurs in a bounded number of layers and in only
one graph and one parameter box per layer. Hence the sum of all portions assigned to the
pair is at most a fixed multiple of its mass, and the sum of their squares is bounded by
the square of their sum. This multiplicity bound holds for each fixed band index.

Substituting \eqref{eq:17} with $d/u=\rho$, we bound the contribution at each frequency
scale by
$$
C G^C B h^2 L^4 u\cdot u^3 \rho^\beta W_*
= C G^C B h^{2-\beta}\delta^\beta W_*.
$$
For $u=1$ we use the estimate at scale $\rho$ in the original chart directly. Combining
the frequency scales costs only a logarithmic factor. Each cube has at most $\cL D^g$
bands. Applying Cauchy--Schwarz in the band index and then summing the estimates for the
individual indices, we obtain the bound
$$
\cL D^{2g}(D^{-(3-\beta)e}+D^{Ce-k\sigma})
$$
for the combined contribution of the degenerate and nondegenerate bands relative to
$B\delta^\beta W_*$.

\subsection{Order and termination of the geometric induction}\label{sec:13}

Given $\eps_0$ and the desired loss $\eps$, first choose $0<\sigma\ll\eps$, set
$\beta=2-\sigma$ and require $\eps_s<\sigma/8$ in the sparse estimate.
We choose the remaining parameters in the following order.
\begin{enumerate}
\item Choose $\gamma\ll\min(c_0,\sigma)$ with $2\gamma<c_0$, then
$\alpha\ll\gamma$ so that the loss from $\alpha'=4\alpha$ in \eqref{eq:6} fits within
$\eps_s$. Set $\theta=\alpha\sigma/100$ and take $\xi\ll\alpha\gamma\sigma$ in the
geometric slicing estimate.
\item Choose the lower frequency exponent $b$ and $\nu$, then the analytic parameters
of Sections~\ref{sec:7} and~\ref{sec:8}, including those in Section~\ref{sec:7} that
depend on $b$. The two applications of Section~\ref{sec:4} may use different block
parameters and cap exponents. Both trees have depth $O(\log D)$. All the cap exponents
have a fixed positive minimum. Take $b_*>0$ smaller than half this minimum. Ren's
projection estimate requires $k$ sufficiently small, whereas $g$ can be any fixed
positive number.
\item Choose $k$ much smaller than $b_*,\alpha\sigma,c_0$ and all the thresholds for the
directional selection. Require also that $k/(1-k)$ lie in the admissible range for
the analytic selection and that both powers in \eqref{eq:16} be strictly negative.
Then choose $e$ with $Ce\ll k\sigma$ and finally $g\ll e$. Both powers in the estimate
for hyperplane bands in Section~\ref{sec:12} are then strictly negative.
\end{enumerate}

\head{A common gain}
Take $k<1/5$. Choose $C_{\rm v}$ large enough to dominate all the fixed exponents of $G$
in Section~\ref{sec:12} and to ensure that $hG^{C_{\rm v}}=o(1)$ implies every smallness
condition used there. These exponents depend only on the dimension and the fixed orders
of differentiation. Choosing $e,g$ in the preceding order, we can arrange that
$hG^{C_{\rm v}}=o(1)$ and
$$
\chi=\min\left\{
\begin{array}{c}
\alpha\sigma/2-(5+\beta)k,\ \sigma-7k-(1-k)\eps_s,\ b_*,\\
(3-\beta)e-2g,\ k\sigma-C_{\rm v}e-2g
\end{array}\right\}>0.
$$
Here the minimum is over the five displayed numbers. Dyadic rounding changes only the
implicit constants.

\head{The coarser problems}
At each node we obtain in advance the assignments for four families of problems.
The first consists of all coarser dyadic levels $l\ge D^\theta\rho$ and the level
$\rho$. The second uses angular rescaling at width $u\sim G^{-1}$ for the degenerate
bands. The third uses the angular rescalings at the widths $u=d/\rho$ in the velocity
averaging argument. The fourth consists of the rescalings for the fixed caps and initial
boxes at all possible widths $u\le\cL D^{-b_*}$ of excluded caps.

At each width it suffices to use grids of bounded overlap, independent of the hyperplanes
and caps to be chosen later. Each original label enters a bounded number of problems at
each width. We take the union of all the resulting assignments before selecting directions
and assigning strips at the current node. If an excluded cap is outside the prescribed
grid, we cover it by a bounded number of grid caps. In returning to
the original parameters in the velocity averaging argument we already subdivided the
groups of diameter $G^Cu$ using grid caps, so no further induction is required for them.
Each label carries its prescribed unavailable strips into every coarser problem, and
nonnegativity preserves all the estimates for those problems after taking the union.

\head{Termination and margins}
For the four families above, the ratio of the new inverse scale to the current $D$ is
at most $D^{-k},CD^{-e},D^{-k},\cL D^{-b_*}$, respectively. Take
$0<\chi_0<\min(k,e,b_*)/2$ and fix $0<\lambda_*<1$ such that
$\sigma+\lambda_*(1+\beta)<\eps$. When $D>D_0^{\lambda_*}$, every fixed power of
$1+\log D_0$ is absorbed by any fixed positive power of $D$ for large $D_0$.
Thus each new inverse scale is at most $D^{1-\chi_0}$. Stop at $D\le D_0^{\lambda_*}$.
The number of nonterminal nodes along a path is therefore at most
$1+\lceil\log\lambda_*/\log(1-\chi_0)\rceil$. At each node a label enters only a
polylogarithmic number of coarser problems, so the total number of strips assigned to
that label throughout the tree is still bounded by a fixed power of $1+\log D_0$.

At a terminal node we may count the whole time domain for each original strip index.
Each label meets at most $CD$ cubes per index. Using $M_Q\le W_*\lesssim1$ gives
$$
\sum_Q M_Q^2\le W_*\sum_Q M_Q\lesssim JDW_*
\le B D^{-\beta} W_*,
\quad B=C'JD_0^{\lambda_*(1+\beta)},
$$
where $C'$ is a sufficiently large uniform constant. We delete no further strips at
terminal nodes.

At depth $r$ of the geometric induction use the time margin $C(r+1)D_0^{-\lambda_*/2}$.
At a nonterminal node the shift from a fine cube to its $\rho$-parent and the time
interval used for counting in Section~\ref{subsec:parameter-boxes} together contribute
a displacement of $O(\rho)=O(D_0^{-(1-k)\lambda_*})$. If the next node is nonterminal,
the additional displacement to its cube centers is at most $O(D_0^{-\lambda_*})$.
The sum is $o(D_0^{-\lambda_*/2})$. Thus when we use the induction hypothesis at the
different ancestor levels in Section~\ref{sec:10}, either the ancestor center lies within
the new margin or the problem at that level is already terminal.

All angular rescalings preserve time. By \cite[Proposition~2.2 and the discussion of
margins following Lemma~2.3]{W}, each shift of the base point in the original chart is
$O(R/\lambda)$. Angular rescaling preserves $R/\lambda$, and coarsening does not increase
it. The total displacement over the bounded number of generations is $o(1)$.
For nontrivial angular rescalings we take dyadic $u\le1/2$ or the corresponding smaller
widths. In the original coordinates the successive shifts of the slope center are
bounded by a constant times the reciprocals of the cumulative angular rescaling factors.
Their sum is bounded by a fixed multiple of the reciprocal of the initial factor.
We may therefore reserve all the required position and slope margins in the initial chart.

\head{Number of strips and conclusion of the induction}
Choose $C_J\ge1$ to dominate all the fixed exponents of $J$ in the relative estimates
and let $J=\lceil D_0^\eta\rceil$, where
$$
\begin{aligned}
0<\eta&<\min\{\lambda_*/2,\ (1-k)\lambda_* a_*b/8,\ \lambda_*\chi/(2C_J)\},\\
\sigma+\lambda_*(1+\beta)+\eta&<\eps.
\end{aligned}
$$
Every sufficiently small fixed $\eta>0$ is admissible. At every nonterminal node we
have $D'=D^{1-k}\ge D_0^{(1-k)\lambda_*}$, whence $J\le (D')^{a_*b/8}$, $J\le D$
and $JD_0^{-\lambda_*/2}=o(1)$. Cube centers whose strip indices differ by at least
two remain separated in time by $\gtrsim1/J$ even after allowing for the current
margin. Thus the hypotheses of \eqref{eq:13} hold uniformly in every application of
the sparse estimate.

Starting at the terminal nodes, combine the mass outside the excluded directions from
Section~\ref{sec:11}, the cap contribution from Section~\ref{subsec:two-coverings} and
the contribution of the hyperplane bands. The square of a sum of three nonnegative
numbers is at most three times the sum of their squares. Hence at the current node
$$
\sum_Q M_Q^2\lesssim \cL J^{C_J}D^{-\chi}B\delta^\beta W_*
\le B\delta^\beta W_*.
$$
The last inequality follows from $J^{C_J}D^{-\chi}\lesssim D^{-\chi/2}$ and the
uniform lower bound on $D$ at nonterminal nodes, for $D_0$ sufficiently large.
Here $M_Q$ includes every direction after the strip assignment. At the root we have
$$
B\delta_0^\beta\lesssim
D_0^{-2+\sigma+\lambda_*(1+\beta)+\eta}\le\delta_0^{2-\eps}.
$$
This proves \eqref{eq:2}.

\section{From the square sum to local smoothing}\label{sec:14}
We now use the local estimates from Sections~2--4 of \cite{W}. We give the argument
for the ball estimate in dimension four to specify exactly where the dimension enters.
The geometric induction is complete. In the induction on the radius we use
$$
p=\frac{14}{5},\quad q=\frac{10}{3},\quad k_{\rm lin}=4,\quad
a_p=p/2-1=\frac25,\quad A_0=3a_p=\frac65 .
$$
Until the passage back to the manifold, $z$ denotes physical space-time coordinates
and $B_R=B(0,R)$. Define
$$
\begin{aligned}
\Phi_y(z,\xi)&=\varphi_\lambda(z,\xi)-\varphi_\lambda(y,\xi),
& D_{z,y}(\xi)&=\partial_\xi\Phi_y(z,\xi),\\
U_y f(z)&=\int e^{i\Phi_y(z,\xi)} f(\xi)\,d\xi,
& U&=U_0 .
\end{aligned}
$$
Write $\Sigma^{\rm ph}_z=\partial_z\varphi_\lambda(z,\cdot)$,
$G_z^{\rm ph}=G_{z/R}$ and $g_z^{\rm ph}=g_{z/R}$. We use an output multiplier
$b_{\rm out}=b_r(\xi_4)b_a(\xi'/\xi_4)$ with smooth, compactly supported factors
taking values in $[0,1]$. We take $b_r=1$ on an open interval in the positive
half-line and $b_a=1$ near the origin. Choose frequency patches
$\supp b_{\rm out}\Subset P_{\rm data}\Subset P_{\rm win}$ with the closure
of $P_{\rm win}$ still in the enlarged phase chart.

\subsection{Thin wave packets and the ball estimate}\label{thin}
On the positive annulus take a slope grid of spacing comparable to $R^{-1/2}$.
For each grid point $\omega_\theta$ use a real window $\psi_\theta$ supported
in the interior of a box of fixed size in the coordinates
$(\sqrt R(\xi'-\omega_\theta\xi_4),\xi_4)$. The windows have uniform smooth bounds
in these coordinates. Divide the translated bumps by the square root of their sum
of squares and multiply by an outer cutoff so that $\sum_\theta\psi_\theta^2\le1$,
with equality on $P_{\rm data}$. Write $B_\theta$ for the box in the original
frequency coordinates and let $v_T$ range over its dual lattice, including $2\pi$.
For $T=(\theta,v_T)$ write $\omega_T=\omega_\theta$, $\xi_T=\widehat\omega_T$ and set
$$
\begin{aligned}
a_T^{\rm fr}(\xi)&=|B_\theta|^{-1/2}\psi_\theta(\xi)e^{-iv_T\cdot\xi},
\quad c_T=\langle f,a_T^{\rm fr}\rangle,\quad e_T=|c_T|^2,\\
d_T(z)&=R^{-1/2}|(D_{z,0}(\xi_T)-v_T)'|
+|\xi_T\cdot(D_{z,0}(\xi_T)-v_T)|.
\end{aligned}
$$
By Parseval, analysis and synthesis are contractions and synthesis after
analysis is the identity in $L^2$ on the data patch. The modulation lattice
has fixed mesh in $(v_T'/\sqrt R,\widehat\omega_T\cdot v_T)$.

\begin{lemma}[Local energy and packet tails]\label{lin:packet}
Let $F$ be supported in the fixed frequency patch and let $m$ have uniform
smooth bounds in the thin window coordinates. Then
$$
\begin{aligned}
\int_{|x|\le CR}|UF(x,t)|^2\,dx&\lesssim\|F\|_2^2 &&(|t|\le CR),\\
|U(ma_T^{\rm fr})(z)|&\lesssim_N R^{-3/4}(1+d_T(z))^{-N} &&(|z|\le CR).
\end{aligned}
$$
\end{lemma}
\begin{proof}
For the first estimate insert a smooth spatial cutoff and expand the square.
By the mixed derivative estimate of Section~\ref{sec:2}, the spatial gradient
of the phase difference at two frequencies $\xi,\widetilde\xi\in\R^4$ has
length at least $c|\xi-\widetilde\xi|$.
On rescaling to the unit ball its positive order derivatives are bounded by
$C_jR|\xi-\widetilde\xi|$. Integration by parts bounds the kernel by
$C_NR^4(1+R|\xi-\widetilde\xi|)^{-N}$. Schur's test with $N>4$ gives the result.

For the second estimate subtract the linear part of the phase at the central ray.
By homogeneity the remainder contains two transverse increments of size $O(R^{-1/2})$.
The angular Hessian and its required frequency derivatives are $O(R)$.
Thus the remainder has bounded derivatives in the thin window coordinates,
in which the linear phase has gradient of length comparable to $d_T(z)$.
Fourier decay and $|B_\theta|^{1/2}\sim R^{-3/4}$ prove the estimate.
\end{proof}

Following \cite[(2.10)]{W}, define
$$
W_R(f)^2=\sup_{\alpha,v,\,R^{-1/2}\le s\le1}\frac1{R^4s^5}
\sum_{\substack{|\omega_T-\alpha|\le s,\ |(v_T-v)'|\le Rs\\
|\widehat\alpha\cdot(v_T-v)|\le Rs^2}}e_T .
$$
\begin{proposition}[Ball estimate in dimension four]\label{ball}
For every $\epsilon,\eps_0>0$, every reachable chart of Section~\ref{sec:2},
$1\le R\le\lambda^{1/(1+\eps_0)}$ and every $f\in L^2$ supported in the data patch,
\begin{equation}
\int_{B_R}|U(b_{\rm out} f)|^p
\le C_{\rm lin} R^{A_0+p\epsilon}\|f\|_2^2 W_R(f)^{p-2}.
\tag{14.1}\label{lin:goal}
\end{equation}
\end{proposition}

We prove this four-dimensional version of \cite[(2.11)]{W} by induction on dyadic
ranges of the radius. If $W_R(f)=0$, all the coefficients vanish. Otherwise we
normalize $W_R(f)=1$ by homogeneity. The smallest aperture gives $|c_T|\le R^{3/4}$.
A bounded number of tests at aperture one cover $|v_T|\le C_0R$. With
$B_0^{\rm lin}=500$ keep the active labels
$$
\cT=\{T: |v_T|\le C_0R,\ |c_T|\ge R^{-B_0^{\rm lin}}\},
\quad E_*=\sum_{T\in\cT}e_T\le\|f\|_2^2,\quad E_*\lesssim R^4 .
$$
Choose $C_0$ larger than the constants in the phase gradient bounds.
In this position range there are $O(R^4)$ labels including the slopes, so
the smaller coefficients contribute $O(R^{4-B_0^{\rm lin}})$ pointwise.
For $|v_T|\sim 2^j C_0R$ beyond this range, $d_T\gtrsim 2^j\sqrt R$ and
there are at most $C2^{4j}R^4$ labels. Lemma~\ref{lin:packet} gives a total
of $\rd(R)$. The integrals of the $p$th powers of both errors are admissible
since $1=W_R(f)\le\|f\|_2$.

For bounded radii, the same summation and the individual coefficient bound
give a uniform pointwise estimate. This starts the induction. Assume now that
$R$ is large and \eqref{lin:goal} holds at every $1\le S\le R/2$. If $\cT$ is
empty we are done. For $\mathcal I\subset\cT$ write
$$
f_{\mathcal I}=\sum_{T\in\mathcal I}c_Ta_T^{\rm fr},
\quad e(\mathcal I)=\sum_{T\in\mathcal I}e_T.
$$

\subsection{Transfer of density and the short-time estimate}\label{time}
Let $K=R^{\kappa_{\rm lin}}$, $0<\kappa_{\rm lin}<1/1000$ and
$J=\lceil R^{\eta_{\W}}\rceil$, $0<\eta_{\W}<1/100$.
Here $I_i$ are the physical time strips of length $R/J$.
Choose a smooth partition $\sum_\tau m_\tau=1$ on $\supp b_a$ with $0\le m_\tau\le1$.
The caps have radius $c/K$, centers separated by at least a fixed multiple of
$K^{-1}$ and cutoff derivatives of order $j$ bounded by $C_jK^j$.
Choose $c$ so that $b_a=1$ on $|\omega|\le2c$. We also write $m_\tau(\xi)$
for $m_\tau(\xi'/\xi_4)$. The family $\mathcal I(\tau)$ of labels in $\mathcal I$
whose windows meet $\supp m_\tau$ satisfies
$\sum_\tau e(\mathcal I(\tau))\lesssim e(\mathcal I)$ by bounded overlap.
In thin window coordinates the slope is $\omega_T+u/(\xi_4\sqrt R)$.
Thus $b_{\rm out}m_\tau$ satisfies the multiplier hypothesis of Lemma~\ref{lin:packet}.

\begin{lemma}[Transfer of density]\label{transfer}
For angular rescaling take $B=K$, $J_0=1$, $\omega$ the center of $\tau$ and
$m=b_a m_\tau$. For time subdivision take $B=1$, $J_0=J/2$, $\omega=0$ and $m=1$.
Let
$$
M\xi=(B^{-1}\xi'+\omega\xi_4,\xi_4),\quad R'=R/B^2,\quad S=R'/J_0.
$$
For $|z_c|\lesssim R$ set $\Psi(\xi)=\varphi_\lambda(z_c,M\xi)$.
Choose a smooth cutoff $0\le\chi\le1$ supported in the interior of the data patch,
equal to one on $\supp b_{\rm out}$, and define
$$
G_c(\xi)=B^{-3}\chi(\xi)m(M\xi)e^{i\Psi(\xi)} f_{\mathcal I}(M\xi).
$$
For every fixed $\delta_1>0$,
$$
\|G_c\|_2^2\le B^{-3}e(\mathcal I),\quad
W_S(G_c)^2\lesssim_{\delta_1}R^{C\delta_1}J_0^3 .
$$
\end{lemma}
\begin{proof}
We give the density calculation of \cite[Lemma~3.1]{W} for these partial sums.
The first bound follows by substitution and the synthesis inequality.
Angular rescaling preserves the radial coordinate and takes the cap into the region
where the slope has length at most $c$. Hence
$$
b_{\rm out}(\xi)\chi(\xi)m(M\xi)=b_{\rm out}(M\xi)m_\tau(M\xi).
$$
For time subdivision we only need $b_{\rm out}\chi=b_{\rm out}$.

Let $\rho_T=B(\omega_T-\omega)$. After subtraction of the linear part at the
central direction, the integral remainder in $\Psi$ has two factors of $B^{-1}$.
Its derivatives of any fixed order are $O_j(R')$. For $|\rho-\alpha|\le h$,
the difference $\nabla\Psi(\widehat\rho)-\nabla\Psi(\widehat\alpha)$ is therefore
$O(R'h)$ and its pairing with $\widehat\alpha$ is $O(R'h^2)$, by homogeneity.
Consider the matrix entry from $T$ to a label $V$ in the new frame.
The entry vanishes for disjoint windows. Write
$b=M^\top v_T-v_V-\nabla\Psi(\widehat\rho_T)$. Up to entries of size $\rd(R)$
we may impose
$$
|\rho_T-\omega_V|\lesssim S^{-1/2},\quad
|b'|/\sqrt{R'}+|\widehat\rho_T\cdot b|\le R^{\delta_1}.
$$
Indeed, write $\xi=(\rho_T s+u/\sqrt{R'},s)$ on the transformed old window.
The new transverse variable is $\sqrt{S/R'}u+\sqrt S(\rho_T-\omega_V)s$.
The multipliers and the nonlinear part of the phase have bounded derivatives
in $(u,s)$, so repeated integration by parts gives the assertion.

Fix a test of aperture $r\ge S^{-1/2}$ for $W_S$. The relevant $\rho_T$ lie in
a cap of radius $O(r)$. Cover it by $O(J_0^{3/2})$ caps of radius $h=r/\sqrt{J_0}$.
Take the center $\alpha$ of each nonempty cap at a participating slope and enlarge
the radius by a fixed factor so that $\Psi$ is evaluated inside its chart.
Translate the test box by $\nabla\Psi(\widehat\alpha)$. The error in reorienting
its short coordinate is at most $CSr^2$. Since
$$
Sr\le R'h,\quad Sr^2=R'h^2,\quad \sqrt{R'}\le R'h,\quad
1+h\sqrt{R'}\le 2R'h^2,
$$
the positions $M^\top v_T$ in this cap have transverse and short widths at most
$CR^{\delta_1}R'h$ and $CR^{\delta_1}R'h^2$, respectively.
Using $\widehat\alpha\cdot M^\top v=(\omega+\alpha/B,1)\cdot v$,
we cover the inverse image by $O(R^{C\delta_1})$ original tests at aperture
$h/B\ge R^{-1/2}$ per cap.

Apply the synthesis and analysis contractions once to the union of all relevant
old columns and the rows of the test. There are polynomially many such rows
and active columns, uniformly in the translate, so the discarded entries
contribute $\rd(R)$. The required factor is
$$
B^{-3}J_0^{3/2}\frac{R^4(h/B)^5}{S^4r^5}=J_0^3.
$$
This argument uses the coefficients of the original input throughout.
\end{proof}

\begin{lemma}[Short time intervals]\label{short}
For arbitrary families $\mathcal I_i\subset\cT$ on the strips,
$$
\sum_i\int_{B_R\cap\{t\in I_i\}}|U(b_{\rm out}f_{\mathcal I_i})|^p
\lesssim C_{\rm lin} R^{A_0+p\epsilon+C\delta_1}J^{-p\epsilon}\sum_i e(\mathcal I_i).
$$
\end{lemma}
\begin{proof}
At the midpoint of each strip take a spatial grid of mesh $R/J$.
Balls of radius $S=2R/J\le R/2$ centered on this grid cover the strip in $B_R$.
At a center $z_c$ retain the labels with $|v_T-D_{z_c,0}(\xi_T)|\le CS$.
For each label the mixed derivative bound confines these centers to a set of
diameter $O(S)$, so each strip uses the label a bounded number of times.
The remaining labels have $d_T\gtrsim S/\sqrt R$ throughout the ball.
Since $S/\sqrt R\gtrsim R^{1/4}$, Lemma~\ref{lin:packet} and Cauchy--Schwarz
give an error of $\rd(R)e(\mathcal I_i)^{1/2}$.

Recenter the retained sum and apply Lemma~\ref{transfer} and the induction
hypothesis. For $B=1$ and $\omega=0$ the expansion in Section~\ref{sec:2}
gives the position itself as the frequency gradient at the central slope.
Thus the change of coordinates is a translation, and $\lambda\ge S^{1+\eps_0}$.
We have
$$
S^{A_0+p\epsilon}(J/2)^{3a_p}=R^{A_0+p\epsilon}(J/2)^{-p\epsilon}.
$$
Summing the retained energies over centers and strips proves the estimate.
The errors are absorbed using $e(\mathcal I_i)^{a_p}\lesssim R^{4a_p}$.
\end{proof}

\subsection{Decoupling on a small ball and the narrow contribution}\label{narrowsetup}
\begin{lemma}[Decoupling on a small ball]\label{dec}
Let $\lambda'$ be the parameter of a reachable chart. For $2\le H\le R$,
let $B$ be a ball of radius $H^2$ and let $B^+$ be the concentric ball of
radius $H^2 R^{\omega_0}$, with $\omega_0>0$ fixed. Suppose $B^+$ lies in the
chart and $H^4R^{2\omega_0}/\lambda'\le R^{-\omega_0}$. Let
$F_\theta=U_y f_\theta$ with $f_\theta\in L^1$ supported on caps of radius
$O(H^{-1})$ in a fixed annulus, with centers separated by at least $c/H$.
Write $w_B(z)=(1+|z-z_B|/H^2)^{-M_0}$, $M_0>5$. For $2\le r\le10/3$
and $\zeta>0$,
$$
\int_B\left|\sum_\theta F_\theta\right|^r
\lesssim_\zeta H^\zeta
\left(\sum_\theta\|F_\theta\|_{L^r(B^+,w_B)}^2\right)^{r/2}
+\rd(R)\left(\sum_\theta\|f_\theta\|_1\right)^r .
$$
\end{lemma}
\begin{proof}
As in \cite[Lemma~3.3]{W}, write $u=z-z_B$ and expand the phase as the
sum of its value at $z_B$, the linear term $u\cdot\Sigma^{\rm ph}_{z_B}(\xi)$
and an error $E$. On $B^+$ we have $|E|\lesssim R^{-\omega_0}$, and the remainder
after Taylor expansion of the phase through degree $l$ is bounded by
$$
C_l(H^2R^{\omega_0})^2(\lambda')^{-1}(H^2 R^{\omega_0}/\lambda')^{l-1}.
$$
Expanding first the phase and then the exponential, we can replace $e^{iE}$
on $B^+$ by a polynomial in $u$ of fixed degree with error $O(R^{-m})$
for any prescribed $m$. Multiply by $\psi(u/H^2)$, where $\psi$ is a band-limited
Schwartz function bounded away from zero in modulus on the unit ball.
Call the resulting function $G_\theta$. Outside $B^+$ its $L^r$ norm is
$\rd(R)\|f_\theta\|_1$, since $\psi$ decreases rapidly and the polynomial has
bounded coefficients.

The powers of $u$ only differentiate the Fourier transform of the window.
Thus $\widehat G_\theta$ lies in an $O(H^{-2})$ neighborhood of a sector of the
frozen cone. After a uniformly invertible linear normalization, each such sector
meets a bounded number of standard sectors and conversely, by the bi-Lipschitz
slope parametrization. Let $P_\sigma$ be the standard sector projections.
In a patch with positive radial coordinate, a slope interval
$a\le\xi_j/\xi_{\rm rad}<b$ is the intersection of two linear half-spaces.
Each half-space projection is a linear combination of the identity and a
directional Hilbert transform. Rotation, Fubini and the one-dimensional
$L^r$ theorem give uniform bounds for $1<r<\infty$. Since the support is
already in the cone neighborhood, these angular cuts suffice. For a smooth
partition the symbols have uniformly bounded derivatives after scaling the
radial, angular and normal dimensions by their respective lengths
$1,H^{-1},H^{-2}$. The convolution kernels then have bounded $L^1$ norms.
In either case,
$$
\sum_\sigma\left\|P_\sigma\sum_\theta G_\theta\right\|_r^2
\lesssim\sum_\sigma\sum_{\theta:\,\sigma\cap\supp\widehat G_\theta\ne\varnothing}
\|G_\theta\|_r^2\lesssim\sum_\theta\|G_\theta\|_r^2,
$$
using enlarged sectors for the smooth projections.
Bourgain and Demeter's cone decoupling theorem \cite[Theorem~1.2]{BD}
in dimension five allows a loss $H^{\zeta/r}$ in norm up to
$r=2\cdot5/(5-2)=10/3$. The Jacobian of the normalization is common to both sides.
Use $|\psi(u/H^2)|^r\lesssim w_B$ and take $m$ large to absorb the
approximation error, including the volume of $B^+$.
\end{proof}

Take a maximal $K^2/4$-separated set of centers in $B_R$.
Partition $B_R$ by the nearest center, breaking ties in a fixed order,
and intersect this measurable partition with the time strips.
Keep only cells $C$ of positive measure. Let $B_C$ be the entire ball of radius
$K^2$ at the corresponding center. These balls have bounded overlap, and each
meets at most two strips. Fix $g_i=f_{\mathcal I_i}$ on strip $i$ and write
$F_{i,\tau}=U(b_{\rm out}m_\tau g_i)$. On each cell choose at most a fixed
number of three-dimensional linear subspaces of $\R^5$. A cap $\tau$ is
narrow on $C$ if $g^{\rm ph}_{z_{B_C}}(\omega)$ is within $K^{-2}$ of one of
these subspaces for some $\omega\in\supp m_\tau$. Denote the narrow caps
by $\mathcal N_C$. By the triangle inequality, the sum of the integrals
of $|U(b_{\rm out}g_i)|^p$ over the corresponding portions of $B_R$ is bounded
by a constant times
$$
K^{3p}\sum_C\max_{\tau\notin\mathcal N_C}\int_{B_C}|F_{i(C),\tau}|^p
+\sum_C\int_{B_C}\left|\sum_{\tau\in\mathcal N_C}F_{i(C),\tau}\right|^p .
$$
Here the maximum over the empty set is zero. Throughout each full ball we use
the input belonging to the strip of its cell.

\begin{lemma}[Narrow contribution]\label{narrow}
For any such choice of subspaces and every $\zeta>0$, the second term is at most
$$
C C_{\rm lin} R^{A_0+p\epsilon+C\delta_1} K^{\zeta-2p\epsilon}
\sum_i e(\mathcal I_i).
$$
\end{lemma}
\begin{proof}
Normalize the cone of normals and take the section at time one.
If $(v,1)$, $|v|=1$, is within $O(K^{-2})$ of a transformed subspace, its
projection has time component bounded away from zero. Dividing by this
component gives a point $w+u$ in an affine two-plane, within $O(K^{-2})$
of $v$. Take $w$ perpendicular to the direction space of the plane.
Then $\left||u|^2-(1-|w|^2)\right|\lesssim K^{-2}$.
If $1-|w|^2\lesssim K^{-2}$, a bounded number of balls of radius $O(K^{-1})$
suffices. Otherwise the annulus has bounded radius and thickness $O(K^{-1})$,
so $O(K)$ balls suffice. The bi-Lipschitz parametrization, cap diameters and
center separation give $\#\mathcal N_C\lesssim K$.

Apply Lemma~\ref{dec} with $H=K$, $\omega_0=1/100$ and $r=p$.
Since $\kappa_{\rm lin}<1/1000$ and $\lambda\ge R^{1+\eps_0}$, the freezing
condition holds and the enlarged balls lie in $2B_R$. H\"older's inequality
over the caps costs $K^{a_p}$. For each strip, sum first over the balls.
Since $\sum_Bw_B\lesssim1$, it suffices to estimate
$$
K^{\zeta+a_p}\sum_{i,\tau}\int_{2B_R}|F_{i,\tau}|^p .
$$
The errors are admissible by $\|b_{\rm out}m_\tau g_i\|_1\lesssim e(\mathcal I_i)^{1/2}$
and the polynomial bound on the number of balls.

Fix $i,\tau$ and use the angular rescaling of Lemma~\ref{transfer} with
$S=R/K^2$. The coordinates $Y_x=M^\top D_{z,0}(\widehat\omega)$ and $Y_t=t/K^2$
have inverse Jacobian comparable to $K^5$. On the cap the Taylor remainder
estimate in that lemma gives $\partial_\xi[\varphi_\lambda(z,M\xi)]=Y_x+O(S)$.
Group $\mathcal I_i(\tau)$ according to the cubes of side $S$ containing
$M^\top v_T$. For cubes at distance greater than $CS$ from $Y_x$, the longest
side of a transformed thin packet is $O(\sqrt S)$. Integration by parts in
the window coordinates as in Lemma~\ref{transfer} bounds the sum of the
corresponding outputs by $\rd(R)e(\mathcal I_i)^{1/2}$.

Only a bounded number of nearby cubes contribute at a point. For any given
cube the relevant region in $Y$ has diameter $O(S)$ and admits a cover by
a bounded number of balls of radius $S$ with centers in the actual image.
Choose $z_c$ to be the preimage of each center. Recentering changes the
spatial coordinates by a translation, and $\lambda/K^2\ge S^{1+\eps_0}$.
Apply induction, use Lemma~\ref{transfer} and sum the energies over the cubes to obtain
$$
\int_{2B_R}|F_{i,\tau}|^p
\lesssim C_{\rm lin} R^{C\delta_1} K^5K^{-3}S^{A_0+p\epsilon}e(\mathcal I_i(\tau))
+\rd(R)e(\mathcal I_i)^{p/2}.
$$
Sum over $i,\tau$ and use $a_p+2-2A_0=0$.
\end{proof}

\subsection{The assignment to strips and the transverse covering}\label{transverse}
Fix $\epsilon_g>0$ and require $0<\eta=2\eta_{\W}<\eta_*(2\epsilon_g)$ in
Proposition~\ref{core}, where $2\epsilon_g$ is the prescribed loss.
Then $D_0^\eta=R^{\eta_{\W}}$, so the normalized strips agree with those
of the proposition. For the active labels, $b_T=v_T/R$ and $a_T=e_T/R^4$
satisfy \eqref{eq:4} by $W_R(f)=1$. Let $\mathcal A_i$ consist of the labels
assigned to strip $i$ by that proposition and set $\mathcal I_i=\cT\setminus\mathcal A_i$.
Since $\sum_i e(\mathcal A_i)\le\cL E_*$, we may use Lemma~\ref{short}
for the assigned inputs.

For the remaining families $\mathcal I_i$ use the cells and full balls defined
in Section~\ref{narrowsetup}. Assign each ball to the coarse cube $Q$ of side
$\sqrt R$ containing its center, retaining the strip index. Write
$w_T=R^{-3/2}e_T$ and let $\widetilde M_Q$ be the mass with weights $w_T$ of
the remaining rays in all directions meeting $Q$ with the original incidence constant.
With this choice of assignments, \eqref{eq:2} gives
\begin{equation}
\sum_Q\widetilde M_Q^2
\lesssim_{\epsilon_g} R^{3/2+\epsilon_g}\sum_Tw_T=R^{\epsilon_g}E_* .
\tag{19}\label{eq:19}
\end{equation}
Indeed, $\widetilde M_Q=R^{5/2}M_{Q,i}$, giving $R^5R^{-1+\epsilon_g}R^{-4}$
after squaring and summing. Even when a ball crosses the boundary of its strip,
the normalized center time of its cube is within $C(R^{-1/2}+K^2/R)$ of that strip,
well inside the root margin.

Fix $0<\nu_1<1/100$. Enlarge the coarse incidence test to
$|x_T(t_Q)-x_Q|\le CR^{1/2+6\nu_1}$, using physical units for the rays,
and denote the new mass by $\widetilde M_Q^+$. A fixed neighborhood of the unit
ball in the normalized observation region accommodates all the shifts of size
$O(R^{-1/2+6\nu_1})$ used here. The enlarged test is covered by the original
tests on $O(R^{24\nu_1})$ neighboring cubes at the same time. Each such cube
is used at most this many times, so Cauchy--Schwarz and \eqref{eq:19} give
$$
\sum_Q(\widetilde M_Q^+)^2\lesssim R^{48\nu_1+\epsilon_g}E_* .
$$
Call $T$ incident to a cell $C$ if $d_T(z)\le R^{5\nu_1}$ at some $z\in 2B_C$.
By the mixed rank condition, the speed bound and $K^2\ll\sqrt R$, every such
label satisfies the enlarged coarse test.

Let $\mathscr D$ consist of balls of radius $C_1/K$ centered on a fixed
$K^{-1}$-net of slopes. Take $C_1$ large compared with the mesh and cap width
constants. Choose $D_Q\in\mathscr D$ maximizing the weight of coarsely incident
labels in that ball. For each cell $C$ assigned to $Q$, let
$$
\mathcal U_C=\{T\in\mathcal I_i:T\text{ is incident to }C,\ \omega_T\notin D_Q\}
$$
and choose
$$
D_C\in\mathop{\rm argmax}_{D\in\mathscr D}
\sum_{\substack{T\in\mathcal U_C\\ \omega_T\in D}}w_T,\quad
\mu_C=\sum_{\substack{T\in\mathcal U_C\\ \omega_T\notin D_C}}w_T .
$$
The candidates may intersect $D_Q$. For every $D\in\mathscr D$,
$\sum_{T\in\mathcal U_C:\omega_T\notin D}w_T\ge\mu_C$.
Both choices leave $g_i$ unchanged.

A cap is admissible on $C$ if its entire support avoids the
$C_2R^{-1/2}$-neighborhoods of both balls, where $C_2$ exceeds the angular
width constant of the thin windows. Only a bounded number of caps fail this
test. For each of them choose a three-plane through one of its directions
to make the cap narrow. For an admissible cap $\tau$, the incident labels
in $\mathcal I_i(\tau)$ have total weight at most $\mu_C$.
Replace $D_C$ by the ball centered at the net point nearest the center of $\tau$.
The preceding inequality gives incident labels outside $D_Q$ of total weight
at least $\mu_C$ and at distance $\gtrsim K^{-1}$ from the entire cap.
We call these the covering labels. Their union over the cells of $Q$ has
weight at most $\widetilde M_Q^+$.

If $\mu_C=0$, only packet tails contribute on admissible caps.
Group the other cells by $\mu\le\mu_C<2\mu$ with $\mu$ dyadic.
The bounds $R^{-2B_0^{\rm lin}-3/2}\le w_T\le1$ give $O(\log R)$ nonempty groups.
Fix $i,\mu,\tau$. Write $Y$ for the union of the full balls on this strip
in this group on which $\tau$ is admissible, and set $F_\tau=F_{i,\tau}$.
In a nonempty group the polynomial lower bounds on $E_*$ and $\mu$
absorb all rapidly decreasing errors below.

\begin{lemma}[Transverse slabs]\label{slab}
For the set $Y$ and function $F_\tau$ just defined,
$$
\mu\int_Y |F_\tau|^2\lesssim K^{30} R^{3/2+53\nu_1+\epsilon_g} E_* .
$$
\end{lemma}
\begin{proof}
In $Q$ restrict the input to the coarsely incident subfamily $\mathcal I_Q$
of $\mathcal I_i(\tau)$ and denote the resulting output by $F_Q$.
On the balls assigned to $Q$ the error consists of packet tails, and
$E_Q=e(\mathcal I_Q)\le R^{3/2}\widetilde M_Q^+$.
For a covering label $T$, Euler's identity writes the short coordinate as
$\varphi_\lambda(z,\xi_T)-\xi_T\cdot v_T$. Linearization about $z_Q$ on $2Q$
costs $O(R/\lambda)$, and passage from an incidence point to the whole ball
costs $O(K^2)$. Thus all balls covered by this label in $Q$ lie in $2Q$
and in a single slab $\Pi$ of thickness $O(K^2+R^{5\nu_1})$ with normal
$\Sigma^{\rm ph}_{z_Q}(\xi_T)$.

Let $\pi$ be the orthogonal projection onto the subspace parallel to the slab.
By angular separation and the quadratic pairing in Section~\ref{sec:2},
the unit normal of the frequency surface over $\tau$ has scalar product of
modulus $\gtrsim K^{-2}$ with the unit normal of $\Pi$. This modulus is the
least singular value of $\pi$ on the tangent space. By mixed rank we can
partition the frequency support into $O(K^{12})$ pieces of diameter at most
$cK^{-3}$ so that on each piece
$$
|\pi(\Sigma^{\rm ph}_{z_Q}(\xi)-\Sigma^{\rm ph}_{z_Q}(\widetilde\xi))|
\gtrsim K^{-2}|\xi-\widetilde\xi|.
$$
Indeed, the differential varies by $O(K^{-3})$ on the piece. On each parallel
section localize smoothly at radius $C\sqrt R$. The variation of the projected
gradient difference divided by $|\xi-\widetilde\xi|$ is $O(\sqrt R/\lambda)$,
which is negligible compared with $K^{-2}$. Rescale the section to unit size
and integrate by parts five times in the direction of the frozen projected
difference. Each integration costs at most $CK^4$ apart from the phase scale,
since differentiating the reciprocal of the normalized phase derivative costs
at most $CK^4$. The Gram kernel is bounded by
$$
CR^2(1+\sqrt R K^{-4}|\xi-\widetilde\xi|)^{-5}.
$$
Schur's test costs $K^{16}$, Cauchy--Schwarz over the pieces costs $K^{12}$,
and the thickness is at most $CK^2R^{5\nu_1}$. Thus
$\int_{\Pi\cap 2Q}|F_Q|^2\lesssim K^{30}R^{5\nu_1}E_Q$.
Multiply each ball integral by the weight of its covering labels and interchange
the finite sums. Bounded overlap and the bound on the weight of their union give
$$
\mu\int_Y|F_\tau|^2
\lesssim K^{30}R^{5\nu_1}\sum_Q\widetilde M_Q^+ E_Q+\rd(R).
$$
The square sum for the enlarged incidences proves the result. The only restriction
estimate used here is the local calculation of \cite[(4.12)]{W}.
\end{proof}

\subsection{Weighted decoupling for the original packets}\label{weights}
\begin{lemma}\label{weighted}
For the same $Y$ and $F_\tau$ and every $\vartheta>0$,
$$
\int_Y |F_\tau|^q\lesssim_\vartheta
R^{1+\vartheta/2+36\nu_1q/2}\mu^{2/3}E_* .
$$
\end{lemma}
\begin{proof}
We use the transfer of weights in \cite[Lemma~4.5]{W}.
Take a dyadic integer $H\in[R^{\nu_1},2R^{\nu_1})$, set $H_j=H^j$ and let
$j_*$ be the largest index with $H_j\le R^{1/2-4\nu_1}$.
Partition the initial slope region into a fixed number of small cubes and divide
each edge into $H$ equal parts at every step. Use only labels in $\mathcal I_i(\tau)$.
Write $T\prec\alpha$ if $\omega_T$ belongs to the half-open cube $\alpha$. Set
$$
F_T=U(b_{\rm out}m_\tau c_T a_T^{\rm fr}),\quad
F_\alpha=\sum_{T\prec\alpha}F_T .
$$
The child outputs sum to the parent output. Choose $B_1>2B_0^{\rm lin}+3$
and for $\alpha$ at level $j$ define
$$
w_\alpha(z)=R^{-B_1}H_j^{-3}+
\sum_{T\prec\alpha}w_T\,{\bf1}_{\{d_T(z)\le(2j_*+2-j)R^{4\nu_1}\}} .
$$
The first terms for the children add to the first term for their parent.
They bound the inverse weights by a fixed polynomial. On $Y$ the initial
threshold is less than $R^{5\nu_1}$. Admissibility and the lower bound on a
positive weight group therefore give $w_\alpha\lesssim\mu$ at level zero.

Write $\Omega_j=B(0,5R/4+jR^{1-4\nu_1})$. For a parent at level $j<j_*$
rescale at its central slope $\omega$ by $H_j$. Cover the image of $\Omega_j$
by balls $B'$ of radius $H^2$ with centers separated by a fixed multiple of
$H^2$. Let $B'^+$ be the concentric enlargement by $R^{\nu_1}$. We use the same
symbols for their inverse images in the original coordinates.
For $z,z'\in B'^+$ write $\Delta(\xi)=\varphi_\lambda(z,\xi)-\varphi_\lambda(z',\xi)$.
Then
$$
\begin{aligned}
|\partial_{\xi'}\Delta(\widehat\omega)|&\lesssim H_j H^2R^{\nu_1},
\quad |\Delta(\widehat\omega)|\lesssim H^2R^{\nu_1},\\
|z-z'|&\lesssim H_j^2H^2R^{\nu_1}\lesssim R^{1-7\nu_1}.
\end{aligned}
$$
The first two bounds follow from the spatial coordinates and homogeneity.
The time scale and the mixed rank condition give the last bound.
Thus $B'^+\subset\Omega_{j+1}\subset 2B_R$ for large $R$.
Since $|\omega_T-\omega|\lesssim H_j^{-1}$, the linear term and remainder in
the Taylor expansion of the short coordinate are bounded by
$CH_j H^2R^{\nu_1}H_j^{-1}$ and $C|z-z'|H_j^{-2}$.
For the transverse component we have
$$
|\partial_{\xi'}\Delta(\widehat\omega_T)-\partial_{\xi'}\Delta(\widehat\omega)|
\lesssim |z-z'|/H_j.
$$
Consequently,
$$
|d_T(z)-d_T(z')|\lesssim H^2R^{\nu_1}(1+H_j/\sqrt R)<R^{4\nu_1}.
$$
Every label counted in a child weight anywhere on $B'^+$ is counted in the
parent weight everywhere on $B'$. Since the child label sets are disjoint,
$$
\sum_{\alpha'\text{ child of }\alpha} b_{\alpha'}\le\inf_{B'}w_\alpha,\quad
b_{\alpha'}=\sup_{B'^+}w_{\alpha'} .
$$

In parent coordinates the child cubes have width $O(H^{-1})$ and center
separation $\gtrsim H^{-1}$. The original windows extend beyond their assigned
cubes by only $O(H_jR^{-1/2})=O(H^{-1})$ in angle.
With $\lambda'=\lambda/H_j^2$ we have
$H^4 R^{2\nu_1}/\lambda'\lesssim R^{-2\nu_1-\eps_0}$.
We may apply Lemma~\ref{dec} with $\omega_0=\nu_1$ and $r=q$.
The multiplier $m_\tau$ stays in the data, which include the frequency Jacobian.
Synthesis and compact frequency support give polynomial bounds on their $L^1$
norms. The output volume factor is comparable to $H_j^5$ on both sides.

Let $w_{B'}$ denote the pullback of the ball weight, and set
$X_{\alpha'}^q=\int_{B'^+}|F_{\alpha'}|^q w_{B'}$ and $\gamma_q=q/2-1=2/3$.
By H\"older's inequality,
$$
\left(\sum X_{\alpha'}^2\right)^{q/2}
\le\left(\sum b_{\alpha'}\right)^{\gamma_q}
\sum X_{\alpha'}^q b_{\alpha'}^{-\gamma_q}.
$$
Divide the decoupling inequality by $(\inf_{B'}w_\alpha)^{\gamma_q}$
and use $b_{\alpha'}^{-\gamma_q}\le w_{\alpha'}^{-\gamma_q}$ on $B'^+$.
For a fixed parent the ball weights have bounded sum, and each child has
just one parent. It follows that
$$
\mathcal J_j:=\sum_{\alpha\ {\rm at}\ j}
\int_{\Omega_j}|F_\alpha|^q w_\alpha^{-\gamma_q}
\lesssim_\vartheta H^\vartheta\mathcal J_{j+1}+\rd(R).
$$

At the last level $H_{j_*}\gtrsim R^{1/2-5\nu_1}$. Each cube contains
$O(R^{15\nu_1})$ original slopes, and at a given point at most
$O_{\nu_1}(R^{16\nu_1})$ lattice positions per slope contribute to the weight.
We may therefore take $N_*\lesssim R^{36\nu_1}$ as an upper bound for the
number of contributing terms. Lemma~\ref{lin:packet} controls the other terms.
Applying Cauchy--Schwarz to the contributing terms and then the weighted
H\"older inequality above gives
$$
|F_\alpha|^q w_\alpha^{-\gamma_q}\lesssim
N_*^{q/2}\sum_{T\prec\alpha}w_T^{-\gamma_q}|F_T|^q+\rd(R).
$$
We have $\|F_T\|_\infty\lesssim w_T^{1/2}$ and $\int_{2B_R}|F_T|^2\lesssim R e_T$.
Thus $w_T^{(q-2)/2}$ cancels the inverse weight and
$\mathcal J_{j_*}\lesssim R^{1+36\nu_1q/2}E_*$.
There are $O_{\nu_1}(1)$ iterations and $H^{j_*\vartheta}\le R^{\vartheta/2}$.
Since $Y\subset\Omega_0$ and there are only a bounded number of initial cubes,
the integral over $Y$ is at most $C\mu^{2/3}\mathcal J_0$.
\end{proof}

\subsection{Closing the induction on the radius}\label{close}
Apply Lemmas~\ref{slab} and~\ref{weighted} to the same cap and the same set.
With $\omega_b=\tfrac25(53\nu_1+\epsilon_g)+\tfrac35(\vartheta/2+36\nu_1q/2)$, we obtain
$$
\begin{aligned}
\int_Y|F_\tau|^{14/5}
&\le\left(\int_Y|F_\tau|^2\right)^{2/5}
\left(\int_Y|F_\tau|^{10/3}\right)^{3/5}\\
&\lesssim K^{12}R^{\omega_b}(R^{3/2}\mu^{-1}E_*)^{2/5}
(R\mu^{2/3}E_*)^{3/5}
=K^{12}R^{6/5+\omega_b}E_* .
\end{aligned}
$$
On each ball bound the broad maximum by the sum over admissible caps.
For fixed $i,\mu,\tau$ the full balls have bounded overlap. There are $O(J)$ strips,
$O(K^3)$ caps and $O(\log R)$ weight groups. Including the outer factor $K^{3p}$,
the broad term is bounded by
$$
CJ K^{15+3p}(\log R) R^{A_0+\omega_b}E_*+\rd(R).
$$
The constant here is independent of $C_{\rm lin}$.
Choose $\epsilon_g,\nu_1,\vartheta$ so that $\omega_b<p\epsilon/4$,
then choose $\kappa_{\rm lin}$ with
$$
(15+3p)\kappa_{\rm lin}<p\epsilon/4,\quad
\kappa_{\rm lin}<\min(1/1000,\eps_0/4).
$$
Take $\zeta<p\epsilon/2$ and $\eta_{\W}$ so small that $2\eta_{\W}$ is allowed
in Proposition~\ref{core} for loss $2\epsilon_g$, with
$2\kappa_{\rm lin}+\eta_{\W}<\eps_0$ and $\eta_{\W}<\kappa_{\rm lin}p\epsilon/4$.
Finally choose $\delta_1$ such that $C\delta_1<\eta_{\W}p\epsilon/4$.

Use Lemma~\ref{short} for $\mathcal A_i$ and Lemma~\ref{narrow} for $\mathcal I_i$.
Since $\sum_i e(\mathcal I_i)\lesssim J E_*$, after division by
$R^{A_0+p\epsilon}\|f\|_2^2$ the sum of the coefficients of $C_{\rm lin}$ is at most
$$
CR^{C\delta_1}\left(\cL J^{-p\epsilon}+J K^{\zeta-2p\epsilon}\right)=o(1).
$$
Choose the starting radius so that this is less than $1/2$ at all larger radii.
Then choose $C_{\rm lin}$ large enough for the bounded range and for twice the
remaining constant. Restoring homogeneity proves Proposition~\ref{ball}.

\subsection{Modulated data and the passage to the manifold}\label{return}
Return to the original phase $\Phi$ of Section~\ref{sec:2}.
In each fixed coordinate patch consider
$$
V_\Lambda u(Z)=\int e^{i\Phi(Z,\eta)}b_\Lambda(Z,\eta/\Lambda)\widehat u(\eta)\,d\eta,
$$
where the amplitudes have uniform smooth bounds on the unit annulus and the
input is supported in a fixed compact set. Use a finite partition in slope
and radius and fix the initial angular magnification $D_a$. Allowing a fixed
multiple of the dyadic frequency $\Lambda$ on each piece, we may arrange that
the support after the change $\eta=\Lambda M\xi$ lies in the interior of
$\{b_{\rm out}=1\}$. Set $\lambda=\Lambda/D_a^2$ and $R=\lambda^{1/(1+\eps_0)}$.
We may assume $R$ is large.

\begin{lemma}[Density after modulation]\label{moddens}
Let $Q$ be a phase homogeneous of degree one whose derivatives of every required
order on the enlarged frequency patch are $O_j(\Lambda)$. Let $b$ be smooth
and compactly supported in the data patch. For $u\in L^2\cap L^\infty$ and $\delta_1>0$,
$$
W_R(e^{iQ} b\widehat u)^2
\lesssim_{\delta_1} R^{4\delta_1}(1+\Lambda/R)^4\|u\|_\infty^2 .
$$
\end{lemma}
\begin{proof}
We recall the argument of \cite[Lemma~7.3]{W}. In a density test at aperture $s$,
the kernel for label $T$ in the original input variables is centered at
$v_T+\nabla Q(\xi_T)$. The gradient varies by $O(\Lambda s)$ transversely
and by $O(\Lambda s^2)$ in the short coordinate of the test, since $Q''(\xi)\xi=0$.
If the center slope is outside the enlarged chart, use a participating slope
and enlarge by a fixed factor. Thus the centers all lie in one translated box
of transverse width $C(R+\Lambda)s$ and short width $C(R+\Lambda)s^2$.
Enlarge this box by an additional factor $CR^{\delta_1}$. For the input inside
the enlarged box, Plancherel and the analysis contraction bound the sum of
squares by $CR^{4\delta_1}(R+\Lambda)^4s^5\|u\|_\infty^2$.

For the exterior input, after removing the linear phase the remaining phase
has derivatives of size $O_j(\Lambda/R)$ in thin window coordinates.
Let $w$ be displacement from the corresponding kernel center and write
$d(w)=|w'|/\sqrt R+|\xi_T\cdot w|$. Integration by parts in the window bounds
the kernel by
$$
C_mR^{-3/4}\left(1+\frac{d(w)}{1+\Lambda/R}\right)^{-m}.
$$
Since $\sqrt R\le Rs$ and $1+s\sqrt R\le 2Rs^2$, the exterior satisfies
$d(w)/(1+\Lambda/R)\gtrsim R^{\delta_1}$.
Also $1+\Lambda/R\lesssim R^{\eps_0}$. Increasing $m$ makes the exterior $L^1$
norm of the kernel smaller than any prescribed negative power of $R$.
A single test contains only polynomially many lattice points uniformly in
its translate. Dividing by $R^4s^5$ proves the lemma.
\end{proof}

Expand the transformed amplitude in a Fourier series in $\xi$ on a fixed box
whose interior contains $\supp b_{\rm out}$. The coefficient bounds
$C_l(1+|m|)^{-l}$ are uniform in $Z,\Lambda$ and summable for $l>4$.
Multiplication by $b_{\rm out}$ removes the periodic copies. Each Fourier
modulation translates the rescaled input
$$
u_{\rm raw}(v)=u(\Lambda^{-1}M^{-\top}v),\quad
\widehat u_{\rm raw}(\xi)=\Lambda^4|\det M|\widehat u(\Lambda M\xi).
$$
If $|u|\le{\bf1}_E$, the squared input norm in each term is at most $C\Lambda^4|E|$.

Cover the transformed output patch by $O((\Lambda/R)^5)$ balls of radius $R$.
At each preimage center $Z_b$ take $Q(\xi)=\Lambda\Phi(Z_b,M\xi)$
and insert a cutoff supported in the data patch and equal to one on
$\supp b_{\rm out}$. Lemma~\ref{moddens} applies uniformly to every translation.
The original output volume element is bounded by $C\Lambda^{-5}$ times the
volume element in the ball coordinates. Apply Proposition~\ref{ball} on the
balls and use the triangle inequality for the Fourier series to get
$$
\begin{aligned}
\|V_\Lambda u\|_p^p
&\lesssim \Lambda^{-1}(\Lambda/R)^{5+4a_p}
R^{A_0+p\epsilon+4a_p\delta_1}|E|\\
&\lesssim \Lambda^{1/5+(14/5)\epsilon+(8/5)\delta_1+(33/5)\eps_0}|E| .
\end{aligned}
$$
Here $p=14/5$ and $\Lambda/R\lesssim\Lambda^{\eps_0}$.

For general inputs with $\|u\|_p=1$, split the range
$\Lambda^{-B}\le |u|\le\Lambda^B$ into dyadic levels.
On each level divide by the upper height and apply the estimate just proved.
H\"older's inequality in the sum over levels costs
$O_B((1+\log\Lambda)^{1-1/p})$ in norm. The two tails have $L^1$ norms at most
$C\Lambda^{-B}$ and $\Lambda^{-B(p-1)}$, respectively, by compact support
and the normalization of $u$. Take $B$ large and use the pointwise bound
$C\Lambda^4\|u\|_1$ on the tails. For each $\epsilon'>0$ we can therefore
choose $\eps_0,\epsilon$ sufficiently small and then choose $\delta_1$
as in the induction to obtain
$$
\|V_\Lambda u\|_{14/5}\lesssim_{\epsilon'}\Lambda^{1/14+\epsilon'}\|u\|_{14/5}.
$$

At each output point decompose the annulus into $O(\Lambda^{3/2})$ caps of
aperture $\Lambda^{-1/2}$. Subtracting the linear phase on a cap translates
its kernel. The second-order remainder estimate for thin windows gives
uniform bounds for all required derivatives of the multiplier on the rescaled
cap. Its inverse Fourier transform has bounded $L^1$ norm, invariant under the
change of scale. Hence $\|V_\Lambda\|_{\infty\to\infty}\lesssim\Lambda^{3/2}$.
Apply Riesz--Thorin interpolation to this same local operator. Writing $p$ now
for an arbitrary exponent in $[14/5,\infty)$, the principal power is
$$
\frac{14}{5p}\frac1{14}+\left(1-\frac{14}{5p}\right)\frac32=\frac32-\frac4p .
$$

\begin{proof}[Proof of Theorem~\ref{main}]
Set $s=3/2-4/p+\eps$, and first take $f\in C^\infty(M)$ and $u=J_g^sf$.
By the calculus of complex powers \cite{Seeley} and composition for canonical
graphs \cite{Hormander}, $e^{itP_g}J_g^{-s}$ has the same local phase as the
half-wave and an amplitude of order $-s$. Localize the input in finitely many
initial position charts. The Jacobian bounds control each local $L^p$ norm
by $C\|u\|_p$. On each dyadic annulus, multiplying the amplitude by $\Lambda^s$
gives the uniform derivative bounds used above. Take $0<\epsilon'<\eps/2$.
The sum of the space-time norms is bounded by $C\sum_{m\ge0}2^{-m\eps/2}\|u\|_p$,
so the series converges strongly in $L^p$. Its distributional limit agrees
with the parametrix. Low frequencies, the projection onto the zero eigenspace
and the smoothing remainder have smooth kernels on compact sets.

Finally approximate in $W^{s,p}$ by smooth functions. The outputs are Cauchy in
space-time $L^p$. Since $s>0$, $p\ge2$ and $M$ is compact, the data also
converge in $L^2(M)$. Unitarity of the half-wave group identifies the limit
and proves \eqref{eq:1} for all the stated data.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}